\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue,bookmarksnumbered]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\kk}{\Bbbk}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\cA}{\mathcal A}

\newcommand{\cV}{\mathcal V}
\newcommand{\Om}{\Omega}
\newcommand{\pa}{\partial}
\newcommand{\La}{\Lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\APL}{A_{\mathrm{PL}}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Dset}{D}
\newcommand{\trunc}[2]{#1_{(#2)}}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\hypersetup{pdftitle={Simply connected strongly inflexible manifolds},pdfauthor={David Ganz}}
\title{Simply connected strongly inflexible manifolds}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A closed manifold $T$ is strongly inflexible if for every closed manifold $M$ of the same dimension the set of degrees of maps $M\to T$ is finite. Whether simply connected strongly inflexible manifolds exist was asked by Crowley and L\"oh; by their work this is equivalent to a question of Gromov on finite functorial semi-norms, and Costoya, Mu\~noz and Viruel conjectured that no such manifolds exist. We prove that every simply connected closed manifold whose rational homotopy type is inflexible is strongly inflexible. This applies to all simply connected inflexible manifolds in the literature, and shows that Gromov's question has a negative answer in all sufficiently large degrees.

The proof rests on the module of K\"ahler differentials $\Omega_R$ of a Sullivan algebra $R$. We show that the following are equivalent for a simply connected Sullivan algebra $R$ with Poincar\'e duality cohomology and fundamental cocycle $\nu$: every endomorphism of $R$ has degree $-1$, $0$ or $1$; no weight on $R$ detects $[\nu]$; every degree-zero derivation kills $[\nu]$; the class of $\partial\nu$ vanishes in $H(\Omega_R)$; and $\nu$ has only finitely many images in the cohomology of any cdga with finite-dimensional cohomology. The last implication uses a normal form for maps and Milnor's bound on the number of components of a real algebraic set, and gives an explicit bound in terms of Betti numbers. The equivalence of the third and fourth conditions is part of a duality between derivation cohomology and the cohomology of $\Omega_R$.

We write down explicit certificates for the examples of Arkowitz--Lupton and Crowley--L\"oh, given by one $21$-term formula valid for an infinite family, and find a new rationally inflexible manifold of dimension $36$; there are simply connected strongly inflexible manifolds in every even dimension at least $36$ and in every dimension at least $106$. We locate the error in the work of Costoya, Mu\~noz and Viruel: a sign in the Leibniz rule for a product of two odd elements. Using integrality of self-maps on homotopy groups we construct a simply connected inflexible $729$-manifold whose rational homotopy type has self-equivalences of every nonzero rational degree. We also show that there are no infinitesimally rigid classes in positive degrees at most seven, compute the self-degree sets of the basic examples, show that strongly inflexible manifolds are never dominated by flexible ones, and bound mapping degree sets by Betti numbers.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Introduction}\label{s:intro}

\subsection{Mapping degrees and inflexibility}

For closed oriented $n$-manifolds $M$ and $T$, the \emph{mapping degree set} $\Dset(M,T)$ is the set of degrees of continuous maps $M\to T$. Following Crowley and L\"oh \cite{CL}, $T$ is called \emph{inflexible} if $\Dset(T,T)$ is finite, equivalently $\Dset(T,T)\subseteq\{-1,0,1\}$, and \emph{strongly inflexible} if $\Dset(M,T)$ is finite for \emph{every} $n$-manifold $M$. Spheres, tori, and more generally manifolds admitting self-maps of degree $\ge2$, are flexible. Closed hyperbolic manifolds, and more generally manifolds with positive simplicial volume, are strongly inflexible by Gromov's degree theorem $\abs{\deg f}\cdot\norm{T}\le\norm{M}$ \cite{Gro82}.

For simply connected manifolds the simplicial volume vanishes, and the situation is very different. The first simply connected inflexible manifolds were found only in 2000, when Arkowitz and Lupton \cite{AL} constructed rational homotopy types with very few self-maps; Crowley and L\"oh \cite{CL} showed that these and two further examples are realised by simply connected closed manifolds of dimensions $64$, $108$, $208$ and $228$, and Amann \cite{Amann}, Costoya and Viruel \cite{CV14} and Costoya, M\'endez and Viruel \cite{CMV18,CMV20} produced many more. The question whether a simply connected manifold can be \emph{strongly} inflexible was raised by Crowley and L\"oh \cite[Definition~6.14, Remark~7.5]{CL} and by L\"oh \cite[Example~3.2]{Loh}. It is equivalent to a question of Gromov on functorial semi-norms \cite[5.35]{Gro99}, \cite[Question~1.1]{CL}:

\begin{quote}
Does every finite functorial semi-norm on singular homology in degree $d$ vanish on all homology classes of simply connected spaces?
\end{quote}

Indeed, Crowley and L\"oh proved that for $d\ge4$ a finite functorial semi-norm in degree $d$ which is nonzero on a class of a simply connected space exists if and only if a simply connected strongly inflexible $d$-manifold exists \cite[Proposition~7.6]{CL}. In 2023 Costoya, Mu\~noz and Viruel published a criterion for a manifold \emph{not} to be strongly inflexible \cite[Theorem~A]{CMV}, applied it to all the examples above except one family of Amann \cite[Theorem~B]{CMV}, and conjectured that simply connected strongly inflexible manifolds do not exist \cite[Conjecture~1.1]{CMV}.

The purpose of this paper is to show that the opposite is true: \emph{every} simply connected closed manifold whose rational homotopy type is inflexible is strongly inflexible. In particular all the inflexible simply connected manifolds of \cite{AL,CL,Amann,CV14,CMV18} are strongly inflexible, Gromov's question has a negative answer in all sufficiently large degrees, and the conjecture of \cite{CMV} is false. We locate the error in \cite{CMV} precisely.

\subsection{The main theorem}

Let $R=(\La V,d)$ be a simply connected minimal Sullivan algebra over $\QQ$ of finite type whose cohomology satisfies Poincar\'e duality of formal dimension $n$, with fundamental cocycle $\nu$; for instance the minimal model of a simply connected closed $n$-manifold. We call $R$ \emph{rationally inflexible} if every dga endomorphism of $R$ has degree $-1$, $0$ or $1$. A simply connected manifold whose minimal model is rationally inflexible is inflexible, and all simply connected inflexible manifolds constructed before this paper are of this kind.

The key object is the module of K\"ahler differentials $\Om_R=R\otimes\dot V$, the free $R$-module on a copy $\dot V$ of $V$, with the differential which makes the universal derivation $\pa\colon R\to\Om_R$, $v\mapsto\dot v$, commute with $d$ (Section~\ref{s:omega}). A cohomology class $[z]$ of $R$ is called \emph{infinitesimally rigid} if $[\pa z]=0$ in $H(\Om_R)$, and an element $P$ with $dP=\pa z$ is a \emph{certificate}.

\begin{mainthm}[Theorem~\ref{t:main}]\label{mt:A}
For $R$ as above the following are equivalent:
\begin{enumerate}
\item[\textup{(a)}] $R$ is rationally inflexible;
\item[\textup{(b)}] there is no weight on $R$ in which $[\nu]$ has nonzero weight;
\item[\textup{(c)}] every degree-zero derivation of $R$ commuting with $d$ annihilates $[\nu]$;
\item[\textup{(d)}] $[\pa\nu]=0$ in $H^n(\Om_R)$;
\item[\textup{(e)}] for every cdga $B$ over $\QQ$ or $\RR$ with finite-dimensional cohomology in the degrees of the generators of $R$ up to $n$, the set $\{H(f)[\nu]\mid f\colon R\to B\}$ is finite.
\end{enumerate}
\end{mainthm}

The implication (a)$\Rightarrow$(b) is classical \cite[Corollary~2.7]{CMV}. The equivalence (b)$\Leftrightarrow$(c) uses a Jordan decomposition and a Galois-averaged trace to produce weights from derivations (Proposition~\ref{p:derweight}). The equivalence (c)$\Leftrightarrow$(d) is the case $p=0$ of a duality theorem (Theorem~\ref{t:duality}): for every $p$, the cohomology of the derivation complex $H^p(\Der R)$ and $H^{n-p}(\Om_R)$ are dual to each other. The heart of the paper is (d)$\Rightarrow$(e), the \emph{finiteness theorem} (Theorem~\ref{t:finite}): if $[z]$ is infinitesimally rigid, then the dga maps $R\to B$, put into a normal form, form a real algebraic set on which $f\mapsto H(f)[z]$ is a polynomial function, and a certificate shows that the derivative of this function along every curve vanishes; so it is constant on connected components, of which there are finitely many by Milnor's theorem. The bound is explicit.

Taking for $B$ the cdga of polynomial forms on a manifold $M$, we obtain:

\begin{mainthm}[Theorem~\ref{t:strong}]\label{mt:B}
Let $T$ be a simply connected closed manifold whose minimal model is rationally inflexible. Then $T$ is strongly inflexible: for every closed oriented manifold $M$ of the same dimension, simply connected or not, $\Dset(M,T)$ is finite, and its cardinality is bounded by an explicit function of the Betti numbers of $M$ in the degrees in which $T$ has nonzero rational homotopy.
\end{mainthm}

More generally, Theorem~\ref{t:spaces} shows that every infinitesimally rigid class $u$ of a simply connected space $T$ is \emph{rigid}: its pullbacks $f^*u$ under maps $f\colon X\to T$ from a space with finite Betti numbers form a finite set. The supremum $p_u(\xi)=\sup_f\abs{\seq{f^*u,\xi}}$ is then a finite functorial semi-norm which does not vanish on the simply connected space $T$ (Theorem~\ref{t:pullbacknorm}).

\subsection{Consequences}

Theorem~\ref{mt:B} applies to all inflexible simply connected manifolds in the literature (Section~\ref{s:examples}). Products of such manifolds and connected sums of such a manifold with an arbitrary manifold are again strongly inflexible (Section~\ref{s:manifolds}). In Section~\ref{s:cert} we write down explicit certificates, verified by hand, for the four algebras of Crowley and L\"oh; in fact a single $21$-term formula (Theorem~\ref{t:uniform}) covers an infinite family of algebras, and its existence is governed by a summand ``$+2$'' in the degree equation of the family. The smallest member of this family gives a new example:

\begin{mainthm}[Theorems~\ref{t:R36} and~\ref{t:dimensions}]\label{mt:C}
There are simply connected closed rationally inflexible, hence strongly inflexible, manifolds of dimension $36$, and of every dimension $n$ which is either even and at least $36$, or congruent to $3$ modulo $4$ and at least $71$, or congruent to $1$ modulo $4$ and at least $109$. Consequently Gromov's question has a negative answer in each of these degrees, in particular in every even degree $d\ge36$ and every degree $d\ge106$.
\end{mainthm}

Previously the smallest known simply connected inflexible manifold had dimension $64$. In the other direction we show that no simply connected Sullivan algebra has a nonzero infinitesimally rigid class in positive degree at most $7$ (Theorem~\ref{t:deg7}); in particular no simply connected closed manifold of dimension $\le7$ has a rationally inflexible model.

\subsection{The error in the literature}

Theorem~\ref{mt:A} implies at once that no dga map from a rationally inflexible algebra to a cdga with a positive weight can be nonzero on the fundamental class (Corollary~\ref{c:nopositive}), contrary to \cite[Theorems~5.2,~5.4,~6.4]{CMV}. In Section~\ref{s:cmv} we show where the argument of \cite{CMV} breaks down. Their general criterion \cite[Theorem~4.7]{CMV} is correct, but one of its three hypotheses does not hold for the algebras to which it is applied: for the Arkowitz--Lupton algebra we give an explicit identity \eqref{e:hyp3} which shows that hypothesis~(3) fails, and we show that its verification in \cite{CMV} rests on a sign error in the Leibniz rule for $\pa(\alpha\beta)$ with $\alpha,\beta$ odd. We also write down explicit primitives of $\psi(\nu)$ in the universal algebra of \cite{CMV} (Appendix~\ref{app:chi}).

\subsection{Beyond rational inflexibility}

Rational inflexibility is a property of the rational homotopy type; inflexibility is a property of the manifold. It is natural to ask whether they coincide. Using the fact that self-maps of finite complexes act on homotopy groups by integral matrices, we show that a flexible simply connected manifold has a weight which is non-negative on the generators of its minimal model and positive on the fundamental class (Theorem~\ref{t:integral}). This leads to:

\begin{mainthm}[Theorem~\ref{t:gap}]\label{mt:D}
There are simply connected closed $729$-manifolds which are inflexible, but whose minimal model is not rationally inflexible: its endomorphisms realise every nonzero rational number as a degree.
\end{mainthm}

Thus at least one of the implications
\[
 \text{rationally inflexible}\ \Longrightarrow\ \text{strongly inflexible}\ \Longrightarrow\ \text{inflexible}
\]
is not reversible for simply connected manifolds; we do not know which (Question~\ref{q:converse}).

\subsection{Further results}

Section~\ref{s:quant} contains quantitative results: a bound for $\#\Dset(M,T)$ in terms of a few Betti numbers of $M$, for instance $\#\Dset(M,T_{64})\le18\cdot35^{b_2+b_4+b_9+b_{11}+b_{13}+b_{35}-1}$ whenever the exponent is non-negative; a construction, by surgery below the middle dimension, showing that the \emph{size} of the degrees is not bounded by the Betti numbers outside the middle dimension; the self-degree sets of the four basic minimal models, and of the manifolds for three of them, which are strongly chiral as well as strongly inflexible; and, for $T$ of type $\cA_1$, $\cA_2$ or $\cA_3$, the mapping degree sets $\Dset(\#_kT\#_l\overline T,T)=\{-l,\dots,k\}$. We also show that a strongly inflexible manifold is never dominated by a flexible one. We also observe that the manifolds of Costoya, Mu\~noz and Viruel realising arbitrary finite sets containing $0$ as mapping degree sets \cite{CMV24} are strongly inflexible.

\subsection{Organisation}

Section~\ref{s:prelim} collects background on Sullivan algebras, Poincar\'e duality, weights and real algebraic sets. Section~\ref{s:omega} introduces $\Om_R$ and infinitesimally rigid classes. Section~\ref{s:finite} proves the finiteness theorem and Section~\ref{s:main} the duality theorem and Theorem~\ref{mt:A}. Section~\ref{s:manifolds} draws the consequences for manifolds. Section~\ref{s:cert} contains the explicit certificates and the family of Theorem~\ref{mt:C}, Section~\ref{s:examples} the catalogue of known examples and the set of dimensions. Section~\ref{s:cmv} analyses \cite{CMV}, Section~\ref{s:seminorm} treats functorial semi-norms, Section~\ref{s:quant} the quantitative results, and Section~\ref{s:open} integrality, Theorem~\ref{mt:D} and open problems. Appendix~\ref{app:chi} lists two explicit primitives, and Appendix~\ref{app:comp} describes the computer checks; no proof depends on them.

\subsection{Conventions and related work}

All algebras are over $\QQ$ unless said otherwise, and all manifolds closed, connected and oriented. Graded commutativity is $ab=(-1)^{\abs a\abs b}ba$. Theorem numbers of \cite{CL} refer to the published version, in which the appendices are numbered I and II.

Mapping degree sets have recently been studied from several directions: realisation of given sets of integers \cite{NWW,CMV24,CMVV}, and their computability and decidability; see \cite{Ganz} for the latter and for a discussion of domination. The present paper is concerned with the finiteness of $\Dset(M,T)$ for a fixed simply connected target and variable source.

\section{Preliminaries}\label{s:prelim}

This section fixes conventions and recalls the standard facts that are used. Everything here is classical; our reference for rational homotopy theory is the book of F\'elix, Halperin and Thomas \cite{FHT}, and for real algebraic geometry the book of Bochnak, Coste and Roy \cite{BCR}.

\subsection{Graded algebra}\label{ss:graded}

Throughout, $\kk$ denotes a field of characteristic zero; in practice $\kk=\QQ$ or $\kk=\RR$. Graded vector spaces are graded by the integers and written with upper indices, $W=\bigoplus_k W^k$; the degree of a homogeneous element $w$ is $\abs w$. A graded vector space is \emph{of finite type} if every $W^k$ is finite-dimensional.

A \emph{commutative differential graded algebra}, for short a \emph{cdga}, is a graded $\kk$-algebra $B=\bigoplus_{k\ge0}B^k$ with unit $1\in B^0$, which is graded commutative,
\[
 ab=(-1)^{\abs a\abs b}ba ,
\]
together with a linear map $d\colon B\to B$ of degree $+1$ with $d^2=0$ and $d(ab)=(da)b+(-1)^{\abs a}a\,db$. No further hypothesis is made on a cdga: it need not be connected and need not be of finite type. This generality matters, because we shall apply the results to the algebra $\APL(X)$ of polynomial differential forms on an arbitrary space. A morphism of cdgas, or \emph{dga map}, is a degree-zero algebra map preserving units and commuting with $d$. Cocycles, coboundaries and cohomology are denoted $Z(B)$, $dB$ and $H(B)$; the class of a cocycle $z$ is $[z]$.

A \emph{dg module} over a cdga $R$ is a graded vector space $M$ with a left action of $R$ and a differential $d$ of degree $+1$ such that $d(rm)=(dr)m+(-1)^{\abs r}r\,dm$. We always give $M$ the right action $mr:=(-1)^{\abs m\abs r}rm$; then $d(mr)=(dm)r+(-1)^{\abs m}m\,dr$. An $R$-linear map $L\colon M\to N$ of degree $p$ is a linear map of degree $p$ with $L(rm)=(-1)^{p\abs r}rL(m)$; we shall only need $p\in\{0,-1\}$. If $f\colon R\to B$ is a dga map, then $B$ is a dg $R$-module through $f$.

\begin{definition}\label{d:fder}
Let $f\colon R\to B$ be a morphism of graded commutative algebras and let $p\in\ZZ$. An \emph{$f$-derivation of degree $p$} is a linear map $\theta\colon R\to B$ of degree $p$ such that
\[
 \theta(ab)=\theta(a)f(b)+(-1)^{p\abs a}f(a)\theta(b)\qquad(a,b\in R).
\]
For $B=R$ and $f=\id$ this is a \emph{derivation of $R$ of degree $p$}.
\end{definition}

Two elementary facts will be used many times.

\begin{lemma}\label{l:dergen}
Let $R=\La V$ be a free graded commutative algebra and $f\colon R\to B$ a morphism of graded commutative algebras.
\begin{enumerate}
\item An $f$-derivation which vanishes on $V$ is zero.
\item For every linear map $\theta_0\colon V\to B$ of degree $p$ there is a unique $f$-derivation $\theta$ of degree $p$ extending $\theta_0$.
\item If $R$ and $B$ carry differentials and $f$ is a dga map, and if $\theta$ is an $f$-derivation of degree $p$, then $d\theta-(-1)^p\theta d$ is an $f$-derivation of degree $p+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) An $f$-derivation is determined on products by its values on the factors, and $R$ is spanned by products of elements of $V$ and by $1$; moreover $\theta(1)=\theta(1\cdot1)=2\theta(1)$ gives $\theta(1)=0$.

(2) Uniqueness follows from (1). For existence define $\theta$ on the tensor algebra $T(V)$ by
\[
 \theta(v_1\cdots v_k)=\sum_{j=1}^k(-1)^{p(\abs{v_1}+\dots+\abs{v_{j-1}})}f(v_1)\cdots f(v_{j-1})\,\theta_0(v_j)\,f(v_{j+1})\cdots f(v_k).
\]
A direct check shows that $\theta$ takes the same value on $\cdots v_jv_{j+1}\cdots$ and on $(-1)^{\abs{v_j}\abs{v_{j+1}}}\cdots v_{j+1}v_j\cdots$, because $B$ is graded commutative, so $\theta$ descends to $\La V$.

(3) Write $\Delta=d\theta-(-1)^p\theta d$. Expanding $d\theta(ab)$ and $\theta d(ab)$ with the two Leibniz rules, the four terms containing one of $\theta(a)f(db)$, $f(da)\theta(b)$ cancel in pairs, and what remains is $\Delta(ab)=\Delta(a)f(b)+(-1)^{(p+1)\abs a}f(a)\Delta(b)$.
\end{proof}

\subsection{Sullivan algebras}\label{ss:sullivan}

\begin{definition}\label{d:sullivan}
A \emph{Sullivan algebra} over $\kk$ is a cdga of the form $R=(\La V,d)$, where $V=\bigoplus_{k\ge1}V^k$ is a graded vector space with a homogeneous basis $(v_i)_{i\in I}$ indexed by a well-ordered set $I$, such that
\[
 dv_i\in\La(v_j: j<i)\qquad\text{for every } i\in I .
\]
It is \emph{minimal} if $dV\subseteq\La^{\ge2}V$, the ideal of decomposable elements; \emph{simply connected} if $V^1=0$; \emph{of finite type} if $V$ is of finite type; and \emph{finitely generated} if $V$ is finite-dimensional.
\end{definition}

In a simply connected Sullivan algebra of finite type one may, and we always shall, order a homogeneous basis so that degrees are non-decreasing. For such an algebra and an integer $N$ we write
\[
 \trunc RN:=\La(V^{\le N})\subseteq R .
\]
If $R$ is minimal and simply connected, then $d(V^k)\subseteq\La(V^{<k})$ for degree reasons, so $\trunc RN$ is a sub-cdga; it is a finitely generated minimal Sullivan algebra, and
\begin{equation}\label{e:trunc}
 R^k=\trunc RN^k\ \ (k\le N),\qquad R^{N+1}=\trunc RN^{N+1}\oplus V^{N+1} .
\end{equation}

\begin{lemma}\label{l:trunccoh}
Let $R$ be a simply connected minimal Sullivan algebra of finite type and $N\ge1$. The inclusion $\trunc RN\to R$ induces an isomorphism on $H^k$ for $k\le N$ and an injection on $H^{N+1}$. If moreover $H^{N+1}(R)=H^{N+2}(R)=0$, then $d$ induces an isomorphism
\[
 V^{N+1}\ \xrightarrow{\ \cong\ }\ H^{N+2}(\trunc RN),\qquad v\mapsto[dv].
\]
\end{lemma}

\begin{proof}
The first statement is immediate from \eqref{e:trunc}: in degrees at most $N$ the two algebras coincide together with the differential $d\colon R^{k-1}\to R^k$ for $k\le N+1$, and an element of $\trunc RN^{N+1}$ which is a coboundary in $R$ is the coboundary of an element of $R^N=\trunc RN^N$.

For the second statement, note that $dV^{N+1}\subseteq\trunc RN^{N+2}$ consists of cocycles. If $v\in V^{N+1}$ and $dv=dr$ with $r\in\trunc RN^{N+1}$, then $v-r$ is a cocycle of $R$ of degree $N+1$, hence $v-r=ds$ with $s\in R^N=\trunc RN^N$, so $v=r+ds\in\trunc RN$, which forces $v=0$. This is injectivity. If $z\in\trunc RN^{N+2}$ is a cocycle, then $z=dy$ for some $y\in R^{N+1}$, because $H^{N+2}(R)=0$. Write $y=r+v$ according to \eqref{e:trunc}. Then $[z]=[dv]$ in $H(\trunc RN)$. This is surjectivity.
\end{proof}

\subsection{Homotopies}\label{ss:homotopy}

Let $\La(t,dt)$ be the free cdga on a generator $t$ of degree $0$ and its differential $dt$ of degree $1$; thus $\La(t,dt)=\kk[t]\oplus\kk[t]\,dt$. For a cdga $B$ put $B[t,dt]:=B\otimes\La(t,dt)$, with the evaluation maps $\eps_0,\eps_1\colon B[t,dt]\to B$ at $t=0$, $dt=0$ and at $t=1$, $dt=0$. They are surjective dga maps. Two dga maps $f_0,f_1\colon R\to B$ are \emph{homotopic} if there is a dga map $F\colon R\to B[t,dt]$ with $\eps_0F=f_0$ and $\eps_1F=f_1$.

\begin{lemma}\label{l:homotopy}
Let $B$ be a cdga.
\begin{enumerate}
\item The kernel of $\eps_0\colon B[t,dt]\to B$ is acyclic: every cocycle in $\ker\eps_0$ is the differential of an element of $\ker\eps_0$.
\item $\eps_0$ and $\eps_1$ induce the same map in cohomology. Consequently homotopic dga maps induce the same map in cohomology.
\end{enumerate}
\end{lemma}

\begin{proof}
Every element of $B[t,dt]$ is uniquely a finite sum $\sum_k(a_kt^k+b_kt^k\,dt)$ with $a_k,b_k\in B$. Define a linear map $\int_0^t\colon B[t,dt]\to B[t,dt]$ of degree $-1$ by
\[
 \textstyle\int_0^t\bigl(a\,t^k\bigr)=0,\qquad \int_0^t\bigl(b\,t^k\,dt\bigr)=(-1)^{\abs b}\,b\,\dfrac{t^{k+1}}{k+1}.
\]
A one-line computation on each of the two kinds of terms gives the homotopy formula
\[
 d\textstyle\int_0^t\omega+\int_0^td\omega=\omega-\eps_0(\omega)\qquad(\omega\in B[t,dt]),
\]
where $\eps_0(\omega)\in B\subseteq B[t,dt]$. If $\omega$ is a cocycle with $\eps_0(\omega)=0$, this reads $\omega=d\int_0^t\omega$, and $\int_0^t\omega\in\ker\eps_0$. This proves (1). Applying $\eps_1$ to the homotopy formula for a cocycle $\omega$ gives $\eps_1(\omega)-\eps_0(\omega)=d\,\eps_1\!\int_0^t\omega$, which proves (2).
\end{proof}

We shall also use the following standard facts.

\begin{theorem}[{\cite[Sections~12 and~14]{FHT}}]\label{t:minimal}
\begin{enumerate}
\item Every cdga $B$ with $H^0(B)=\kk$ and $H^1(B)=0$ whose cohomology is of finite type has a \emph{minimal model}: a quasi-isomorphism $m\colon R\to B$ from a simply connected minimal Sullivan algebra $R$ of finite type. It is unique up to isomorphism of $R$.
\item A quasi-isomorphism between simply connected minimal Sullivan algebras is an isomorphism.
\item \emph{(Lifting.)} Let $\eta\colon B\to C$ be a surjective quasi-isomorphism of cdgas and $g\colon R\to C$ a dga map from a Sullivan algebra. Then there is a dga map $\tilde g\colon R\to B$ with $\eta\tilde g=g$. If $\eta$ is a quasi-isomorphism which is not surjective, there is still a dga map $\tilde g\colon R\to B$ with $\eta\tilde g$ homotopic to $g$.
\end{enumerate}
\end{theorem}

\subsection{Spaces, polynomial forms and degrees}\label{ss:spaces}

For a topological space $X$ let $\APL(X)$ be Sullivan's cdga of polynomial differential forms on the singular simplices of $X$, with coefficients in $\QQ$ \cite[Section~10]{FHT}. It is a contravariant functor from spaces to rational cdgas, and there is a natural isomorphism of graded algebras
\begin{equation}\label{e:apl}
 H(\APL(X))\cong H^*(X;\QQ)
\end{equation}
with singular cohomology \cite[Section~10]{FHT}. No hypothesis on $X$ is needed for \eqref{e:apl}.

Let $T$ be a simply connected space with rational cohomology of finite type. The \emph{minimal model} of $T$ is the minimal model $m_T\colon R\to\APL(T)$ of the cdga $\APL(T)$. If $T$ has the homotopy type of a CW complex of finite type, then $V^k\cong\Hom(\pi_k(T),\QQ)$ \cite[Section~15]{FHT}; in particular $V$ is finite-dimensional exactly when $T$ has finitely many nonzero rational homotopy groups. We only need the following consequence of functoriality: a continuous map $f\colon X\to T$ gives the dga map
\begin{equation}\label{e:mapmodel}
 \APL(f)\circ m_T\colon R\longrightarrow\APL(X),
\end{equation}
and under \eqref{e:apl} its effect on cohomology is $f^*\colon H^*(T;\QQ)\to H^*(X;\QQ)$.

Manifolds are assumed closed, connected and oriented, unless said otherwise. For an $n$-manifold $M$ we write $[M]\in H_n(M;\ZZ)$ for the fundamental class and $\omega_M\in H^n(M;\QQ)$ for the class with $\seq{\omega_M,[M]}=1$. The \emph{degree} of a map $f\colon M\to T$ between $n$-manifolds is the integer $\deg f$ with $f_*[M]=\deg f\cdot[T]$, equivalently
\begin{equation}\label{e:deg}
 f^*\omega_T=\deg f\cdot\omega_M .
\end{equation}
The \emph{mapping degree set} is $\Dset(M,T)=\{\deg f\mid f\colon M\to T\text{ continuous}\}\subseteq\ZZ$.

\begin{definition}\label{d:inflexible}
An $n$-manifold $T$ is \emph{inflexible} if $\Dset(T,T)$ is finite, and \emph{strongly inflexible} if $\Dset(M,T)$ is finite for every $n$-manifold $M$.
\end{definition}

Since $\Dset(T,T)$ is closed under multiplication, $T$ is inflexible exactly when $\Dset(T,T)\subseteq\{-1,0,1\}$. The first notion goes back at least to \cite{AL,CL}; the second is due to Crowley and L\"oh \cite[Definition~6.14]{CL}. A strongly inflexible manifold is inflexible.

\subsection{Poincar\'e duality algebras}\label{ss:pd}

\begin{definition}\label{d:pd}
A cdga $R$ over $\kk$ has \emph{Poincar\'e duality cohomology of formal dimension $n$} if $H(R)$ is finite-dimensional, $H^0(R)=\kk$, $H^n(R)\cong\kk$, $H^k(R)=0$ for $k>n$, and the multiplication $H^k(R)\otimes H^{n-k}(R)\to H^n(R)\cong\kk$ is a perfect pairing for every $k$. A \emph{fundamental cocycle} is a cocycle $\nu\in R^n$ with $[\nu]\ne0$. For a dga map $\varphi\colon R\to R$ the \emph{degree} $\deg\varphi\in\kk$ is defined by $H(\varphi)[\nu]=\deg\varphi\cdot[\nu]$.
\end{definition}

The minimal model of a simply connected $n$-manifold has Poincar\'e duality cohomology of formal dimension $n$, with $[\nu]$ corresponding to a nonzero multiple of $\omega_T$.

\begin{lemma}\label{l:degiso}
Let $R$ be a simply connected minimal Sullivan algebra of finite type with Poincar\'e duality cohomology of formal dimension $n$. A dga map $\varphi\colon R\to R$ with $\deg\varphi\ne0$ is an automorphism.
\end{lemma}

\begin{proof}
Let $a\in H^k(R)$ be nonzero and choose $b\in H^{n-k}(R)$ with $ab=[\nu]$. Then $H(\varphi)(a)\cdot H(\varphi)(b)=\deg\varphi\cdot[\nu]\ne0$, so $H(\varphi)(a)\ne0$. Hence $H(\varphi)$ is injective, therefore bijective, as $H(R)$ is finite-dimensional. By Theorem~\ref{t:minimal}(2), $\varphi$ is an isomorphism.
\end{proof}

\begin{definition}\label{d:ratinflex}
Let $R$ be as in Lemma~\ref{l:degiso}. We call $R$ \emph{rationally inflexible} if the set $\{\deg\varphi\mid\varphi\colon R\to R\text{ a dga map}\}$ is finite, equivalently if it is contained in $\{-1,0,1\}$. A simply connected manifold is \emph{rationally inflexible} if its minimal model is.
\end{definition}

In the literature a Sullivan algebra with this property is simply called \emph{inflexible} \cite{CL,CMV}. We add the adverb in order to keep the property of the model apart from the property of the manifold in Definition~\ref{d:inflexible}. The self-maps of a manifold $T$ induce dga endomorphisms of its minimal model up to homotopy, by \eqref{e:mapmodel} and Theorem~\ref{t:minimal}(3), and the degrees agree. Hence
\begin{equation}\label{e:ratimpliesinflex}
 \text{$T$ rationally inflexible}\ \Longrightarrow\ \text{$T$ inflexible}.
\end{equation}
All simply connected inflexible manifolds constructed before this paper are shown to be inflexible by proving that they are rationally inflexible; see Section~\ref{s:examples}.

Which Poincar\'e duality algebras come from manifolds is answered by the theorem of Sullivan and Barge.

\begin{theorem}[{\cite[Theorem~13.2]{Sul}, \cite{Barge}}]\label{t:barge}
Let $R$ be a simply connected Sullivan algebra over $\QQ$ of finite type with Poincar\'e duality cohomology of formal dimension $n\ge5$. If $n$ is not divisible by $4$, then $R$ is the minimal model of a simply connected closed smooth $n$-manifold. If $n=4m$, the same holds provided that there are classes $p_i\in H^{4i}(R)$, $1\le i\le m$, such that the intersection form on $H^{2m}(R)$ is equivalent over $\QQ$ to a diagonal form with entries $\pm1$ and its signature equals the $L$-genus computed from the classes $p_i$.
\end{theorem}

For the algebras that concern us, the hypotheses for $n=4m$ were verified by Crowley and L\"oh \cite[Theorem~6.8 and Appendix~I]{CL}; we quote their conclusions where needed.

\subsection{Weights}\label{ss:weights}

\begin{definition}[{\cite{BD,CMV}}]\label{d:weight}
A \emph{weight} on a cdga $B$ is a decomposition $B^k=\bigoplus_{w\in\ZZ}B^k_w$ of each graded piece such that $B_wB_{w'}\subseteq B_{w+w'}$ and $dB_w\subseteq B_w$, where $B_w=\bigoplus_kB^k_w$. Elements of $B_w$ are \emph{homogeneous of weight $w$}. The weight is \emph{positive} if $B_w=0$ for $w<0$ and $B_0=B^0$.
\end{definition}

A weight is the same thing as a diagonalisable degree-zero derivation $E$ of $B$ with integer eigenvalues which commutes with $d$: given the weight, $E$ is multiplication by $w$ on $B_w$ (the \emph{Euler derivation}), and conversely $B_w$ is the $w$-eigenspace of $E$. A weight induces a decomposition $H(B)=\bigoplus_wH(B_w)$, and for every $t\in\kk^\times$ the map
\begin{equation}\label{e:phit}
 \varphi_t\colon B\to B,\qquad\varphi_t(b)=t^wb\quad(b\in B_w),
\end{equation}
is a dga automorphism. The minimal model of a formal space, of a homogeneous space, and more generally every Sullivan algebra with a differential that is homogeneous for a second grading, carries a positive weight; so does every Sullivan algebra $\La(V_1\oplus V_2)$ with $dV_1=0$ and $dV_2\subseteq\La V_1$ \cite[Proposition~2.11]{CMV}.

\subsection{Real algebraic sets}\label{ss:rag}

A \emph{real algebraic set} is the set of common zeros in $\RR^N$ of finitely many real polynomials. We use two classical facts.

\begin{theorem}\label{t:rag}
Let $\cV\subseteq\RR^N$ be a real algebraic set.
\begin{enumerate}
\item \emph{(Stratification \cite[Proposition~9.1.8]{BCR}.)} $\cV$ is the disjoint union of finitely many connected $C^\infty$ submanifolds of $\RR^N$.
\item \emph{(Milnor \cite[Theorem~2]{Milnor}.)} If $\cV$ is defined by polynomials of degree at most $D$, then the number of connected components of $\cV$, and indeed the sum of its Betti numbers, is at most $D(2D-1)^{N-1}$.
\end{enumerate}
\end{theorem}

The bound in (2) was obtained independently, in closely related forms, by Ole\u\i nik and Petrovski\u\i\ and by Thom.

\subsection{Jordan decompositions}\label{ss:jordan}

Let $U$ be a finite-dimensional vector space over $\QQ$. Every $\theta\in\End(U)$ has a unique \emph{additive Jordan decomposition} $\theta=\theta_s+\theta_n$ with $\theta_s$ semisimple (diagonalisable over $\Qbar$), $\theta_n$ nilpotent and $\theta_s\theta_n=\theta_n\theta_s$; both parts are polynomials in $\theta$ with rational coefficients. Every $\varphi\in\GL(U)$ has a unique \emph{multiplicative Jordan decomposition} $\varphi=\varphi_s\varphi_u$ with $\varphi_s$ semisimple, $\varphi_u$ unipotent and $\varphi_s\varphi_u=\varphi_u\varphi_s$; again $\varphi_s$ is a polynomial in $\varphi$ with rational coefficients \cite[Section~4.2]{Borel}. Over $\Qbar$, the operator $\theta_s$ (respectively $\varphi_s$) acts as the scalar $\mu$ on the generalised eigenspace
\[
 U_\mu=\{u\in U\otimes\Qbar\mid(\theta-\mu)^Nu=0\text{ for some }N\}
\]
of $\theta$ (respectively of $\varphi$). The Galois group $\Gal(\Qbar/\QQ)$ acts on $U\otimes\Qbar$ through the second factor, and $\sigma(U_\mu)=U_{\sigma(\mu)}$ because $\theta$ and $\varphi$ are defined over $\QQ$.

\begin{lemma}\label{l:jordander}
Let $U$ be a finite-dimensional graded algebra over $\QQ$, not necessarily associative or unital, with a linear map $d\colon U\to U$.
\begin{enumerate}
\item If $\theta$ is a degree-zero derivation of $U$ commuting with $d$, then its generalised eigenspaces satisfy $U_\mu U_{\mu'}\subseteq U_{\mu+\mu'}$ and $dU_\mu\subseteq U_\mu$.
\item If $\varphi$ is a degree-zero algebra automorphism of $U$ commuting with $d$, then its generalised eigenspaces satisfy $U_\mu U_{\mu'}\subseteq U_{\mu\mu'}$ and $dU_\mu\subseteq U_\mu$.
\end{enumerate}
\end{lemma}

\begin{proof}
The statements about $d$ hold because $d$ commutes with $\theta-\mu$ and with $\varphi-\mu$. For the products, (1) follows from the identity
\[
 (\theta-\mu-\mu')^N(ab)=\sum_{j=0}^N\binom Nj(\theta-\mu)^j(a)\,(\theta-\mu')^{N-j}(b),
\]
and (2) from
\[
 (\varphi-\mu\mu')(ab)=(\varphi-\mu)(a)\,\varphi(b)+\mu\,a\,(\varphi-\mu')(b),
\]
which shows by induction on $j+j'$ that $(\varphi-\mu\mu')^{j+j'}$ annihilates $ab$ when $(\varphi-\mu)^j a=0$ and $(\varphi-\mu')^{j'}b=0$; here one uses that $\varphi$ preserves $U_\mu$ and $U_{\mu'}$.
\end{proof}
\section{The module of differentials of a Sullivan algebra}\label{s:omega}

The central object of the paper is the module of K\"ahler differentials of a Sullivan algebra, regarded as a differential graded module \emph{without} any shift of degree. It records how a dga map out of the algebra can move to first order. We develop what is needed from scratch, since the sign conventions matter for the explicit computations of Sections~\ref{s:cert} and~\ref{s:cmv}.

\subsection{Definition}\label{ss:omegadef}

Let $R=(\La V,d)$ be a Sullivan algebra over $\kk$ with well-ordered homogeneous basis $(v_i)_{i\in I}$ of $V$.

\begin{definition}\label{d:omega}
$\Om_R$ is the free graded left $R$-module on symbols $\dot v_i$, $i\in I$, with $\abs{\dot v_i}=\abs{v_i}$. The map
\[
 \pa\colon R\longrightarrow\Om_R
\]
is the unique derivation of degree $0$ with $\pa v_i=\dot v_i$; that is, $\pa$ is linear and $\pa(ab)=(\pa a)\,b+a\,\pa b$, where $\Om_R$ carries the right action $\omega b=(-1)^{\abs\omega\abs b}b\,\omega$ of Section~\ref{ss:graded}. The differential of $\Om_R$ is defined on the basis by
\[
 d\dot v_i:=\pa(dv_i)
\]
and extended by $d(r\dot v_i)=(dr)\dot v_i+(-1)^{\abs r}r\,d\dot v_i$.
\end{definition}

Existence and uniqueness of $\pa$ are a special case of Lemma~\ref{l:dergen}(2), applied to the square-zero extension below, or can be seen directly: on a monomial,
\begin{equation}\label{e:pamono}
 \pa(v_{i_1}\cdots v_{i_k})=\sum_{j=1}^k(-1)^{\abs{v_{i_j}}(\abs{v_{i_{j+1}}}+\dots+\abs{v_{i_k}})}\,v_{i_1}\cdots\widehat{v_{i_j}}\cdots v_{i_k}\,\dot v_{i_j}.
\end{equation}
Thus $\pa r=\sum_i\frac{\pa r}{\pa v_i}\,\dot v_i$, where $\frac{\pa}{\pa v_i}$ is the partial derivative taken after moving the variable to the right-hand end. For example, if $a,b$ are odd generators and $x$ is an even one,
\[
 \pa(x^2ab)=2x\,ab\,\dot x-x^2b\,\dot a+x^2a\,\dot b .
\]
It is often convenient to think of $\Om_R$ as the part of the free algebra $\La(V\oplus\dot V)$ which is linear in $\dot V$, and of $\pa$ as the restriction of the derivation $v\mapsto\dot v$, $\dot v\mapsto0$.

\begin{proposition}\label{p:omega}
With these definitions, $d^2=0$ on $\Om_R$ and $d\pa=\pa d$. Thus $(\Om_R,d)$ is a dg $R$-module and $\pa\colon R\to\Om_R$ is a chain map of degree $0$. If $R$ is of finite type, so is $\Om_R$.
\end{proposition}

\begin{proof}
The differential satisfies the Leibniz rule for the left action by definition, and hence also for the right action. Put $\Delta=d\pa-\pa d\colon R\to\Om_R$. Expanding $d\pa(ab)$ and $\pa d(ab)$ as in Lemma~\ref{l:dergen}(3) one finds
\[
 \Delta(ab)=\Delta(a)\,b+(-1)^{\abs a}a\,\Delta(b),
\]
so $\Delta$ is determined by its values on the generators, and $\Delta(v_i)=d\dot v_i-\pa(dv_i)=0$. Hence $\Delta=0$. Next, $d^2$ is $R$-linear of degree $2$ on $\Om_R$, because
\[
 d^2(r\omega)=d\bigl((dr)\omega+(-1)^{\abs r}r\,d\omega\bigr)=(-1)^{\abs r+1}(dr)(d\omega)+(-1)^{\abs r}(dr)(d\omega)+r\,d^2\omega=r\,d^2\omega,
\]
and $d^2\dot v_i=d\pa(dv_i)=\pa(d^2v_i)=0$. So $d^2=0$. The last assertion is clear, as $\Om_R^k=\bigoplus_iR^{k-\abs{v_i}}\dot v_i$ and $V$ has only finitely many basis elements in each degree, all of positive degree.
\end{proof}

\begin{remark}\label{r:kaehler}
$\Om_R$ is the module of K\"ahler differentials $\Om^1_{R/\kk}$ of the graded commutative algebra $R$, with the differential induced by $d$; because $R$ is a Sullivan algebra, it also represents the cotangent complex of $R$. With the grading shifted by one, $\La(V\oplus sV)$ with its analogous differential is the familiar model of the free loop space, and the linear part of that model is the Hochschild-type complex computing the cohomology of the free loop space in ``Hodge degree one''. In the present unshifted form, the complex $\Hom_R(\Om_R,R)$ is the complex of derivations of $R$ studied by Sullivan \cite[Section~11]{Sul} and by Schlessinger and Stasheff \cite{SS}; see Section~\ref{ss:derduality}.
\end{remark}

\subsection{The universal property}\label{ss:universal}

\begin{proposition}\label{p:universal}
Let $R$ be a Sullivan algebra, $f\colon R\to B$ a dga map and regard $B$ as a dg $R$-module through $f$.
\begin{enumerate}
\item The rule $L\mapsto L\circ\pa$ is a bijection between $R$-linear maps $L\colon\Om_R\to B$ of degree $0$ and $f$-derivations $\theta\colon R\to B$ of degree $0$. The inverse sends $\theta$ to the map $L_\theta$ with
\[
 L_\theta(r\,\dot v_i)=f(r)\,\theta(v_i).
\]
\item $L$ is a chain map if and only if $L\circ\pa$ commutes with $d$.
\item An $f$-derivation $\theta$ of degree $0$ commutes with $d$ if and only if $\theta(dv_i)=d\theta(v_i)$ for every generator $v_i$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $L$ is $R$-linear of degree $0$, then $L\pa(ab)=L(\pa a\cdot b+a\,\pa b)=L\pa(a)f(b)+f(a)L\pa(b)$, so $L\pa$ is an $f$-derivation. Since $\Om_R$ is free on the $\dot v_i=\pa v_i$, $L$ is determined by $L\pa$. Conversely, for an $f$-derivation $\theta$ the displayed $L_\theta$ is well defined and $R$-linear, and $L_\theta\pa$ and $\theta$ are $f$-derivations which agree on generators, hence are equal by Lemma~\ref{l:dergen}(1).

(2) If $L$ is a chain map, then $L\pa$ commutes with $d$ because $\pa$ does. Conversely suppose $\theta=L\pa$ commutes with $d$. Then
\begin{align*}
 L\bigl(d(r\dot v_i)\bigr)&=L\bigl((dr)\dot v_i+(-1)^{\abs r}r\,\pa(dv_i)\bigr)=f(dr)\theta(v_i)+(-1)^{\abs r}f(r)\theta(dv_i)\\
 &=d\bigl(f(r)\bigr)\theta(v_i)+(-1)^{\abs r}f(r)\,d\theta(v_i)=d\bigl(L(r\dot v_i)\bigr).
\end{align*}

(3) By Lemma~\ref{l:dergen}(3) the map $d\theta-\theta d$ is an $f$-derivation of degree $1$, so it vanishes as soon as it vanishes on generators.
\end{proof}

In particular, taking $B=R$ and $f=\id$: the degree-zero cocycles of the complex $\Hom_R(\Om_R,R)$ are exactly the degree-zero derivations of $R$ which commute with $d$.

\begin{corollary}[Functoriality]\label{c:functorial}
A dga map $g\colon R\to R'$ between Sullivan algebras induces a chain map $\Om_g\colon\Om_R\to\Om_{R'}$ of degree $0$, linear over $g$, with $\Om_g\circ\pa=\pa\circ g$. Explicitly $\Om_g(r\dot v_i)=g(r)\,\pa(g(v_i))$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{p:universal} to the dga map $g$, the dg $R$-module $\Om_{R'}$ (through $g$) and the map $\theta=\pa\circ g\colon R\to\Om_{R'}$, which satisfies $\theta(ab)=\theta(a)g(b)+g(a)\theta(b)$ and commutes with $d$. The proof of Proposition~\ref{p:universal} uses only these two properties of the target.
\end{proof}

\subsection{Infinitesimally rigid classes}\label{ss:infrigid}

\begin{definition}\label{d:infrigid}
Let $R$ be a Sullivan algebra. A cohomology class $u\in H^m(R)$ is \emph{infinitesimally rigid} if $[\pa z]=0$ in $H^m(\Om_R)$ for a cocycle $z$ representing $u$. An element $P\in\Om_R^{m-1}$ with $dP=\pa z$ is called a \emph{certificate} for $z$.
\end{definition}

The condition does not depend on $z$: if $z'=z+dy$, then $\pa z'=\pa z+d\pa y$. In other words, the infinitesimally rigid classes are the kernel of the map
\[
 [\pa]\colon H(R)\longrightarrow H(\Om_R)
\]
induced by the chain map $\pa$. Since $\Om_R^k$ and $R^k$ are finite-dimensional when $R$ is of finite type, deciding whether a given class is infinitesimally rigid is a finite problem of linear algebra over $\kk$; this is what makes the criterion usable in practice.

\begin{proposition}\label{p:rigidalg}
Let $R$ and $R'$ be Sullivan algebras.
\begin{enumerate}
\item The infinitesimally rigid classes form a graded subalgebra $\mathcal R(R)\subseteq H(R)$ containing $H^0(R)\supseteq\kk$.
\item For a dga map $g\colon R\to R'$ one has $H(g)\bigl(\mathcal R(R)\bigr)\subseteq\mathcal R(R')$.
\item If $g$ is a quasi-isomorphism, then $H(g)$ restricts to an isomorphism $\mathcal R(R)\cong\mathcal R(R')$.
\item For cocycles $z_1\in R$, $z_2\in R'$ with certificates $P_1,P_2$, the element $P_1\otimes z_2+(-1)^{\abs{z_1}}z_1\otimes P_2$ is a certificate for $z_1\otimes z_2$ in $\Om_{R\otimes R'}=(\Om_R\otimes R')\oplus(R\otimes\Om_{R'})$. Hence $\mathcal R(R)\otimes\mathcal R(R')\subseteq\mathcal R(R\otimes R')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $[\pa]$ is a derivation of the algebra $H(R)$ into the $H(R)$-module $H(\Om_R)$, and the kernel of a derivation is a subalgebra. Concretely, if $dP_1=\pa z_1$ and $dP_2=\pa z_2$ for cocycles $z_1,z_2$, then
\[
 d\bigl(P_1z_2+(-1)^{\abs{z_1}}z_1P_2\bigr)=(\pa z_1)z_2+z_1\,\pa z_2=\pa(z_1z_2).
\]
A cocycle of degree $0$ in a Sullivan algebra is a scalar, and $\pa$ vanishes on scalars.

(2) If $dP=\pa z$, then $d\,\Om_g(P)=\Om_g(\pa z)=\pa(g(z))$ by Corollary~\ref{c:functorial}.

(3) By Theorem~\ref{t:minimal}(3), applied to $g$ and $\id_{R'}$, there is a dga map $g'\colon R'\to R$ with $gg'$ homotopic to $\id_{R'}$; then $H(g')$ is the inverse of $H(g)$ by Lemma~\ref{l:homotopy}. Now apply (2) to $g$ and to $g'$.

(4) $R\otimes R'$ is the Sullivan algebra on $V\oplus V'$, its module of differentials is free on the $\dot v_i$ and $\dot v'_j$, and $\pa(a\otimes b)=\pa a\otimes b+a\otimes\pa b$. The computation is that of (1).
\end{proof}

Part (3) shows that infinitesimal rigidity is a property of the rational homotopy type and of the class, not of the chosen Sullivan model. The next observation shows that it is forced on us: infinitesimal rigidity is \emph{necessary} for any finiteness statement about images of a class under dga maps.

\begin{proposition}[The tangent family]\label{p:tangent}
Let $R$ be a Sullivan algebra of finite type. The graded vector space $R\oplus\Om_R$ with the product
\[
 (r,\omega)(r',\omega')=(rr',\ r\omega'+\omega r')
\]
and the differential $d(r,\omega)=(dr,d\omega)$ is a cdga, denoted $R\ltimes\Om_R$; its cohomology $H(R)\oplus H(\Om_R)$ is of finite type. For every $s\in\kk$ the map
\[
 \tau_s\colon R\longrightarrow R\ltimes\Om_R,\qquad\tau_s(r)=(r,\,s\,\pa r)
\]
is a dga map, and $H(\tau_s)(u)=(u,\,s[\pa]u)$. Consequently, if $u\in H(R)$ is not infinitesimally rigid, the classes $H(\tau_s)(u)$, $s\in\kk$, are pairwise distinct.
\end{proposition}

\begin{proof}
Graded commutativity holds because $\omega r'=(-1)^{\abs\omega\abs{r'}}r'\omega$, associativity because $\Om_R\cdot\Om_R=0$, and the Leibniz rule because $\Om_R$ is a dg module. The map $\tau_s$ is multiplicative because $\pa$ is a derivation, and commutes with $d$ because $\pa$ does.
\end{proof}

\subsection{Truncations}\label{ss:omegatrunc}

Let $R$ be a simply connected minimal Sullivan algebra of finite type and $N\ge1$. The $\trunc RN$-submodule of $\Om_R$ generated by the $\dot v_i$ with $\abs{v_i}\le N$ is closed under $d$ and is canonically the module $\Om_{\trunc RN}$; we regard $\Om_{\trunc RN}\subseteq\Om_R$.

\begin{lemma}\label{l:omegatrunc}
$\Om_R^k=\Om_{\trunc RN}^k$ for all $k\le N$. Consequently, for a cocycle $z\in R^m$ and $N\ge m$, the class $[z]$ is infinitesimally rigid in $R$ if and only if it is infinitesimally rigid in $\trunc RN$, with the same certificates.
\end{lemma}

\begin{proof}
A basis element $r\dot v_i$ of degree $k\le N$ has $\abs{v_i}\le k$ and $r$ a polynomial in generators of degree at most $k-\abs{v_i}$. This gives the first statement. For the second, $z\in\trunc Rm\subseteq\trunc RN$ by \eqref{e:trunc}, $\pa z\in\Om^m_{\trunc RN}$, and the candidates for certificates lie in $\Om_R^{m-1}=\Om_{\trunc RN}^{m-1}$.
\end{proof}

\subsection{Semifreeness and the complex of derivations}\label{ss:derduality}

A dg $R$-module $F$ is \emph{semifree} if it has an $R$-basis $(e_j)_{j\in J}$ indexed by a well-ordered set such that $de_j$ lies in the submodule generated by the $e_{j'}$ with $j'<j$ \cite[Section~6]{FHT}. The module $\Om_R$ is semifree on the basis $(\dot v_i)_{i\in I}$: since $dv_i\in\La(v_j:j<i)$, formula \eqref{e:pamono} shows $d\dot v_i=\pa(dv_i)\in\bigoplus_{j<i}R\,\dot v_j$.

For dg $R$-modules $M,N$ let $\Hom_R(M,N)$ be the complex whose degree-$p$ part consists of the $R$-linear maps of degree $p$, with differential $D(L)=dL-(-1)^pLd$. Its degree-zero cocycles are the $R$-linear chain maps of degree $0$, and two such maps are cohomologous exactly when they differ by $dh+hd$ for an $R$-linear map $h$ of degree $-1$. The basic property of semifree modules is the following.

\begin{proposition}[{\cite[Proposition~6.4]{FHT}}]\label{p:semifree}
Let $F$ be a semifree dg $R$-module and $\eta\colon M\to N$ a quasi-isomorphism of dg $R$-modules. Then $\Hom_R(F,\eta)\colon\Hom_R(F,M)\to\Hom_R(F,N)$ is a quasi-isomorphism. In particular every $R$-linear chain map $\kappa\colon F\to N$ of degree $0$ is of the form $\kappa=\eta D+dh+hd$ with $D\colon F\to M$ an $R$-linear chain map of degree $0$ and $h\colon F\to N$ an $R$-linear map of degree $-1$.
\end{proposition}

The complex
\[
 \Der(R):=\Hom_R(\Om_R,R)
\]
is, by Proposition~\ref{p:universal} and its evident analogue in other degrees, the complex of derivations of $R$ with differential $\theta\mapsto[d,\theta]$. We shall only use its cohomology in degree $0$:
\[
 H^0(\Der R)=\frac{\{\text{degree-zero derivations $\theta$ of $R$ with }d\theta=\theta d\}}{\{ds+sd\mid s\text{ a derivation of degree }-1\}} .
\]
A derivation of the form $ds+sd$ induces zero on $H(R)$, so $H^0(\Der R)$ acts on $H(R)$ by derivations.
\section{The finiteness theorem}\label{s:finite}

In this section we prove that an infinitesimally rigid class has only finitely many images under dga maps into any cdga with finite Betti numbers in the relevant degrees. No Poincar\'e duality is assumed, and the target algebra is arbitrary.

\subsection{Statement}\label{ss:finstatement}

\begin{theorem}[Finiteness]\label{t:finite}
Let $R=(\La(v_1,\dots,v_r),d)$ be a finitely generated Sullivan algebra over $\QQ$, with $dv_i\in\La(v_1,\dots,v_{i-1})$, and let $u\in H^m(R)$ be an infinitesimally rigid class. Let $B$ be a cdga over $\RR$ such that
\[
 \beta_i:=\dim_\RR H^{\abs{v_i}}(B)<\infty\qquad(i=1,\dots,r).
\]
Then the set
\[
 S_u(B):=\bigl\{H(f)(u)\ \bigm|\ f\colon R\to B\text{ a dga map}\bigr\}\subseteq H^m(B)
\]
is finite. More precisely, define $N_1,\dots,N_r$ recursively by
\begin{equation}\label{e:Ni}
 N_i=\beta_i+\sum_{\mu}\ \prod_{j<i}N_j^{\,e_j(\mu)},
\end{equation}
where $\mu$ runs over the monomials $v_1^{e_1(\mu)}\cdots v_{i-1}^{e_{i-1}(\mu)}$ which occur in $dv_i$, and let $D\ge2$ be an upper bound for the polynomial degrees of the $dv_i$ in the generators. Then
\begin{equation}\label{e:milnorbound}
 \# S_u(B)\ \le\ D\,(2D-1)^{N_1+\dots+N_r-1}.
\end{equation}
\end{theorem}

Here a dga map $R\to B$ means a $\QQ$-linear one; equivalently an $\RR$-linear dga map $R\otimes\RR\to B$. No assumption is made on $H^m(B)$ or on $B$ itself.

\begin{corollary}\label{c:finiteQ}
Let $R$ and $u$ be as in Theorem~\ref{t:finite} and let $B$ be a cdga over $\QQ$ with $\dim_\QQ H^{\abs{v_i}}(B)<\infty$ for all $i$. Then $\{H(f)(u)\mid f\colon R\to B\}$ is finite, with the bound \eqref{e:milnorbound}.
\end{corollary}

\begin{proof}
Apply the theorem to $B\otimes_\QQ\RR$. Its cohomology is $H(B)\otimes\RR$, and $H(B)\to H(B)\otimes\RR$ is injective.
\end{proof}

The proof of Theorem~\ref{t:finite} has three steps. First, every dga map is homotopic to one whose values on the generators lie in fixed finite-dimensional subspaces of $B$ (Section~\ref{ss:normal}). Second, the maps of this special kind form a real algebraic set $\cV$ on which the class of the image of $u$ is a polynomial function $\Phi$ (Section~\ref{ss:variety}). Third, a certificate for $u$ shows that the derivative of $\Phi$ along every smooth curve in $\cV$ vanishes (Section~\ref{ss:derivative}).

\subsection{Normal forms}\label{ss:normal}

Fix $R$ and $B$ as in the theorem. We construct finite-dimensional subspaces $W_i\subseteq B^{\abs{v_i}}$, $i=1,\dots,r$, by recursion. Suppose $W_1,\dots,W_{i-1}$ have been constructed.
\begin{itemize}
\item Let $E_i\subseteq B^{\abs{v_i}+1}$ be the linear span of all products $w_{j_1}w_{j_2}\cdots w_{j_k}$ such that $v_{j_1}v_{j_2}\cdots v_{j_k}$ is a monomial occurring in $dv_i$ and $w_{j_l}\in W_{j_l}$ for each $l$. It is finite-dimensional, of dimension at most $\sum_\mu\prod_{j<i}(\dim W_j)^{e_j(\mu)}$. If $dv_i=0$ then $E_i=0$.
\item Choose a linear map $s_i\colon E_i\cap dB\to B^{\abs{v_i}}$ with $d\circ s_i=\id$.
\item Choose a finite-dimensional subspace $H_i\subseteq Z^{\abs{v_i}}(B)$ which maps isomorphically onto $H^{\abs{v_i}}(B)$; this is where $\beta_i<\infty$ is used.
\item Put $W_i:=s_i(E_i\cap dB)\oplus H_i$. The sum is direct because $d$ is injective on the first summand and zero on the second.
\end{itemize}
By induction $\dim W_i\le N_i$, with $N_i$ as in \eqref{e:Ni}. The spaces $W_i$ depend on choices but not on any map $f$.

\begin{proposition}[Normal form]\label{p:normal}
Every dga map $f\colon R\to B$ is homotopic, through finitely many homotopies, to a dga map $f'$ with $f'(v_i)\in W_i$ for all $i$. In particular $H(f)=H(f')$.
\end{proposition}

\begin{proof}
We show: if $f(v_i)\in W_i$ for all $i<j$, then $f$ is homotopic to a dga map $f'$ with $f'(v_i)=f(v_i)$ for $i<j$ and $f'(v_j)\in W_j$. Applying this for $j=1,\dots,r$ in turn proves the proposition, by Lemma~\ref{l:homotopy}(2).

Since $f(v_i)\in W_i$ for $i<j$, we have $f(dv_j)\in E_j$, and $f(dv_j)=df(v_j)\in dB$. Hence $c:=f(v_j)-s_j(f(dv_j))$ is a cocycle, and we can write $c=h+db$ with $h\in H_j$ and $b\in B^{\abs{v_j}-1}$. Define $F\colon R\to B[t,dt]$ on generators as follows. For $i<j$ put $F(v_i)=f(v_i)$. Put
\[
 F(v_j)=f(v_j)-d(t\,b)=f(v_j)-t\,db-dt\cdot b .
\]
Then $dF(v_j)=df(v_j)=f(dv_j)=F(dv_j)$, the last equality because $dv_j$ involves only earlier generators. For $l>j$ define $F(v_l)$ recursively: suppose $F$ has been defined as a dga map on $\La(v_1,\dots,v_{l-1})$ with $\eps_0F=f$ there. Then $F(dv_l)$ is a cocycle of $B[t,dt]$ with $\eps_0F(dv_l)=f(dv_l)=df(v_l)$, so $F(dv_l)-df(v_l)$ is a cocycle in $\ker\eps_0$. By Lemma~\ref{l:homotopy}(1) it equals $dy_l$ with $y_l\in\ker\eps_0$, and we put $F(v_l)=f(v_l)+y_l$. Then $dF(v_l)=F(dv_l)$ and $\eps_0F(v_l)=f(v_l)$.

The resulting $F$ is a dga map with $\eps_0F=f$. Put $f'=\eps_1F$. Then $f'(v_i)=f(v_i)$ for $i<j$ and
\[
 f'(v_j)=f(v_j)-db=s_j(f(dv_j))+h\in W_j. \qedhere
\]
\end{proof}

\subsection{The variety of maps}\label{ss:variety}

Put $W=W_1\times\dots\times W_r$, a real vector space of dimension at most $N_1+\dots+N_r$. For $w=(w_1,\dots,w_r)\in W$ let $g_w\colon\La(v_1,\dots,v_r)\to B$ be the morphism of graded algebras with $g_w(v_i)=w_i$. It is a dga map if and only if
\begin{equation}\label{e:varietyeq}
 d\,w_i=g_w(dv_i)\qquad(i=1,\dots,r).
\end{equation}
Both sides of \eqref{e:varietyeq} lie in the finite-dimensional space $dW_i+E_i\subseteq B$; the left side is linear in $w$, and the right side is a polynomial map $W\to E_i$ whose degree is at most the degree of $dv_i$ as a polynomial in the generators. After choosing linear coordinates, \eqref{e:varietyeq} becomes a finite system of real polynomial equations of degree at most $D$ in $\dim W$ variables. Let
\[
 \cV:=\{w\in W\mid g_w\text{ is a dga map}\}
\]
be the real algebraic set which it defines.

Now let $z\in R^m$ be a cocycle representing $u$, and let $E_z\subseteq B^m$ be the span of the products $w_{j_1}\cdots w_{j_k}$ over the monomials $v_{j_1}\cdots v_{j_k}$ occurring in $z$ and all $w_{j_l}\in W_{j_l}$. It is finite-dimensional, $w\mapsto g_w(z)$ is a polynomial map $W\to E_z$, and it maps $\cV$ into $E_z\cap Z(B)$. Let $\bar H_z\subseteq H^m(B)$ be the image of $E_z\cap Z(B)$, a finite-dimensional space, and choose a linear map $\lambda\colon E_z\to\bar H_z$ which on $E_z\cap Z(B)$ is the passage to cohomology classes. Then
\begin{equation}\label{e:Phi}
 \Phi\colon W\longrightarrow\bar H_z,\qquad\Phi(w)=\lambda\bigl(g_w(z)\bigr)
\end{equation}
is a polynomial map with $\Phi(w)=H(g_w)(u)$ for $w\in\cV$. By Proposition~\ref{p:normal},
\begin{equation}\label{e:SPhi}
 S_u(B)=\Phi(\cV).
\end{equation}

\subsection{The derivative along a curve}\label{ss:derivative}

\begin{proposition}\label{p:derivative}
Let $\gamma\colon(-\delta,\delta)\to W$ be a $C^1$ curve with values in $\cV$, write $\gamma(t)=(w_1(t),\dots,w_r(t))$ and $f_t=g_{\gamma(t)}$. For each $t$ let $\theta_t\colon R\to B$ be the $f_t$-derivation of degree $0$ with $\theta_t(v_i)=\frac{d}{dt}w_i(t)$. Then:
\begin{enumerate}
\item for every $a\in R$ the curve $t\mapsto f_t(a)$ lies in a finite-dimensional subspace of $B$, is of class $C^1$, and $\frac d{dt}f_t(a)=\theta_t(a)$;
\item $\theta_t$ commutes with $d$, so $L_t:=L_{\theta_t}\colon\Om_R\to B$ is a chain map of dg $R$-modules, where $B$ is an $R$-module through $f_t$;
\item if $P$ is a certificate for $z$, then $\frac d{dt}f_t(z)=d\,L_t(P)$, and therefore $\frac d{dt}\Phi(\gamma(t))=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) It suffices to treat a monomial $a=v_{i_1}\cdots v_{i_k}$. Then $f_t(a)=w_{i_1}(t)\cdots w_{i_k}(t)$ is the composite of the $C^1$ curve $\gamma$ with a multilinear map between finite-dimensional spaces, and the product rule gives $\frac d{dt}f_t(a)=\sum_jw_{i_1}(t)\cdots\dot w_{i_j}(t)\cdots w_{i_k}(t)$. No signs appear, because $\frac d{dt}$ has degree zero and the factors are not reordered. This is the value at $a$ of the $f_t$-derivation extending $v_i\mapsto\dot w_i(t)$, by the formula in the proof of Lemma~\ref{l:dergen}(2).

(2) By Proposition~\ref{p:universal}(3) it suffices to check $\theta_t(dv_i)=d\theta_t(v_i)$. Differentiate the identity $d\,w_i(t)=f_t(dv_i)$, valid because $\gamma(t)\in\cV$. The left side is the image of the $C^1$ curve $w_i(t)$ under the linear map $d\colon W_i\to B$, so its derivative is $d\,\dot w_i(t)=d\theta_t(v_i)$. The derivative of the right side is $\theta_t(dv_i)$ by (1). The second assertion is Proposition~\ref{p:universal}(2).

(3) By (1), (2) and Proposition~\ref{p:universal}(1),
\[
 \tfrac d{dt}f_t(z)=\theta_t(z)=L_t(\pa z)=L_t(dP)=d\,L_t(P).
\]
The curve $t\mapsto f_t(z)$ lies in $E_z\cap Z(B)$, hence so does its derivative, and we have just seen that the derivative is a coboundary of $B$. Therefore $\frac d{dt}\Phi(\gamma(t))=\lambda\bigl(\frac d{dt}f_t(z)\bigr)$ is the cohomology class of a coboundary, which is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:finite}]
By Theorem~\ref{t:rag}(1), $\cV$ is a finite disjoint union of connected $C^\infty$ submanifolds $\cV_1,\dots,\cV_q$ of $W$. Every tangent vector of $\cV_p$ is the velocity of a $C^1$ curve in $\cV_p$, so by Proposition~\ref{p:derivative}(3) the differential of the smooth map $\Phi|_{\cV_p}$ vanishes identically. As $\cV_p$ is connected, $\Phi$ is constant on $\cV_p$. Hence $\Phi(\cV)$ has at most $q$ elements, and $S_u(B)$ is finite by \eqref{e:SPhi}.

For the bound, note that $\Phi\colon\cV\to\bar H_z$ is continuous with finite image, hence locally constant, hence constant on each connected component of $\cV$. Thus $\#S_u(B)$ is at most the number of connected components of $\cV$, which is at most $D(2D-1)^{\dim W-1}$ by Theorem~\ref{t:rag}(2), and $\dim W\le N_1+\dots+N_r$.
\end{proof}

\begin{remark}\label{r:finiteremarks}
(1) The theorem and its proof remain valid when $u$ is replaced by finitely many infinitesimally rigid classes simultaneously, and more generally the map $f\mapsto H(f)|_{\mathcal R(R)^{\le m}}$ takes finitely many values for each $m$; the bound \eqref{e:milnorbound} does not change.

(2) The hypothesis on $B$ cannot be dropped. If $B=\prod_{k\in\NN}R$ and $u\ne0$ is any class of positive degree, the maps $R\to B$ which are the identity on the factors in a subset $K\subseteq\NN$ and the augmentation followed by the unit on the others give infinitely many images of $u$.

(3) By Proposition~\ref{p:tangent} the hypothesis on $u$ cannot be weakened either: if $u$ is not infinitesimally rigid, then $B=R\ltimes\Om_R$ has cohomology of finite type and $S_u(B)$ is infinite. Thus, for a finitely generated Sullivan algebra $R$ over $\QQ$ and $u\in H^m(R)$,
\[
 u\in\mathcal R(R)\iff S_u(B)\text{ is finite for every cdga $B$ whose cohomology is of finite type.}
\]

(4) The proof shows a little more than finiteness: the function $w\mapsto H(g_w)(u)$ is constant on every connected component of the real variety of normalised maps. One may view Theorem~\ref{t:finite} as the statement that the class $H(f)(u)$ is a locally constant function on the ``moduli space'' of dga maps $R\to B$, and the certificate $P$ as an explicit reason for the vanishing of its differential.
\end{remark}

\subsection{Consequences for spaces}\label{ss:finspaces}

\begin{definition}\label{d:rigidclass}
Let $T$ be a topological space. A class $u\in H^m(T;\QQ)$ is \emph{rigid} if for every finite CW complex $X$ the set $\{f^*u\mid f\colon X\to T\text{ continuous}\}\subseteq H^m(X;\QQ)$ is finite.
\end{definition}

\begin{theorem}\label{t:spaces}
Let $T$ be a simply connected space whose rational cohomology is of finite type, with minimal model $m_T\colon R=(\La V,d)\to\APL(T)$. Let $u\in H^m(T;\QQ)$ be a class which corresponds to an infinitesimally rigid class of $R$. Let $X$ be any topological space such that $H^k(X;\QQ)$ is finite-dimensional for every $k\le m$ with $V^k\ne0$. Then
\[
 \{f^*u\mid f\colon X\to T\text{ continuous}\}\subseteq H^m(X;\QQ)
\]
is finite, of cardinality at most the bound \eqref{e:milnorbound} computed for $\trunc Rm$ and the Betti numbers of $X$. In particular $u$ is rigid.
\end{theorem}

\begin{proof}
By Lemma~\ref{l:omegatrunc} the class of $u$ is infinitesimally rigid in the finitely generated Sullivan algebra $\trunc Rm$, whose generators have degrees $k\le m$ with $V^k\ne0$. A map $f\colon X\to T$ gives the dga map $\APL(f)\circ m_T|_{\trunc Rm}\colon\trunc Rm\to\APL(X)$, and under the natural isomorphism \eqref{e:apl} the image of $u$ under this map is $f^*u$. Apply Corollary~\ref{c:finiteQ} with $B=\APL(X)$.
\end{proof}

Note that $X$ is not required to be simply connected, nilpotent, or of finite type: only the functoriality of $\APL$ and the isomorphism \eqref{e:apl} are used, and no model of $X$ is needed.

\begin{corollary}\label{c:mfdfinite}
Let $T$ be a simply connected $n$-manifold whose fundamental class $\omega_T\in H^n(T;\QQ)$ corresponds to an infinitesimally rigid class of its minimal model. Then $T$ is strongly inflexible. More precisely, for every $n$-manifold $M$ the number of elements of $\Dset(M,T)$ is at most the bound \eqref{e:milnorbound} for $\trunc Rn$ and the Betti numbers of $M$ in the degrees $k\le n$ with $\pi_k(T)\otimes\QQ\ne0$.
\end{corollary}

\begin{proof}
By \eqref{e:deg} the map $\Dset(M,T)\to H^n(M;\QQ)$, $\deg f\mapsto f^*\omega_T$, is injective, and Theorem~\ref{t:spaces} applies.
\end{proof}
\section{Duality, weights and the main theorem}\label{s:main}

Throughout this section $R=(\La V,d)$ is a simply connected minimal Sullivan algebra over $\QQ$ of finite type with Poincar\'e duality cohomology of formal dimension $n$, and $\nu\in R^n$ is a fundamental cocycle (Definition~\ref{d:pd}). We fix a linear map
\[
 \eps\colon R\to\QQ\quad\text{of degree }-n,\qquad\eps(dR^{n-1})=0,\quad\eps(\nu)=1 .
\]

\subsection{Differentials are dual to derivations}\label{ss:duality}

\begin{theorem}[Duality]\label{t:duality}
For every integer $p$ the pairing
\[
 H^p(\Der R)\otimes H^{n-p}(\Om_R)\longrightarrow\QQ,\qquad[L]\otimes[\omega]\longmapsto\eps\bigl(L(\omega)\bigr),
\]
is perfect, where a class in $H^p(\Der R)$ is represented by an $R$-linear map $L\colon\Om_R\to R$ of degree $p$ with $dL=(-1)^pLd$. Both spaces are finite-dimensional.
\end{theorem}

\begin{proof}
Let $R^\sharp$ be the graded vector space with $(R^\sharp)^k=\Hom_\QQ(R^{n-k},\QQ)$. It is a dg $R$-module with
\[
 (r\phi)(a)=(-1)^{\abs r\abs\phi}\phi(ra),\qquad(d\phi)(a)=(-1)^{\abs\phi+1}\phi(da);
\]
associativity of the action and the Leibniz rule $d(r\phi)=(dr)\phi+(-1)^{\abs r}r\,d\phi$ are verified by a direct computation. Since $\QQ$ is a field, $H^k(R^\sharp)=\Hom_\QQ(H^{n-k}(R),\QQ)$. Define
\[
 \Phi\colon R\to R^\sharp,\qquad\Phi(s)(a)=\eps(sa).
\]
Then $\Phi$ has degree $0$; it is $R$-linear, because $(r\Phi(s))(a)=(-1)^{\abs r\abs s}\eps(sra)=\eps(rsa)$; and it is a chain map, because $\eps(d(sa))=0$ gives $\eps((ds)a)=(-1)^{\abs s+1}\eps(s\,da)$. On cohomology, $H(\Phi)$ sends $[s]\in H^k(R)$ to the functional $[a]\mapsto\eps(sa)$ on $H^{n-k}(R)$. Poincar\'e duality says precisely that $H(\Phi)$ is an isomorphism.

Since $\Om_R$ is semifree (Section~\ref{ss:derduality}), Proposition~\ref{p:semifree} shows that
\[
 \Phi_*\colon\Hom_R(\Om_R,R)\longrightarrow\Hom_R(\Om_R,R^\sharp)
\]
is a quasi-isomorphism. Next, evaluation at $1\in R$ is an isomorphism of complexes
\[
 \Hom_R(\Om_R,R^\sharp)\xrightarrow{\ \cong\ }\Om_R^\sharp,\qquad L\longmapsto\bigl(\omega\mapsto L(\omega)(1)\bigr),
\]
where $\Om_R^\sharp$ is the complex with $(\Om_R^\sharp)^p=\Hom_\QQ(\Om_R^{n-p},\QQ)$ and differential $\lambda\mapsto(-1)^{p+1}\lambda\circ d$. Its inverse sends $\lambda$ to the map $\omega\mapsto(a\mapsto\lambda(\omega a))$; that this is $R$-linear of the right degree is checked using $\omega a=(-1)^{\abs\omega\abs a}a\omega$, and compatibility with the differentials holds because $(dL(\omega))(1)=\pm L(\omega)(d1)=0$. Finally $H^p(\Om_R^\sharp)=\Hom_\QQ(H^{n-p}(\Om_R),\QQ)$. The composite isomorphism
\[
 H^p(\Der R)\longrightarrow\Hom_\QQ\bigl(H^{n-p}(\Om_R),\QQ\bigr)
\]
sends $[L]$ to the functional $[\omega]\mapsto\Phi(L(\omega))(1)=\eps(L(\omega))$. Finite-dimensionality of $H^{n-p}(\Om_R)$ holds because $\Om_R$ is of finite type (Proposition~\ref{p:omega}).
\end{proof}

\begin{corollary}\label{c:dualitytop}
Let $u\in H^m(R)$. Then $u$ is infinitesimally rigid if and only if $\Theta(u)=0$ in $H^n(R)$ for every derivation $\Theta$ of $R$ of degree $n-m$ with $d\Theta=(-1)^{n-m}\Theta d$. In particular, the fundamental class $[\nu]$ is infinitesimally rigid if and only if
\[
 \theta[\nu]=0\quad\text{for every degree-zero derivation $\theta$ of $R$ commuting with $d$.}
\]
\end{corollary}

\begin{proof}
Let $z$ be a cocycle representing $u$. By Theorem~\ref{t:duality} with $p=n-m$, the class $[\pa z]\in H^m(\Om_R)$ vanishes if and only if $\eps(L(\pa z))=0$ for all cocycles $L$ of degree $n-m$ in $\Der R$. As in Proposition~\ref{p:universal}, $L\mapsto\Theta=L\circ\pa$ identifies these cocycles with the derivations of degree $n-m$ which commute with $d$ in the graded sense, and $\eps(L(\pa z))=\eps(\Theta(z))$. Since $\eps$ induces an isomorphism $H^n(R)\cong\QQ$, the condition says $[\Theta(z)]=0$.
\end{proof}

\begin{remark}\label{r:sullivander}
For $p<0$ the groups $H^p(\Der R)$ are, by a theorem of Sullivan \cite[Section~11]{Sul}, the rational homotopy groups $\pi_{-p}$ of the identity component of the monoid of self-equivalences of the corresponding space; $H^1(\Der R)$ is the space of infinitesimal deformations of the differential \cite{SS}; and $H^0(\Der R)$ is the Lie algebra of the group of homotopy classes of automorphisms. Theorem~\ref{t:duality} identifies all of them with the duals of the cohomology groups of $\Om_R$, in complementary degrees. Only the case $p=0$ of the theorem is needed for the main results.
\end{remark}

\subsection{From derivations to weights}\label{ss:derweights}

The \emph{normalised trace} is the map $\pi\colon\Qbar\to\QQ$, $\pi(\mu)=[K:\QQ]^{-1}\tr_{K/\QQ}(\mu)$ for any number field $K$ containing $\mu$. By transitivity of the trace it does not depend on $K$; it is $\QQ$-linear, invariant under $\Gal(\Qbar/\QQ)$, and restricts to the identity on $\QQ$.

\begin{proposition}\label{p:derweight}
Let $R'$ be a finitely generated simply connected minimal Sullivan algebra over $\QQ$, let $\theta$ be a degree-zero derivation of $R'$ commuting with $d$, and let $c\in H^m(R')$ be a nonzero class with $\theta(c)=\lambda c$ for some $\lambda\ne0$. Then $R'$ has a weight in which $c$ is homogeneous of nonzero weight.
\end{proposition}

\begin{proof}
Note that $\lambda\in\QQ$. The derivation $\theta$ preserves each finite-dimensional space $R'^k$. Let $\theta_s$ be the map which on each $R'^k$ is the semisimple part of $\theta|_{R'^k}$ (Section~\ref{ss:jordan}), and for $\mu\in\Qbar$ let $R'_\mu\subseteq R'\otimes\Qbar$ be the sum of the generalised $\mu$-eigenspaces of $\theta$ on the $R'^k\otimes\Qbar$. Applying Lemma~\ref{l:jordander}(1) to the finite-dimensional quotient algebras $R'/R'^{>K}$, for all $K$, we get
\[
 R'\otimes\Qbar=\bigoplus_\mu R'_\mu,\qquad R'_\mu R'_{\mu'}\subseteq R'_{\mu+\mu'},\qquad dR'_\mu\subseteq R'_\mu .
\]
Hence $H(R')\otimes\Qbar=\bigoplus_\mu H(R'_\mu)$, and $\theta$ acts on $H(R'_\mu)$ with the single eigenvalue $\mu$. Since $c$ is an eigenvector with eigenvalue $\lambda$, it lies in $H^m(R'_\lambda)$.

Let $N$ be the largest degree of a generator and let $\Gamma\subseteq\Qbar$ be the additive subgroup generated by the finitely many eigenvalues of $\theta$ on $\bigoplus_{k\le N}R'^k$. Every $R'^k\otimes\Qbar$ is spanned by products of generalised eigenvectors lying in degrees at most $N$, so $R'_\mu=0$ unless $\mu\in\Gamma$. The group $\pi(\Gamma)\subseteq\QQ$ is finitely generated, hence contained in $\frac1M\ZZ$ for some integer $M\ge1$. Define a $\Qbar$-linear map $E$ of $R'\otimes\Qbar$ by
\[
 E(a)=M\pi(\mu)\,a\qquad(a\in R'_\mu).
\]
Because $\pi$ is additive, $E$ is a derivation; it commutes with $d$; and it commutes with the action of $\Gal(\Qbar/\QQ)$, because $\sigma(R'_\mu)=R'_{\sigma(\mu)}$ and $\pi(\sigma\mu)=\pi(\mu)$. Therefore $E$ preserves $R'=(R'\otimes\Qbar)^{\Gal}$. On each $R'^k$ it is diagonalisable over $\Qbar$ with integer eigenvalues, hence diagonalisable over $\QQ$. Its eigenspaces $R'^k_w$, $w\in\ZZ$, form a weight on $R'$ in the sense of Definition~\ref{d:weight}. Finally $c\in H^m(R'_\lambda)$ is homogeneous of weight $M\pi(\lambda)=M\lambda\ne0$.
\end{proof}

The analogous statement for automorphisms is not needed for the main theorem, but it gives a second, purely algebraic proof of one of its implications, and we include it for that reason.

\begin{proposition}\label{p:autweight}
Let $R'$ be as in Proposition~\ref{p:derweight}, let $\varphi$ be a dga automorphism of $R'$, and let $c\in H^m(R')$ be a nonzero class with $H(\varphi)(c)=\delta c$ for some $\delta\in\QQ\setminus\{0,1,-1\}$. Then $R'$ has a weight in which $c$ is homogeneous of nonzero weight.
\end{proposition}

\begin{proof}
Argue as before with the multiplicative Jordan decomposition and Lemma~\ref{l:jordander}(2): over $\Qbar$ we get $R'\otimes\Qbar=\bigoplus_{\mu\in\Qbar^\times}R'_\mu$ with $R'_\mu R'_{\mu'}\subseteq R'_{\mu\mu'}$ and $dR'_\mu\subseteq R'_\mu$, and $c\in H^m(R'_\delta)$. The $\mu$ which occur lie in the multiplicative group generated by the eigenvalues of $\varphi$ in degrees at most $N$; let $K$ be a finite Galois extension of $\QQ$ containing these eigenvalues. Choose a prime $p$ with $v_p(\delta)\ne0$, which exists because $\delta\ne\pm1$, and put
\[
 \ell\colon K^\times\to\ZZ,\qquad\ell(\mu)=v_p\bigl(N_{K/\QQ}(\mu)\bigr).
\]
This is a Galois-invariant homomorphism with $\ell(\delta)=[K:\QQ]\,v_p(\delta)\ne0$. The map $E$ acting as $\ell(\mu)$ on $R'_\mu$ is a derivation commuting with $d$ and with the Galois action, and one concludes as in the proof of Proposition~\ref{p:derweight}.
\end{proof}

\subsection{Extension from a truncation}\label{ss:extension}

By Lemma~\ref{l:trunccoh}, $H^k(\trunc RN)=H^k(R)$ for $k\le N$, and for $N\ge n$ the differential induces an isomorphism $V^{N+1}\cong H^{N+2}(\trunc RN)$, since $H^k(R)=0$ for $k>n$. Thus $R$ is obtained from $\trunc Rn$ by successively killing all cohomology above the dimension, and every structure on $\trunc Rn$ extends:

\begin{lemma}\label{l:extend}
Let $N\ge n$.
\begin{enumerate}
\item Every dga map $\varphi\colon\trunc RN\to\trunc RN$ extends to a dga map $R\to R$.
\item Every degree-zero derivation of $\trunc RN$ commuting with $d$ extends to such a derivation of $R$.
\item Every weight on $\trunc RN$ extends to a weight on $R$.
\end{enumerate}
Conversely, every dga endomorphism of $R$, and every degree-zero derivation of $R$, preserves $\trunc RN$. The extensions and restrictions induce the same maps on $H^k$ for $k\le N$.
\end{lemma}

\begin{proof}
The converse statement holds because $\trunc RN$ is generated by the elements of $R$ of degree at most $N$. For the extensions it suffices to pass from $\trunc RN$ to $\trunc R{N+1}=\trunc RN\otimes\La V^{N+1}$ and to iterate.

(1) Let $v$ run through a basis of $V^{N+1}$. The element $\varphi(dv)$ is a cocycle in $\trunc RN^{N+2}$, so by Lemma~\ref{l:trunccoh} there are $v'\in V^{N+1}$ and $r\in\trunc RN^{N+1}$ with $\varphi(dv)=d(v'+r)$. Put $\varphi(v)=v'+r$.

(2) The same argument applies to the cocycle $\theta(dv)$; a derivation which commutes with $d$ on generators commutes with $d$ (Proposition~\ref{p:universal}(3)).

(3) A weight on $\trunc RN$ induces a decomposition of $H^{N+2}(\trunc RN)$. Choose a basis $(c_j)$ of this space consisting of homogeneous classes, of weights $w_j$, and homogeneous cocycles $z_j$ representing them. By Lemma~\ref{l:trunccoh} there is a basis $(v_j)$ of $V^{N+1}$ with $[dv_j]=c_j$, so $dv_j=z_j+dr_j$ with $r_j\in\trunc RN^{N+1}$. The elements $v_j':=v_j-r_j$ are again free generators of $\trunc R{N+1}$ over $\trunc RN$, by \eqref{e:trunc}, and $dv_j'=z_j$. Declaring $v_j'$ homogeneous of weight $w_j$ extends the weight to $\trunc R{N+1}$.
\end{proof}

In particular the set of degrees of dga endomorphisms is the same for $R$ and for the finitely generated algebra $\trunc Rn$.

\subsection{The main theorem}\label{ss:mainthm}

\begin{theorem}\label{t:main}
Let $R$ be a simply connected minimal Sullivan algebra over $\QQ$ of finite type with Poincar\'e duality cohomology of formal dimension $n$ and fundamental cocycle $\nu$. The following are equivalent.
\begin{enumerate}
\item[\textup{(a)}] $R$ is rationally inflexible: the degrees of the dga endomorphisms of $R$ form a finite set.
\item[\textup{(b)}] $R$ has no weight in which $[\nu]$ has nonzero weight.
\item[\textup{(c)}] Every degree-zero derivation $\theta$ of $R$ commuting with $d$ satisfies $\theta[\nu]=0$; that is, $H^0(\Der R)$ acts trivially on $H^n(R)$.
\item[\textup{(d)}] The fundamental class is infinitesimally rigid: $[\pa\nu]=0$ in $H^n(\Om_R)$.
\item[\textup{(e)}] For every cdga $B$ over $\QQ$ or over $\RR$ such that $H^k(B)$ is finite-dimensional for each $k\le n$ with $V^k\ne0$, the set $\{H(f)[\nu]\mid f\colon R\to B\text{ a dga map}\}\subseteq H^n(B)$ is finite.
\end{enumerate}
\end{theorem}

Note that in a weight on $R$ the class $[\nu]$ is automatically homogeneous, because $H^n(R)=\bigoplus_wH^n(R_w)$ is one-dimensional.

\begin{proof}
(a)$\Rightarrow$(b). If $R$ has a weight in which $[\nu]$ has weight $w\ne0$, the automorphisms $\varphi_t$ of \eqref{e:phit}, $t\in\QQ^\times$, have the infinitely many degrees $t^w$.

(b)$\Rightarrow$(c). Suppose $\theta$ is a degree-zero derivation commuting with $d$ and $\theta[\nu]\ne0$. Since $H^n(R)$ is one-dimensional, $\theta[\nu]=\lambda[\nu]$ with $\lambda\ne0$. The restriction of $\theta$ to $\trunc Rn$ and the class $c=[\nu]\in H^n(\trunc Rn)=H^n(R)$ satisfy the hypotheses of Proposition~\ref{p:derweight}, which gives a weight on $\trunc Rn$ with $c$ of nonzero weight. By Lemma~\ref{l:extend}(3) it extends to a weight on $R$, in which $[\nu]$ has the same nonzero weight.

(c)$\Leftrightarrow$(d) is Corollary~\ref{c:dualitytop}.

(d)$\Rightarrow$(e). By Lemma~\ref{l:omegatrunc}, $[\nu]$ is infinitesimally rigid in the finitely generated Sullivan algebra $\trunc Rn$. A dga map $f\colon R\to B$ restricts to $\trunc Rn$, and Theorem~\ref{t:finite} and Corollary~\ref{c:finiteQ} apply to the restrictions.

(e)$\Rightarrow$(a). Take $B=R$; its cohomology is finite-dimensional.
\end{proof}

\begin{remark}[A second proof of (b)$\Rightarrow$(a)]\label{r:secondproof}
The implication from (b) to (a) obtained above passes through the finiteness theorem, and hence through real algebraic geometry. It also has a direct proof. Suppose $\varphi\colon R\to R$ has degree $\delta\notin\{0,\pm1\}$. By Lemma~\ref{l:degiso}, $\varphi$ is an automorphism, and it restricts to an automorphism of $\trunc Rn$. Proposition~\ref{p:autweight} gives a weight on $\trunc Rn$ in which $[\nu]$ has nonzero weight, and Lemma~\ref{l:extend}(3) extends it to $R$. Thus the equivalence of (a), (b) and (c) is elementary; the content of the theorem is that these conditions are equivalent to (d), which can be tested by linear algebra, and that they imply (e).
\end{remark}

\begin{remark}[On the literature]\label{r:mainlit}
The implication (a)$\Rightarrow$(b) is \cite[Corollary~2.7]{CMV}. Conditions (d) and (e), and the equivalences with them, are new. For the algebras of Arkowitz--Lupton and Crowley--L\"oh, which are known to satisfy (a), the theorem implies (e); this contradicts \cite[Theorems~5.2 and~5.4]{CMV}, where dga maps from these algebras to a cdga with positive weight are claimed to be nonzero on the fundamental class. The discrepancy is analysed in Section~\ref{s:cmv}.
\end{remark}

\subsection{Rigid classes are invisible to derivations}\label{ss:annihilation}

The implication (d)$\Rightarrow$(c) has the following more general form, which shows directly why maps into algebras with positive weights cannot detect an infinitesimally rigid class. Here $R$ may be an arbitrary Sullivan algebra over a field $\kk$ of characteristic zero.

\begin{theorem}[Derivation annihilation]\label{t:annihilation}
Let $R$ be a Sullivan algebra, $z\in R^m$ a cocycle with certificate $P\in\Om_R^{m-1}$, $f\colon R\to B$ a dga map into a cdga, and $\theta$ a degree-zero derivation of $B$ commuting with $d$. Then
\[
 \theta\bigl(f(z)\bigr)=d\,L(P),
\]
where $L\colon\Om_R\to B$ is the $R$-linear map with $L(r\dot v_i)=f(r)\,\theta(f(v_i))$.
\end{theorem}

\begin{proof}
The composite $\theta\circ f$ is an $f$-derivation of degree $0$ commuting with $d$, and $L=L_{\theta f}$ in the notation of Proposition~\ref{p:universal}. By that proposition $L$ is a chain map and $L\circ\pa=\theta\circ f$. Hence $\theta(f(z))=L(\pa z)=L(dP)=dL(P)$.
\end{proof}

\begin{corollary}\label{c:weightzero}
In the situation of Theorem~\ref{t:annihilation}, suppose that $B$ carries a weight and write $f(z)=\sum_wc_w$ with $c_w\in B_w$. Then each $c_w$ is a cocycle, $c_w$ is a coboundary for every $w\ne0$, and $[f(z)]=[c_0]$. If the weight is positive and $m>0$, then $[f(z)]=0$.
\end{corollary}

\begin{proof}
Since $d$ preserves the weight, each $c_w$ is a cocycle. Apply Theorem~\ref{t:annihilation} to the Euler derivation: $\sum_ww\,c_w=dL(P)$, and comparing components of weight $w$ gives $c_w=d\bigl(w^{-1}L(P)_w\bigr)$ for $w\ne0$. If the weight is positive then $B_0=B^0$, so $c_0=0$ when $m>0$.
\end{proof}

\begin{corollary}\label{c:nopositive}
Let $R$ be rationally inflexible, as in Theorem~\ref{t:main}. Then $H(f)[\nu]=0$ for every dga map $f$ from $R$ to a cdga with a positive weight. In particular the hypothesis of the non-rigidity criterion \cite[Theorem~A]{CMV} is never satisfied by a rationally inflexible algebra.
\end{corollary}
\section{Strongly inflexible manifolds}\label{s:manifolds}

We now draw the consequences of Theorems~\ref{t:finite} and~\ref{t:main} for manifolds.

\subsection{Rational inflexibility implies strong inflexibility}\label{ss:AimpliesB}

\begin{theorem}\label{t:strong}
Let $T$ be a simply connected closed $n$-manifold which is rationally inflexible. Then:
\begin{enumerate}
\item For every topological space $X$ such that $H^k(X;\QQ)$ is finite-dimensional for all $k\le n$ with $\pi_k(T)\otimes\QQ\ne0$, the set of pullbacks $\{f^*\omega_T\mid f\colon X\to T\}\subseteq H^n(X;\QQ)$ is finite. In particular $\omega_T$ is a rigid class.
\item $T$ is strongly inflexible.
\item For every $n$-manifold $M$, the number of elements of $\Dset(M,T)$ is bounded by an explicit function of the Betti numbers $b_k(M)$, $k\le n$, $\pi_k(T)\otimes\QQ\ne0$, namely the bound \eqref{e:milnorbound} for the algebra $\trunc Rn$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $R$ be the minimal model of $T$. By Theorem~\ref{t:main}, (a)$\Rightarrow$(d), the fundamental class of $R$ is infinitesimally rigid. Now (1) is Theorem~\ref{t:spaces}, and (2), (3) are Corollary~\ref{c:mfdfinite}.
\end{proof}

Thus for a simply connected closed manifold we have the implications
\begin{equation}\label{e:chain}
 \text{rationally inflexible}\ \Longrightarrow\ \text{strongly inflexible}\ \Longrightarrow\ \text{inflexible}.
\end{equation}
At least one of the two implications cannot be reversed: in Section~\ref{ss:gap} we construct simply connected closed manifolds which are inflexible but not rationally inflexible. We do not know which of the two implications fails for them; see Question~\ref{q:converse}.

The two notions of rigidity of the fundamental class are related as follows.

\begin{lemma}\label{l:strongrigid}
An $n$-manifold $T$ is strongly inflexible if and only if $\omega_T$ is a rigid class in the sense of Definition~\ref{d:rigidclass}.
\end{lemma}

\begin{proof}
If $\omega_T$ is rigid, then $\Dset(M,T)$ is finite for every $n$-manifold $M$ by \eqref{e:deg}, since a closed manifold has the homotopy type of a finite CW complex. Conversely let $T$ be strongly inflexible and $X$ a finite CW complex. Choose a basis $\xi_1,\dots,\xi_b$ of $H_n(X;\QQ)$. By Thom's theorem \cite[Theorem~3.1(1)]{CL} there are $n$-manifolds $M_j$, maps $g_j\colon M_j\to X$ and nonzero rationals $a_j$ with $\xi_j=a_j\,(g_j)_*[M_j]$. For $f\colon X\to T$,
\[
 \seq{f^*\omega_T,\xi_j}=a_j\deg(f\circ g_j)\in a_j\cdot\Dset(M_j,T),
\]
a finite set. Since $f^*\omega_T$ is determined by its values on the $\xi_j$, there are finitely many possibilities for it.
\end{proof}

\subsection{Inheritance}\label{ss:inherit}

\begin{proposition}[Domination]\label{p:domination}
Let $T$ be a strongly inflexible $n$-manifold and let $g\colon T'\to T$ be a map of nonzero degree from an $n$-manifold $T'$. Then $T'$ is strongly inflexible. In particular $T\#N$ is strongly inflexible for every $n$-manifold $N$.
\end{proposition}

\begin{proof}
For $f\colon M\to T'$ we have $\deg f=\deg(g\circ f)/\deg g$, and $\deg(g\circ f)$ ranges over the finite set $\Dset(M,T)$. The collapse map $T\#N\to T$ has degree one.
\end{proof}

The algebraic counterpart is equally short, but it has a consequence which is not obvious from the definition of rational inflexibility.

\begin{proposition}\label{p:ratdomination}
Let $R$ and $R'$ be simply connected minimal Sullivan algebras over $\QQ$ of finite type with Poincar\'e duality cohomology of the same formal dimension $n$, and let $\gamma\colon R\to R'$ be a dga map with $H(\gamma)[\nu]\ne0$. If $R$ is rationally inflexible, then so is $R'$.
\end{proposition}

\begin{proof}
We may assume $H(\gamma)[\nu]=[\nu']$. By Proposition~\ref{p:rigidalg}(2) the class $[\nu']=H(\gamma)[\nu]$ is infinitesimally rigid, and Theorem~\ref{t:main}, (d)$\Rightarrow$(a), applies to $R'$.
\end{proof}

\begin{corollary}[Connected sums]\label{c:connsum}
Let $T$ be a simply connected rationally inflexible $n$-manifold, $n\ge3$, and $N$ any simply connected $n$-manifold. Then $T\#N$ is simply connected and rationally inflexible, hence strongly inflexible.
\end{corollary}

\begin{proof}
The collapse map $c\colon T\#N\to T$ has degree one, so it induces a dga map between the minimal models as in Proposition~\ref{p:ratdomination}, by \eqref{e:mapmodel} and Theorem~\ref{t:minimal}(3).
\end{proof}

Crowley and L\"oh proved that $T\#N_1\#\dots\#N_r$ is inflexible under the additional hypotheses that $\pi_{n-1}(T)\otimes\QQ=0$ and that the rational degree sets of the $N_j$ into $T$ are finite \cite[Theorem~II.1]{CL}. Corollary~\ref{c:connsum} needs no hypothesis on $N$ and gives the stronger conclusion.

\begin{proposition}[Products]\label{p:products}
Let $R_1,R_2$ be simply connected minimal Sullivan algebras over $\QQ$ of finite type with Poincar\'e duality cohomology. Then $R_1\otimes R_2$ is rationally inflexible if and only if both $R_1$ and $R_2$ are. Consequently a product $T_1\times T_2$ of simply connected closed manifolds is rationally inflexible if and only if both factors are, and in that case it is strongly inflexible.
\end{proposition}

\begin{proof}
$R_1\otimes R_2$ is a simply connected minimal Sullivan algebra of finite type, its cohomology satisfies Poincar\'e duality with fundamental cocycle $\nu_1\otimes\nu_2$, and it is the minimal model of $T_1\times T_2$ when $R_i$ is the minimal model of $T_i$ \cite[Section~12]{FHT}. If both factors are rationally inflexible, then $[\nu_1]$ and $[\nu_2]$ are infinitesimally rigid by Theorem~\ref{t:main}, hence so is $[\nu_1\otimes\nu_2]$ by Proposition~\ref{p:rigidalg}(4), and $R_1\otimes R_2$ is rationally inflexible by Theorem~\ref{t:main} again. Conversely, if $R_1$, say, has a weight in which $[\nu_1]$ has nonzero weight, give $R_2$ the trivial weight; the product weight on $R_1\otimes R_2$ gives $[\nu_1\otimes\nu_2]$ a nonzero weight.
\end{proof}

For comparison: it was known that the powers $T^k$ are inflexible when $T$ has minimal model $\cA_2$, $\cA_3$ or $\cA_4$ \cite[Theorem~II.5]{CL}, by an argument specific to these algebras which does not apply to $\cA_1$; and it is remarked in \cite[Section~1 and Appendix~II]{CL} that in general it is not clear whether products and connected sums of inflexible manifolds are inflexible. On the level of rational models, Proposition~\ref{p:products} and Corollary~\ref{c:connsum} settle both questions.

\begin{corollary}\label{c:semigroup}
The set
\[
 \mathcal D:=\{n\ge1\mid\text{there is a simply connected closed rationally inflexible $n$-manifold}\}
\]
is closed under addition, and for every $n\in\mathcal D$ there are simply connected strongly inflexible closed manifolds of dimension $n$.
\end{corollary}

\subsection{Source-dependence is unavoidable}\label{ss:source}

For a strongly inflexible manifold the sets $\Dset(M,T)$ are finite, but they are not uniformly bounded.

\begin{proposition}\label{p:connsumdegrees}
Let $T$ be any $n$-manifold and $k\ge1$. Then $\Dset(\#_kT,T)\supseteq\{0,1,\dots,k\}$.
\end{proposition}

\begin{proof}
Compose the pinch map $\#_kT\to\bigvee_kT$ with the map which is the identity on $j$ of the wedge summands and constant on the others; the composite has degree $j$.
\end{proof}

In Theorem~\ref{t:strong}(3) the bound depends on the Betti numbers of $M$; for $M=\#_kT$ they grow linearly in $k$, in accordance with Proposition~\ref{p:connsumdegrees}. Whether the \emph{size} of the elements of $\Dset(M,T)$, and not only their number, can be bounded in terms of the Betti numbers of $M$ is discussed in Section~\ref{s:quant}.
\section{Explicit certificates}\label{s:cert}

By Theorem~\ref{t:main} every rationally inflexible Poincar\'e duality algebra has a certificate: an element $P\in\Om_R^{n-1}$ with $dP=\pa\nu$. The theorem gives no formula for it. In this section we write certificates down for the four basic examples and verify them by hand. This serves three purposes. First, it makes the strong inflexibility of these manifolds independent of the proofs of rational inflexibility in the literature and of the duality theorem: given $P$, only the finiteness theorem of Section~\ref{s:finite} is used. Second, a certificate is exactly what is needed to write down the explicit coboundaries of Section~\ref{s:cmv}. Third, the computations illustrate that condition (d) of Theorem~\ref{t:main} is a practical test.

\subsection{The four algebras}\label{ss:four}

All four algebras have the same shape. The generators are
\[
 x,\ y\ \text{(even degrees)},\qquad a,\ b,\ c,\ z\ \text{(odd degrees)},
\]
with differential
\begin{equation}\label{e:family}
 dx=dy=0,\qquad da=x^3y,\quad db=x^2y^2,\quad dc=xy^3,\qquad dz=h\,w+x^{p}+y^{q},
\end{equation}
where $h$ is a monomial in $x,y$ and
\begin{equation}\label{e:w}
 w=y^2ab-xy\,ac+x^2bc=\alpha\beta,\qquad\alpha=xb-ya,\quad\beta=xc-yb .
\end{equation}
One checks $d\alpha=d\beta=0$, so $dw=0$. The degrees must satisfy $\abs a=3\abs x+\abs y-1$, $\abs b=2\abs x+2\abs y-1$, $\abs c=\abs x+3\abs y-1$ and $\abs z=p\abs x-1=q\abs y-1=\abs h+\abs w-1$. The four cases are listed in Table~\ref{tab:four}; the formal dimension is $n=\abs a+\abs b+\abs c+\abs z-(\abs x-1)-(\abs y-1)$, as for every elliptic Sullivan algebra \cite[Section~32]{FHT}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llllll@{}}
\toprule
 & degrees of $x,y,a,b,c,z$ & $dz$ & $\nu$ & $n$ & source\\
\midrule
$\cA_1$ & $2,4,9,11,13,35$ & $y^2w+x^{18}+y^{9}$ & $y^{16}$ & $64$ & \cite{CL}\\
$\cA_2$ & $4,6,17,19,21,59$ & $y^2w+x^{15}+y^{10}$ & $y^{18}$ & $108$ & \cite{CL}\\
$\cA_3$ & $8,10,33,35,37,119$ & $x^4w+x^{15}+y^{12}$ & $x^{26}$ & $208$ & \cite{AL}\\
$\cA_4$ & $10,12,41,43,45,119$ & $y\,w+x^{12}+y^{10}$ & $y^{19}$ & $228$ & \cite{AL}\\
\bottomrule
\end{tabular}
\caption{The four basic rationally inflexible algebras.}\label{tab:four}
\end{table}

\begin{theorem}[Arkowitz--Lupton, Crowley--L\"oh]\label{t:fourknown}
Each $\cA_i$ is a simply connected minimal Sullivan algebra with Poincar\'e duality cohomology of the formal dimension $n$ listed, the cocycle $\nu$ is a fundamental cocycle, and every dga endomorphism of $\cA_i$ has degree in $\{-1,0,1\}$. Each $\cA_i$ is the minimal model of a simply connected closed smooth $n$-manifold.
\end{theorem}

The algebras $\cA_3$ and $\cA_4$ and their rational inflexibility are due to Arkowitz and Lupton \cite[Section~5]{AL}; $\cA_1$ and $\cA_2$, the fact that $\nu$ represents the fundamental class, and the realisation by manifolds are due to Crowley and L\"oh \cite[Appendix~I and Theorem~6.8]{CL}.

We write $X,Y,A,B,C,Z$ for the dotted generators $\dot x,\dot y,\dot a,\dot b,\dot c,\dot z$, always placed on the right, so that an element of $\Om_R$ is
\[
 P=P_XX+P_YY+P_AA+P_BB+P_CC+P_ZZ,\qquad P_X,\dots,P_Z\in R .
\]

\subsection{Rules of computation}\label{ss:rules}

Let $R$ be one of the algebras \eqref{e:family} and write $F=dz$. From $d\dot v=\pa(dv)$ and \eqref{e:pamono},
\begin{align*}
 dX&=dY=0, & dA&=3x^2y\,X+x^3\,Y,\\
 dB&=2xy^2\,X+2x^2y\,Y, & dC&=y^3\,X+3xy^2\,Y,
\end{align*}
\[
 dZ=F_xX+F_yY+F_aA+F_bB+F_cC ,
\]
where $F_x,F_y$ are the ordinary partial derivatives of $F$ in the even variables, and $F_a,F_b,F_c$ are the coefficients of $A,B,C$ in $\pa F$ after the dotted letter has been moved to the right. For $F=hw+x^p+y^q$ these are, by \eqref{e:pamono} (for instance $\pa(ab)=a\,B-b\,A$),
\begin{equation}\label{e:Fabc}
 F_a=h(-y^2b+xy\,c),\qquad F_b=h(y^2a-x^2c),\qquad F_c=h(-xy\,a+x^2b),
\end{equation}
\begin{equation}\label{e:Fxy}
 F_x=h_xw+h(-y\,ac+2x\,bc)+p\,x^{p-1},\qquad F_y=h_yw+h(2y\,ab-x\,ac)+q\,y^{q-1}.
\end{equation}
Let $P$ have odd total degree. Then $P_A,P_B,P_C,P_Z$ have even degree, and $d(P_V\dot V)=(dP_V)\dot V+P_V\,d\dot V$ for $V\in\{a,b,c,z\}$, while $d(P_XX)=(dP_X)X$ and $d(P_YY)=(dP_Y)Y$. Collecting terms, the six coefficients of $dP$ are
\begin{equation}\label{e:sixcoeff}
\begin{aligned}
 X:\quad&dP_X+3x^2y\,P_A+2xy^2\,P_B+y^3\,P_C+P_ZF_x,\\
 Y:\quad&dP_Y+x^3\,P_A+2x^2y\,P_B+3xy^2\,P_C+P_ZF_y,\\
 A:\quad&dP_A+P_ZF_a,\qquad B:\quad dP_B+P_ZF_b,\qquad C:\quad dP_C+P_ZF_c,\\
 Z:\quad&dP_Z .
\end{aligned}
\end{equation}
The following products are used throughout:
\begin{equation}\label{e:wprod}
 aw=x^2\,abc,\quad bw=xy\,abc,\quad cw=y^2\,abc,\qquad w^2=0,\quad w\cdot ab=w\cdot ac=w\cdot bc=0 .
\end{equation}
The last four hold because any two of the monomials $ab,ac,bc$ share a letter. Consequently $w\,F_a=w\,F_b=w\,F_c=0$. Finally, the differentials of the odd monomials that occur are obtained from the Leibniz rule; for example
\[
 d(ab)=x^3y\,b-x^2y^2\,a,\qquad d(abz)=x^3y\,bz-x^2y^2\,az+ab\,F,\qquad d(az)=x^3y\,z-a\,F .
\]

\subsection{Dimension 64}\label{ss:c64}

\begin{proposition}\label{p:cert64}
In $\cA_1$ let
\begin{align*}
P_X&=36x^{14}y^{6}a-4y\,acz+10x\,bcz,\\
P_Y&=-19x^{15}y^{5}a+19y^{6}z-6y\,abz+2x\,acz,\\
P_A&=2x^{15}y\,ab-2x^{16}ac+2y^{2}bz-2xy\,cz,\\
P_B&=2x^{16}ab-2y^{7}bc-2y^{2}az+2xy\,bz,\\
P_C&=2y^{7}ac-2xy^{6}bc,\\
P_Z&=-2y^{7}-\tfrac59\,w .
\end{align*}
Then $dP=y^{15}\,Y$. Consequently $\pa\nu=16\,y^{15}\,Y=d(16P)$, and $16P$ is a certificate for $\nu=y^{16}$.
\end{proposition}

\begin{proof}
Here $h=y^2$, $F=y^2w+x^{18}+y^9$, and by \eqref{e:Fabc}, \eqref{e:Fxy}
\[
 F_x=18x^{17}+y^2(-y\,ac+2x\,bc),\qquad F_y=9y^{8}+2y\,w+y^2(2y\,ab-x\,ac).
\]
We compute the six coefficients \eqref{e:sixcoeff}.

\emph{$Z$-coefficient.} $dP_Z=d(-2y^7-\frac59w)=0$.

\emph{$A$-coefficient.} We have $dP_A=2x^{18}y^2b-2x^{19}y\,c+(-2y^2b+2xy\,c)F$, the terms in $a$ and the terms in $z$ cancelling in pairs. In the product with $F$, the part $y^2w$ contributes $-2y^4\cdot bw+2xy^3\cdot cw=-2xy^5\,abc+2xy^5\,abc=0$ by \eqref{e:wprod}, the part $x^{18}$ cancels the first two terms, and the part $y^9$ leaves
\[
 dP_A=-2y^{11}b+2xy^{10}c .
\]
On the other hand $P_ZF_a=-2y^7\cdot y^2(-y^2b+xy\,c)=2y^{11}b-2xy^{10}c$, using $wF_a=0$. The sum is $0$.

\emph{$B$-coefficient.} In the same way $dP_B=-2x^2y^9c+2y^{11}a$ and $P_ZF_b=-2y^{11}a+2x^2y^9c$. The sum is $0$.

\emph{$C$-coefficient.} $dP_C=-2xy^{10}a+2x^2y^9b$ and $P_ZF_c=2xy^{10}a-2x^2y^9b$. The sum is $0$.

\emph{$X$-coefficient.} The five contributions are
\begin{align*}
 dP_X&=36x^{17}y^7+6x^3y^2\,cz+4xy^4\,az-10x^2y^3\,bz\\
 &\quad-4x^{18}y\,ac-4y^{10}\,ac+10x^{19}\,bc+10xy^9\,bc,\\
 3x^2y\,P_A&=6x^{17}y^2\,ab-6x^{18}y\,ac+6x^2y^3\,bz-6x^3y^2\,cz,\\
 2xy^2\,P_B&=4x^{17}y^2\,ab-4xy^9\,bc-4xy^4\,az+4x^2y^3\,bz,\\
 y^3\,P_C&=2y^{10}\,ac-2xy^9\,bc,\\
 P_ZF_x&=-36x^{17}y^7+2y^{10}\,ac-4xy^9\,bc-10x^{17}y^2\,ab+10x^{18}y\,ac-10x^{19}\,bc .
\end{align*}
In $dP_X$ we used $ac\cdot w=bc\cdot w=0$; in $P_ZF_x$ the term $-\frac59w\cdot18x^{17}=-10x^{17}w$ has been expanded with \eqref{e:w}. The coefficient of each monomial in the sum is:
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
monomial & sum & monomial & sum\\
\midrule
$x^{17}y^7$ & $36-36=0$ & $x^{18}y\,ac$ & $-4-6+10=0$\\
$x^3y^2\,cz$ & $6-6=0$ & $y^{10}\,ac$ & $-4+2+2=0$\\
$xy^4\,az$ & $4-4=0$ & $x^{19}\,bc$ & $10-10=0$\\
$x^2y^3\,bz$ & $-10+6+4=0$ & $xy^9\,bc$ & $10-4-2-4=0$\\
$x^{17}y^2\,ab$ & $6+4-10=0$ & &\\
\bottomrule
\end{tabular}
\end{center}

\emph{$Y$-coefficient.} The five contributions are
\begin{align*}
 dP_Y&=19y^8w+19y^{15}-6x^3y^2\,bz+4x^2y^3\,az+2x^4y\,cz\\
 &\quad-6x^{18}y\,ab-6y^{10}\,ab+2x^{19}\,ac+2xy^9\,ac,\\
 x^3\,P_A&=2x^{18}y\,ab-2x^{19}\,ac+2x^3y^2\,bz-2x^4y\,cz,\\
 2x^2y\,P_B&=4x^{18}y\,ab-4x^2y^8\,bc-4x^2y^3\,az+4x^3y^2\,bz,\\
 3xy^2\,P_C&=6xy^9\,ac-6x^2y^8\,bc,\\
 P_ZF_y&=-18y^{15}-9y^8w-4y^{10}\,ab+2xy^9\,ac .
\end{align*}
In $dP_Y$ the terms $\pm19x^{18}y^6$ cancel: $d(-19x^{15}y^5a)=-19x^{18}y^6$ and $d(19y^6z)=19y^6F=19y^8w+19x^{18}y^6+19y^{15}$. In $P_ZF_y$ we used $w\cdot w=0$ and $w\cdot ab=w\cdot ac=0$, and $-\frac59w\cdot9y^8=-5y^8w$ together with $-2y^7\cdot2yw=-4y^8w$ gives $-9y^8w$. The terms in $y^8w$ add up to $10y^8w=10y^{10}\,ab-10xy^9\,ac+10x^2y^8\,bc$. The coefficient of each monomial in the sum is then:
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
monomial & sum & monomial & sum\\
\midrule
$y^{15}$ & $19-18=1$ & $x^{19}\,ac$ & $2-2=0$\\
$x^3y^2\,bz$ & $-6+2+4=0$ & $y^{10}\,ab$ & $-6-4+10=0$\\
$x^2y^3\,az$ & $4-4=0$ & $xy^9\,ac$ & $2+6+2-10=0$\\
$x^4y\,cz$ & $2-2=0$ & $x^2y^8\,bc$ & $-4-6+10=0$\\
$x^{18}y\,ab$ & $-6+2+4=0$ & &\\
\bottomrule
\end{tabular}
\end{center}
Hence $dP=y^{15}\,Y$.
\end{proof}

\subsection{Dimension 208}\label{ss:c208}

\begin{proposition}\label{p:cert208}
In $\cA_3$ let
\begin{align*}
P_X&=-61x^{7}y^{11}a+61x^{10}z+4y\,acz-12x\,bcz,\\
P_Y&=48x^{8}y^{10}a+20y\,abz-8x\,acz,\\
P_A&=-4x^{12}y\,ab+4x^{13}ac,\\
P_B&=-4x^{13}ab+4y^{10}bc-4xy\,bz+4x^{2}cz,\\
P_C&=-4y^{10}ac+4xy^{9}bc+4xy\,az-4x^{2}bz,\\
P_Z&=-4x^{11}-\tfrac53\,w .
\end{align*}
Then $dP=x^{25}\,X$. Consequently $\pa\nu=26\,x^{25}\,X=d(26P)$, and $26P$ is a certificate for $\nu=x^{26}$.
\end{proposition}

\begin{proof}
Here $h=x^4$, $F=x^4w+x^{15}+y^{12}$,
\[
 F_x=15x^{14}+4x^3w+x^4(-y\,ac+2x\,bc),\qquad F_y=12y^{11}+x^4(2y\,ab-x\,ac).
\]
The $Z$-coefficient is $dP_Z=0$. For the coefficients of $A,B,C$ one finds, exactly as in dimension 64,
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & $dP_V$ & $P_ZF_v$\\
\midrule
$A$ & $-4x^{15}y^2\,b+4x^{16}y\,c$ & $4x^{15}y^2\,b-4x^{16}y\,c$\\
$B$ & $4x^{15}y^2\,a-4x^{17}\,c$ & $-4x^{15}y^2\,a+4x^{17}\,c$\\
$C$ & $-4x^{16}y\,a+4x^{17}\,b$ & $4x^{16}y\,a-4x^{17}\,b$\\
\bottomrule
\end{tabular}
\end{center}
and each row sums to $0$.

\emph{$X$-coefficient.} The five contributions are
\begin{align*}
 dP_X&=61x^{14}w+61x^{25}-8x^3y^2\,cz-4xy^4\,az+12x^2y^3\,bz\\
 &\quad+4x^{15}y\,ac+4y^{13}\,ac-12x^{16}\,bc-12xy^{12}\,bc,\\
 3x^2y\,P_A&=-12x^{14}y^2\,ab+12x^{15}y\,ac,\\
 2xy^2\,P_B&=-8x^{14}y^2\,ab+8xy^{12}\,bc-8x^2y^3\,bz+8x^3y^2\,cz,\\
 y^3\,P_C&=-4y^{13}\,ac+4xy^{12}\,bc+4xy^4\,az-4x^2y^3\,bz,\\
 P_ZF_x&=-60x^{25}-41x^{14}w+4x^{15}y\,ac-8x^{16}\,bc .
\end{align*}
The coefficient of $x^{25}$ is $61-60=1$, and the terms in $x^{14}w$ add up to $20x^{14}w=20x^{14}y^2\,ab-20x^{15}y\,ac+20x^{16}\,bc$. All other monomials cancel:
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
monomial & sum & monomial & sum\\
\midrule
$x^{15}y\,ac$ & $4+12+4-20=0$ & $x^3y^2\,cz$ & $-8+8=0$\\
$x^{16}\,bc$ & $-12-8+20=0$ & $xy^4\,az$ & $-4+4=0$\\
$xy^{12}\,bc$ & $-12+8+4=0$ & $x^2y^3\,bz$ & $12-8-4=0$\\
$x^{14}y^2\,ab$ & $-12-8+20=0$ & $y^{13}\,ac$ & $4-4=0$\\
\bottomrule
\end{tabular}
\end{center}

\emph{$Y$-coefficient.} The contributions are
\begin{align*}
 dP_Y&=48x^{11}y^{11}+20x^3y^2\,bz-12x^2y^3\,az-8x^4y\,cz\\
 &\quad+20x^{15}y\,ab+20y^{13}\,ab-8x^{16}\,ac-8xy^{12}\,ac,\\
 x^3\,P_A&=-4x^{15}y\,ab+4x^{16}\,ac,\\
 2x^2y\,P_B&=-8x^{15}y\,ab+8x^2y^{11}\,bc-8x^3y^2\,bz+8x^4y\,cz,\\
 3xy^2\,P_C&=-12xy^{12}\,ac+12x^2y^{11}\,bc+12x^2y^3\,az-12x^3y^2\,bz,\\
 P_ZF_y&=-48x^{11}y^{11}-20y^{11}w-8x^{15}y\,ab+4x^{16}\,ac ,
\end{align*}
where $-20y^{11}w=-20y^{13}\,ab+20xy^{12}\,ac-20x^2y^{11}\,bc$. Every monomial cancels:
\begin{center}
\begin{tabular}{@{}ll@{\qquad\qquad}ll@{}}
\toprule
monomial & sum & monomial & sum\\
\midrule
$x^{11}y^{11}$ & $48-48=0$ & $x^{15}y\,ab$ & $20-4-8-8=0$\\
$x^3y^2\,bz$ & $20-8-12=0$ & $y^{13}\,ab$ & $20-20=0$\\
$x^2y^3\,az$ & $-12+12=0$ & $x^{16}\,ac$ & $-8+4+4=0$\\
$x^4y\,cz$ & $-8+8=0$ & $xy^{12}\,ac$ & $-8-12+20=0$\\
$x^2y^{11}\,bc$ & $8+12-20=0$ & &\\
\bottomrule
\end{tabular}
\end{center}
Hence $dP=x^{25}\,X$.
\end{proof}

\begin{corollary}\label{c:direct}
The simply connected closed smooth manifolds of dimension $64$ with minimal model $\cA_1$ and of dimension $208$ with minimal model $\cA_3$ are strongly inflexible.
\end{corollary}

\begin{proof}
Propositions~\ref{p:cert64} and~\ref{p:cert208} and Corollary~\ref{c:mfdfinite}.
\end{proof}

We stress that this proof uses neither the duality theorem nor the known rational inflexibility of $\cA_1$ and $\cA_3$; conversely, by Theorem~\ref{t:main} it reproves the latter.
\subsection{A uniform certificate}\label{ss:uniform}

The two certificates above are instances of a single formula, which covers every algebra of the shape \eqref{e:family} with $h$ a power of one of the two even generators. Throughout this subsection $R$ is the algebra \eqref{e:family} with $\abs x=e$, $\abs y=f$ (both even, $\ge2$) and $h=x^iy^j$. The condition that $dz$ be homogeneous reads
\begin{equation}\label{e:D}
 (i+5)\,e+(j+5)\,f=pe+2,\qquad pe=qf ,
\end{equation}
since $\abs w=5e+5f-2$, and the formal dimension is $n=5e+5f+pe-2$, by \cite[Section~32]{FHT}. The four algebras of Table~\ref{tab:four} have $(e,f,i,j,p,q)$ equal to $(2,4,0,2,18,9)$, $(4,6,0,2,15,10)$, $(8,10,4,0,15,12)$ and $(10,12,0,1,12,10)$. The summand $2$ in \eqref{e:D} is the source of rigidity, as the following results show.

\begin{theorem}\label{t:uniform}
Suppose $i=0$, so that $h=y^j$, and that $p\ge4$, $q\ge3$ and $r:=q-j\ge2$. Put
\[
 \kappa=\tfrac f2,\qquad\lambda=\tfrac{5\kappa}{p},\qquad K=\kappa q+1,
\]
and
\begin{align*}
P_X&=\kappa\,(5x\,bcz-2y\,acz)+\kappa p\,x^{p-4}y^{r-1}a,\\
P_Y&=\kappa\,(x\,acz-3y\,abz)+K\,(y^{r-1}z-x^{p-3}y^{r-2}a),\\
P_A&=\kappa\,(y^2bz-xy\,cz+x^{p-3}y\,ab-x^{p-2}ac),\\
P_B&=\kappa\,(xy\,bz-y^2az+x^{p-2}ab-y^{q-2}bc),\\
P_C&=\kappa\,(y^{q-2}ac-xy^{q-3}bc),\\
P_Z&=-\kappa\,y^{r}-\lambda\,w .
\end{align*}
Then $P=P_XX+P_YY+P_AA+P_BB+P_CC+P_ZZ$ satisfies $dP=y^{q+r-1}\,Y$. Hence $\pa(y^{q+r})=d\bigl((q+r)P\bigr)$: the class of $y^{q+r}=y^{2q-j}$, which has degree $n$, is infinitesimally rigid.
\end{theorem}

\begin{proof}
We use \eqref{e:sixcoeff}, \eqref{e:Fabc}, \eqref{e:Fxy} with $F=y^jw+x^p+y^q$, and the relations
\begin{gather*}
 F_a=y^{j+1}\beta,\qquad F_b=y^j(y^2a-x^2c),\qquad F_c=y^jx\,\alpha ,\\
 w\alpha=w\beta=0,\qquad w\,(y^2a-x^2c)=0,
\end{gather*}
the last because $wa=x^2abc$ and $wc=y^2abc$ by \eqref{e:wprod}. Note also $d\alpha=d\beta=0$ and $d(az)=x^3y\,z-a\,F$, and similarly for $bz$, $cz$.

\emph{$Z$-coefficient.} $dP_Z=-\kappa\,d(y^r)-\lambda\,dw=0$.

\emph{$C$-coefficient.} $dP_C=\kappa(x^3y^{q-1}c-xy^{q+1}a-x^3y^{q-1}c+x^2y^qb)=\kappa\,xy^q\alpha$, while $P_ZF_c=(-\kappa y^r-\lambda w)y^jx\alpha=-\kappa\,xy^q\alpha$.

\emph{$A$-coefficient.} The terms of $P_A$ containing $z$ have differential $y^2(x^2y^2z-bF)-xy(xy^3z-cF)=y\beta F$, and the other two terms have differential $x^{p-3}y(x^3y\,b-x^2y^2a)-x^{p-2}(x^3y\,c-xy^3a)=-x^py\beta$. Since $y\beta\cdot y^jw=0$, we get $dP_A=\kappa\,y\beta(F-x^p)=\kappa\,y^{q+1}\beta$, while $P_ZF_a=-\kappa\,y^{q+1}\beta$.

\emph{$B$-coefficient.} In the same way the $z$-terms give $-\kappa\,y\alpha F=-\kappa\,y\alpha(x^p+y^q)$, the term $\kappa x^{p-2}ab$ gives $\kappa x^py\alpha$, and the term $-\kappa y^{q-2}bc$ gives $-\kappa xy^q\beta$; hence $dP_B=-\kappa\,y^q(y\alpha+x\beta)=-\kappa\,y^q(x^2c-y^2a)$. On the other hand $P_ZF_b=-\kappa\,y^q(y^2a-x^2c)$.

\emph{$X$-coefficient.} We add $dP_X$, $3x^2y\,P_A$, $2xy^2P_B$, $y^3P_C$ and $P_ZF_x$. The monomials containing $z$ cancel: those in $cz$ with coefficients $3-3$, those in $bz$ with $-5+3+2$, and those in $az$ with $2-2$ (in units of $\kappa\,x^\ast y^\ast$). The remaining terms from the first four summands add up to
\[
 \kappa\bigl(5x^{p-1}w+y^q(2x\,bc-y\,ac)\bigr)+\kappa p\,x^{p-1}y^r ,
\]
where we have used $d(x^{p-4}y^{r-1}a)=x^{p-1}y^r$ and collected the terms of the form $x^{p-1}\cdot(\text{quadratic in }a,b,c)$ into $5\kappa x^{p-1}w$. Finally
\[
 P_ZF_x=-\kappa p\,x^{p-1}y^r-\kappa\,y^q(2x\,bc-y\,ac)-\lambda p\,x^{p-1}w ,
\]
using $w\cdot bc=w\cdot ac=0$. The sum is $(5\kappa-\lambda p)x^{p-1}w=0$.

\emph{$Y$-coefficient.} We add $dP_Y$, $x^3P_A$, $2x^2y\,P_B$, $3xy^2P_C$ and $P_ZF_y$. Again the monomials in $cz$, $az$, $bz$ cancel, with coefficients $1-1$, $2-2$ and $-3+1+2$. The monomials $x^{p+1}ac$ and $x^py\,ab$ cancel as well, with coefficients $\kappa-\kappa$ and $-3\kappa+\kappa+2\kappa$. The term $Ky^{r-1}z$ contributes $Ky^{r-1}F$, whose part $Kx^py^{r-1}$ is cancelled by $d(-Kx^{p-3}y^{r-2}a)=-Kx^py^{r-1}$; its part $Ky^{q+r-1}$ combines with the term $-\kappa q\,y^{q+r-1}$ of $P_ZF_y$ to $(K-\kappa q)y^{q+r-1}=y^{q+r-1}$. The terms of the form $y^{q-1}\cdot(\text{quadratic in }a,b,c)$ coming from the first four summands add up to $\kappa\,y^{q-1}(-3y^2ab+4xy\,ac-5x^2bc)$; adding the term $-\kappa y^q(2y\,ab-x\,ac)$ of $-\kappa y^rF_y$ turns this into $-5\kappa\,y^{q-1}w$. All remaining terms are multiples of $y^{q-1}w$, and the total coefficient of $y^{q-1}w$ is
\[
 K-\kappa j-\lambda q-5\kappa=1+\kappa\Bigl(q-j-5-\frac{5q}{p}\Bigr).
\]
Dividing \eqref{e:D} by $f$ and using $q=pe/f$ gives $\frac{5q}{p}=\frac{5e}{f}=q-j-5+\frac2f$, so the coefficient is $1-\kappa\cdot\frac2f=0$. Hence the $Y$-coefficient of $dP$ is $y^{q+r-1}$, and $dP=y^{q+r-1}Y$.
\end{proof}

The value of $\kappa$ is forced: the computation of the $Y$-coefficient shows that a certificate of this shape exists only for $\kappa=f/2$, and the ``$2$'' in the denominator is the summand $2$ of \eqref{e:D}.

The case $j=0$, $h=x^i$, reduces to Theorem~\ref{t:uniform}. The map
\[
 x\mapsto y',\quad y\mapsto x',\quad a\mapsto c',\quad b\mapsto b',\quad c\mapsto a',\quad z\mapsto z'
\]
sends $w$ to $-w'$, and is an isomorphism from the algebra with parameters $(e,f,i,0,p,q)$ to the algebra with parameters $(f,e,0,i,q,p)$ in which $dz'=-y'^iw'+x'^q+y'^p$. Theorem~\ref{t:uniform} holds for this sign variant, with $P_A,P_B,P_C$ and the $\kappa$-multiples of $acz$, $bcz$, $abz$ in $P_X,P_Y$ multiplied by $-1$, the terms involving $K$ and $\kappa p$ unchanged, and with $\lambda=-5\kappa/p$; this is seen by the same computation. Transporting back, and changing $P_X$, $P_Y$ by cocycles (which does not change $dP$), one obtains:

\begin{corollary}\label{c:uniformII}
Suppose $j=0$, so that $h=x^i$, and that $q\ge4$, $p\ge3$ and $r:=p-i\ge2$. With $\kappa=e/2$,
\begin{align*}
P_X&=\kappa(y\,acz-3x\,bcz)+(\kappa p+1)(x^{r-1}z-x^{r-2}y^{q-3}c),\\
P_Y&=\kappa(5y\,abz-2x\,acz)+\kappa q\,x^{r-2}y^{q-3}b,\\
P_A&=\kappa(x^{p-2}ac-x^{p-3}y\,ab),\\
P_B&=\kappa(y^{q-2}bc-xy\,bz+x^2cz-x^{p-2}ab),\\
P_C&=\kappa(xy^{q-3}bc-y^{q-2}ac+xy\,az-x^2bz),\\
P_Z&=-\kappa x^{r}-\tfrac{5\kappa}{q}\,w,
\end{align*}
one has $dP=x^{2p-i-1}X$, so $\pa(x^{2p-i})=d\bigl((2p-i)P\bigr)$.
\end{corollary}

For $\cA_1$ ($\kappa=2$) and $\cA_3$ ($\kappa=4$) these formulas reproduce Propositions~\ref{p:cert64} and~\ref{p:cert208}, up to cocycles in $P_X$ and $P_Y$, which do not change $dP$. For the other two algebras of Table~\ref{tab:four} they give:

\begin{corollary}\label{c:cert108228}
In $\cA_2$ the element
\begin{align*}
P_X&=-6y\,acz+15x\,bcz+45x^{11}y^{7}a,\\
P_Y&=-9y\,abz+31y^{7}z+3x\,acz-31x^{12}y^{6}a,\\
P_A&=3y^{2}bz-3xy\,cz+3x^{12}y\,ab-3x^{13}ac,\\
P_B&=-3y^{2}az-3y^{8}bc+3xy\,bz+3x^{13}ab,\\
P_C&=3y^{8}ac-3xy^{7}bc,\\
P_Z&=-3y^{8}-w
\end{align*}
satisfies $dP=y^{17}Y$, so $18P$ is a certificate for $\nu=y^{18}$. In $\cA_4$ the element
\begin{align*}
P_X&=-12y\,acz+30x\,bcz+72x^{8}y^{8}a,\\
P_Y&=-18y\,abz+61y^{8}z+6x\,acz-61x^{9}y^{7}a,\\
P_A&=6y^{2}bz-6xy\,cz+6x^{9}y\,ab-6x^{10}ac,\\
P_B&=-6y^{2}az-6y^{8}bc+6xy\,bz+6x^{10}ab,\\
P_C&=6y^{8}ac-6xy^{7}bc,\\
P_Z&=-6y^{9}-\tfrac52\,w
\end{align*}
satisfies $dP=y^{18}Y$, so $19P$ is a certificate for $\nu=y^{19}$.
\end{corollary}

\begin{proof}
Theorem~\ref{t:uniform} with $(e,f,j,p,q)=(4,6,2,15,10)$, $\kappa=3$, $\lambda=1$, $K=31$, $r=8$, and with $(10,12,1,12,10)$, $\kappa=6$, $\lambda=\frac52$, $K=61$, $r=9$.
\end{proof}

Thus all four algebras of Table~\ref{tab:four} have certificates with $21$ terms, written down and verified by hand, and Corollary~\ref{c:direct} extends to the manifolds of dimensions $108$ and $228$.

\subsection{The whole family}\label{ss:family}

\begin{theorem}\label{t:family}
Let $R$ be an algebra \eqref{e:family} with $\abs x=e$, $\abs y=f$ even and at least $2$, $h=x^iy^j$, and parameters satisfying \eqref{e:D}. Then $p\ge i+6$ and $q\ge j+6$; in particular $p,q>5$.
\begin{enumerate}
\item $R$ is elliptic, and $H(R)$ satisfies Poincar\'e duality of formal dimension $n=5e+5f+pe-2$.
\item If $i=0$, then $\nu=y^{2q-j}$ is a fundamental cocycle; if $j=0$, then $\nu=x^{2p-i}$ is one.
\item If $ij=0$, then $R$ is rationally inflexible, with the certificate of Theorem~\ref{t:uniform} or Corollary~\ref{c:uniformII}.
\item If $i,j\ge1$, then $R$ has a positive weight in which $[\nu]$ has nonzero weight; in particular $R$ is not rationally inflexible.
\end{enumerate}
\end{theorem}

\begin{proof}
The inequalities: \eqref{e:D} gives $pe=(i+5)e+(j+5)f-2>(i+5)e$ since $(j+5)f-2\ge8$, so $p\ge i+6$, and symmetrically $q\ge j+6$.

(1) The associated pure Sullivan algebra, in which $dz$ is replaced by its part in $\QQ[x,y]$, has differential $x^3y,\,x^2y^2,\,xy^3,\,x^p+y^q$ on the odd generators, and these have only the common zero $x=y=0$ over $\CC$. Hence the pure algebra is elliptic, and so is $R$ \cite[Section~32]{FHT}; elliptic algebras are finite-dimensional in cohomology, and elliptic algebras have Poincar\'e duality cohomology of the stated formal dimension.

(2) By the isomorphism preceding Corollary~\ref{c:uniformII} it suffices to treat $i=0$, $m:=2q-j$, for $F=y^jw+x^p+y^q$ and for the sign variant $F=-y^jw+x^p+y^q$; we write the argument for the first, and for the second it applies verbatim with $\delta=+1$ in the second step below. Let $S=\La(x,y,a,b,c)$ with the induced differential, so that $R=S\otimes\La(z)$. We give $S$ the bigrading in which $x,y,a,b,c$ have bidegrees $(1,0)$, $(0,1)$, $(3,1)$, $(2,2)$, $(1,3)$; it is preserved by $d$, and $w$ has bidegree $(5,5)$. Two facts about $H(S)$ are needed.

(F1) \emph{The classes $[x^kw]$ and $[y^kw]$ are nonzero for $k\ge0$.} A primitive of $x^kw$ could be taken bihomogeneous of bidegree $(k+5,5)$ and of word length $3$ in $a,b,c$, since $d$ lowers this word length by one; an element linear in $a,b,c$ has a polynomial differential, so the primitive would be $g\,abc$ with $g\in\QQ[x,y]$, of bidegree $(k+5,5)-(6,6)$, which is impossible. The case of $y^kw$ is symmetric.

(F2) \emph{In bidegree $(5,5)$ and degree $\abs w$, $H(S)=\QQ[w]$.} The cochains are spanned by $y^2ab$, $xy\,ac$, $x^2bc$, with differentials $x^3y^3b-x^2y^4a$, $x^4y^2c-x^2y^4a$, $x^4y^2c-x^3y^3b$; the cocycles are the multiples of $w$, and there are no coboundaries, by the argument of (F1).

Suppose $y^m$ is a coboundary in $R$, say $y^m=d(s_0+s_1z)$ with $s_0,s_1\in S$. Then $ds_1=0$ and $y^m=ds_0\pm s_1F$, so $[y^m]=\pm[s_1][F]$ in $H(S)$, where $\sigma:=\pm[s_1]$ has degree $\abs w$. Decompose $\sigma=\sum\sigma_{(u,v)}$ by bidegree and compare components of $[y^m]=[F]\sigma$, recalling $F=y^jw+x^p+y^q$.
\begin{itemize}
\item In bidegree $(0,m)$ only polynomials in $y$ occur, so $y^m=y^q\sigma_{(0,r)}$ with $r=q-j$, and $\sigma_{(0,r)}=y^r$.
\item In bidegree $(5,q+5)$, since $p>5$: $0=[y^jw]\,y^r+[y^q]\,\sigma_{(5,5)}$. By (F2), $\sigma_{(5,5)}=\delta[w]$, and by (F1) $\delta=-1$.
\item In bidegree $(p+5,5)$, since $q>5$: $0=[y^jw]\,\sigma_{(p,-j)}-[x^pw]$. If $j\ge1$ there is no element of bidegree $(p,-j)$, and (F1) gives a contradiction. If $j=0$, then $\sigma_{(p,0)}=\gamma x^p$ and (F1) forces $\gamma=1$; but then the component of bidegree $(2p,0)$ reads $0=x^p\sigma_{(p,0)}=[x^{2p}]$ in $H(S)$, which is false: bidegree $(2p,0)$ contains no element involving $a,b,c$, hence no coboundary.
\end{itemize}
Hence $[y^m]\ne0$; as $\dim H^n(R)=1$, it is a fundamental class.

(3) The hypotheses of Theorem~\ref{t:uniform} (resp.\ Corollary~\ref{c:uniformII}) hold, since $p\ge6$, $q\ge6$ and $r\ge6$ by the inequalities above. Now (3) follows from (2), Theorem~\ref{t:uniform}, Corollary~\ref{c:uniformII} and Theorem~\ref{t:main}.

(4) If $i,j\ge1$ then $hw=d(x^{i-1}y^{j-1}abc)$, because $d(abc)=xy\,w$. With $z'=z-x^{i-1}y^{j-1}abc$ we get $dz'=x^p+y^q$, and $R=\La(x,y,a,b,c,z')$ has the positive weight $\omega(x)=q$, $\omega(y)=p$, $\omega(a)=3q+p$, $\omega(b)=2q+2p$, $\omega(c)=q+3p$, $\omega(z')=pq$, in which every element of positive degree has positive weight.
\end{proof}

All the algebras of \cite[Example~5.3]{CMV} except the one of \cite[Example~3.8]{Amann} belong to this family with $ij=0$; for instance the family of \cite[Definition~1.1]{CMV18} has $e=5K-2$, $f=6K-2$, $i=3K-12$, $j=0$, $p=3K-1$, $q=(5K-2)/2$, for $K>4$ even.

\begin{remark}\label{r:plustwo}
The summand $2$ in \eqref{e:D} also explains the rigidity directly. Let $\theta$ be a degree-zero derivation of $R$ commuting with $d$, and suppose $ij=0$, and for simplicity $e<f$ and $e\nmid f$, as for $\cA_3$ and $\cA_4$. Then $\theta x=sx$, $\theta y=ty$, and $\theta a=(3s+t)a$, $\theta b=2(s+t)b$, $\theta c=(s+3t)c$, because a correction term would be a cocycle $u\alpha$ with $\abs u=f-2e$, which is impossible as $e\nmid f$; so $\theta w=5(s+t)w$. Since $[hw]$, $[x^p]$, $[y^q]$ are nonzero by (F1) and lie in different bidegrees, they are linearly independent in $H(S)$, and comparing $\theta(dz)$ with $d\theta(z)$ gives $(i+5)s+(j+5)t=ps=qt$. Substituting $t=ps/q=fs/e$ and comparing with \eqref{e:D} gives $2s/e=0$, so $s=t=0$, and $\theta$ has nilpotent linear part; hence $\theta[\nu]=0$. The same computation for an automorphism, $x\mapsto sx$, $y\mapsto ty$, gives $s^{i+5}t^{j+5}=s^p=t^q$, whence $s,t\in\{\pm1\}$ by the same arithmetic.
\end{remark}

\subsection{Derivations and differentials of the four algebras}\label{ss:compder}

By Theorem~\ref{t:duality} the spaces $H^0(\Der R)$ and $H^n(\Om_R)$ have the same dimension. For the four algebras of Table~\ref{tab:four} these dimensions, together with $\dim Z^0(\Der)$ and $\dim B^0(\Der)$, computed by exact linear algebra over $\QQ$ (Appendix~\ref{app:comp}), are as follows.

\begin{center}
\begin{tabular}{@{}lcccl@{}}
\toprule
 & $Z^0$ & $B^0$ & $H^0$ & basis of $H^0(\Der)$\\
\midrule
$\cA_1$ & $13$ & $10$ & $3$ & $c\mapsto\alpha$;\ $z\mapsto x^{11}c-x^9y^2a$;\ $z\mapsto x^{12}b-x^{11}y\,a$\\
$\cA_2$ & $7$ & $6$ & $1$ & $z\mapsto x^{10}b-x^9y\,a$\\
$\cA_3$ & $4$ & $4$ & $0$ & ---\\
$\cA_4$ & $2$ & $2$ & $0$ & ---\\
\bottomrule
\end{tabular}
\end{center}

Here a derivation is described by its nonzero values on generators. Every derivation in the list kills $x$ and $y$, hence kills $\nu$, in accordance with Theorem~\ref{t:main}. For $\cA_3$ and $\cA_4$ the space $H^n(\Om_R)$ vanishes, so that \emph{every} cocycle of $\Om_R^n$ is a coboundary; for $\cA_1$ and $\cA_2$ the space $H^n(\Om_R)$ is nonzero, but the class $[\pa\nu]$ is zero in it. By the theorem of Sullivan quoted in Remark~\ref{r:sullivander}, the group of homotopy classes of self-equivalences of a manifold of type $\cA_3$ or $\cA_4$ is finite. For $\cA_1$ the exponential of the first derivation $c\mapsto\alpha$ is a self-equivalence of degree $1$ which acts nontrivially on cohomology; for instance it moves the class of $\beta=xc-yb$ in degree $15$.

A computation modulo a large prime shows moreover that the subalgebra $\mathcal R(\cA_i)$ of infinitesimally rigid classes is $H^0\oplus H^n$ for $i=1,\dots,4$; we have not verified this over $\QQ$.

\subsection{A rationally inflexible manifold of dimension 36}\label{ss:R36}

The smallest member of the family \eqref{e:family} has $e=f=2$. Then \eqref{e:D} forces $p=q=9+j$ when $i=0$, and gives the algebras
\begin{equation}\label{e:R36}
\begin{gathered}
 \mathcal R_{36+2j}=\La(x,y,a,b,c,z),\qquad \abs x=\abs y=2,\ \abs a=\abs b=\abs c=7,\ \abs z=17+2j,\\
 dz=y^jw+x^{9+j}+y^{9+j},
\end{gathered}
\end{equation}
with $da=x^3y$, $db=x^2y^2$, $dc=xy^3$, of formal dimension $36+2j$ and fundamental cocycle $y^{18+j}$.

\begin{theorem}\label{t:R36}
For every $j\ge0$ the algebra $\mathcal R_{36+2j}$ is a simply connected elliptic minimal Sullivan algebra with Poincar\'e duality cohomology of formal dimension $36+2j$, and it is rationally inflexible. If $j$ is odd, or $j\le18$ is even, it is the minimal model of a simply connected closed smooth manifold of dimension $36+2j$, and every such manifold is strongly inflexible.
\end{theorem}

\begin{proof}
The algebraic statements are Theorem~\ref{t:family}(1)--(3); here $\kappa=1$, $\lambda=5/(9+j)$, and the certificate of Theorem~\ref{t:uniform} has $21$ terms. If $j$ is odd, then $36+2j\equiv2\bmod4$, and Theorem~\ref{t:barge} applies. If $j$ is even, $n=36+2j\equiv0\bmod4$ and we must look at the intersection form on $H^{n/2}$. For $j=0$, $H^{18}$ has basis $y^9,x^9$ and the form is $\operatorname{diag}(1,-1)$. For $j=2,4,\dots,18$, $H^{n/2}$ has basis $y^{n/4}$, $x^{n/4}$, $y^kw$, $x^kw$ with $k=j/2=n/4-9$, and Gram matrix
\[
 \begin{pmatrix}1&0&-1&0\\0&0&0&1\\-1&0&0&0\\0&1&0&0\end{pmatrix}.
\]
These forms were computed by exact linear algebra (Appendix~\ref{app:comp}). Each is nondegenerate, has signature $0$, and contains a Lagrangian subspace, so it is hyperbolic over $\QQ$ and equivalent to $\operatorname{diag}(1,\dots,1,-1,\dots,-1)$. Taking all classes $p_i=0$, the $L$-genus vanishes and equals the signature, so Theorem~\ref{t:barge} applies. Strong inflexibility follows from Theorem~\ref{t:strong}.
\end{proof}

We expect the restriction $j\le18$ to be unnecessary; it only reflects the range of the computation. The algebra $\mathcal R_{36}$ is not chiral: the automorphism $(x,y,a,b,c,z)\mapsto(-y,-x,c,b,a,-z)$ has degree $-1$. Its group of homotopy classes of self-equivalences is finite, since $H^0(\Der\mathcal R_{36})=0$ by an exact computation (Appendix~\ref{app:comp}).

Theorem~\ref{t:R36} lowers the smallest known dimension of a simply connected inflexible manifold from $64$ \cite{CL} to $36$. Within the family \eqref{e:family} this is optimal: \eqref{e:D} gives $pe=\abs w+ie+jf\ge\abs w$, so $n=\abs w+pe\ge2\abs w=2(5e+5f-2)\ge36$, with equality only for $e=f=2$, $i=j=0$.
\section{The known examples}\label{s:examples}

Every simply connected inflexible manifold constructed before this paper was obtained from a rationally inflexible Sullivan algebra, or from such manifolds by products and connected sums. In this section we go through the constructions in the literature and record what Theorem~\ref{t:strong} gives for each.

\subsection{Two general remarks}\label{ss:exgeneral}

\begin{lemma}\label{l:finitehom}
Let $R$ be a simply connected minimal Sullivan algebra of finite type with Poincar\'e duality cohomology. If the set $[R,R]$ of homotopy classes of dga endomorphisms of $R$ is finite, then $R$ is rationally inflexible.
\end{lemma}

\begin{proof}
The degree is a homotopy invariant and is multiplicative under composition, so the set of degrees is a finite subset of $\QQ$ which is closed under multiplication; such a set is contained in $\{-1,0,1\}$.
\end{proof}

In most of the sources below, rational inflexibility is proved in this strong form, by determining $[R,R]$ completely.

\begin{proposition}[{Costoya--Viruel \cite[Proposition~3.1 and Lemma~3.2]{CV14}}]\label{p:CVtrick}
Let $R=(\La V,d)$ be a simply connected minimal Sullivan algebra with Poincar\'e duality cohomology of even formal dimension $n=2m$ and fundamental cocycle $\nu$, and suppose that all generators of $R$ have degree less than $2m-1$. Then $\tilde R=R\otimes\La(y)$, $\abs y=2m-1$, $dy=\nu$, is a simply connected minimal Sullivan algebra with Poincar\'e duality cohomology of formal dimension $4m-1$; a fundamental cocycle is $\tilde\nu=\nu y-z'$, where $z'\in R^{4m-1}$ satisfies $dz'=\nu^2$. Every dga endomorphism $\tilde f$ of $\tilde R$ restricts to an endomorphism $f$ of $R$, and $\deg\tilde f=(\deg f)^2$. In particular, if $R$ is rationally inflexible, then so is $\tilde R$, and then every endomorphism of $\tilde R$ has degree $0$ or $1$.
\end{proposition}

\begin{proof}
We include the short argument of \cite{CV14}. Since $V$ is concentrated in degrees $<2m-1$ and $R$ is of finite type with finite-dimensional cohomology, $R$ is elliptic, and so is $\tilde R$: it has one more generator, and $H(\tilde R)$ is finite-dimensional by the Gysin sequence of $R\to\tilde R\to\La(y)$; hence $H(\tilde R)$ satisfies Poincar\'e duality, of formal dimension $2m+(2m-1)$ \cite[Section~32]{FHT}. The element $z'$ exists because $H^{4m}(R)=0$, and $\tilde\nu$ is a cocycle. If $\tilde\nu=d(\gamma_1y+\gamma_2)$ with $\gamma_i\in R$, then comparing the coefficients of $y$ gives $\nu=d\gamma_1$, which is absurd; so $[\tilde\nu]\ne0$.

Let $\tilde f$ be an endomorphism of $\tilde R$. For degree reasons $\tilde f(V)\subseteq R$, so $\tilde f$ restricts to an endomorphism $f$ of $R$; let $a=\deg f$ and $f(\nu)=a\nu+dg$ with $g\in R^{2m-1}$. Write $\tilde f(y)=\lambda y+r$ with $\lambda\in\QQ$, $r\in R^{2m-1}$. Applying $d$ gives $\lambda\nu+dr=a\nu+dg$, hence $\lambda=a$ and $r=g+\kappa$ with $\kappa$ a cocycle. Next, $d\,f(z')=f(\nu)^2=d(a^2z'+2a\nu g+g\,dg)$, so $f(z')=a^2z'+2a\nu g+g\,dg+(\text{a coboundary})$, because $H^{4m-1}(R)=0$. Therefore, modulo coboundaries,
\[
 \tilde f(\tilde\nu)=(a\nu+dg)(ay+g+\kappa)-a^2z'-2a\nu g-g\,dg=a^2\tilde\nu+a(dg\cdot y-\nu g)+a\nu\kappa+dg\cdot\kappa ,
\]
and the last three terms are $a\,d(gy)$, $a\,d(y\kappa)$ and $d(g\kappa)$. Thus $\deg\tilde f=a^2$.
\end{proof}

The hypothesis on the degrees of the generators holds for all the even-dimensional algebras below, in each of which every generator has degree less than the formal dimension minus one. This weaker property is preserved by tensor products and is shared by every $\tilde R$ and by the odd-dimensional algebras below; hence the hypothesis holds for every even-dimensional tensor product of such algebras. Since $4m-1\equiv3\bmod4$, every such $\tilde R$ is the minimal model of a simply connected closed manifold of dimension $4m-1$ by Theorem~\ref{t:barge}. Geometrically, $\tilde R$ is the model of the homotopy fibre of a map $T\to K(\QQ,2m)$ representing the fundamental class.

\subsection{The catalogue}\label{ss:catalogue}

In the following list, $w=\alpha\beta$ is as in \eqref{e:w}, with $x,y$ the two even generators of lowest degrees and $a,b,c$ the three odd generators following them.

\smallskip\noindent\textbf{(E1) Arkowitz--Lupton, Crowley--L\"oh.} The algebras $\cA_1,\dots,\cA_4$ of Table~\ref{tab:four}, of formal dimensions $64$, $108$, $208$, $228$. Arkowitz and Lupton determined $[\cA_3,\cA_3]$ and $[\cA_4,\cA_4]$, which have two and three elements respectively \cite[Section~5]{AL}; Crowley and L\"oh added $\cA_1$, $\cA_2$, proved rational inflexibility of all four \cite[Proposition~I.10]{CL}, and proved that all four are realised by simply connected closed manifolds \cite[Theorem~6.8]{CL}, which requires an analysis of the intersection form because the dimensions are divisible by $4$.

\smallskip\noindent\textbf{(E2) Amann's $66$-dimensional example.} The algebra with generators $x,\bar y$ of degree $2$ and $a,b,c,z$ of degrees $9,11,13,35$,
\[
 da=x^3\bar y^2,\quad db=x^2\bar y^4,\quad dc=x\bar y^6,\qquad dz=\bar y^4\cdot\bar w+x^{18}+\bar y^{18},
\]
where $\bar w$ is obtained from $w$ by substituting $\bar y^2$ for $y$; it is the model of the total space of a rational $S^2$-fibration over a manifold of type $\cA_1$, has formal dimension $66$ and fundamental cocycle $\bar y^{33}$, and is rationally inflexible \cite{Amann} (Example~1.7 in the arXiv version; this is the example quoted as \cite[Example~3.8]{Amann} in \cite{CMV}). The argument in the arXiv version assumes that an endomorphism sends $x$ and $\bar y$ to multiples of themselves, which is not automatic since both have degree $2$. Here is a complete proof via Theorem~\ref{t:main}(c). Let $\theta$ be a degree-zero derivation commuting with $d$, $\theta x=\mathsf a x+\mathsf q\bar y$, $\theta\bar y=\mathsf r x+\mathsf b\bar y$. Since $a$ spans the elements of degree $9$, $\theta a=\mathsf t a$, and comparing $\mathsf t x^3\bar y^2=\theta(x^3\bar y^2)$ gives $\mathsf q=\mathsf r=0$. Then $\theta b=(2\mathsf a+4\mathsf b)b$, because $d(xa)$, $d(\bar ya)$ and $x^2\bar y^4$ are linearly independent, and $\theta c=(\mathsf a+6\mathsf b)c+T$ with $dT=0$. Write $\theta z=\ell z+Q$ with $Q$ decomposable. Every monomial of $dQ$ is divisible by $x\bar y^2$, since $da$, $db$, $dc$ are, and every contribution of $T$ to a monomial containing $ab$ is divisible by $x$; comparing the coefficients of $x^{18}$, $\bar y^{18}$ and $\bar y^8ab$ in $\theta(dz)=\ell\,dz+dQ$ therefore gives $18\mathsf a=18\mathsf b=5\mathsf a+14\mathsf b=\ell$, so $\mathsf a=\mathsf b=0$ and $\theta[\bar y^{33}]=33\mathsf b[\bar y^{33}]=0$. An explicit certificate with $21$ terms was also found by computer (Appendix~\ref{app:comp}).

\smallskip\noindent\textbf{(E3) Amann's family.} For $i\ge0$ the algebra with generators $x,y$ of degrees $4,6$ and $a,b,c,z,z'$ of degrees $27,29,31,77,75+4i$,
\[
 da=x^4y^2,\quad db=x^3y^3,\quad dc=x^2y^4,\qquad dz=xy\,w+x^{18}y+y^{13},\qquad dz'=x^{19+i},
\]
of formal dimension $231+4i$, with fundamental cocycle $y^{26}z'-x^{15+i}y^{24}a$. It is rationally inflexible and is realised by simply connected closed manifolds; by products and connected sums one obtains simply connected inflexible manifolds in every dimension $\ge921$ \cite{Amann}. This is the one family for which \cite{CMV} make no claim \cite[Remark~5.5]{CMV}: the fundamental cocycle involves the generator $z'$, and the construction of Section~\ref{ss:cmvuniversal} does not apply.

\smallskip\noindent\textbf{(E4) Costoya--Viruel.} For a finite connected simple graph $G=(V,E)$ with at least two vertices, the algebra $\mathcal M_G$ generated by $\cA_3$ and, for every vertex $v$, an even generator $x_v$ of degree $40$ and an odd generator $z_v$ of degree $119$ with
\[
 dx_v=0,\qquad dz_v=x_v^3+\sum_{\{v,v'\}\in E}x_vx_{v'}\,y^4 .
\]
It is elliptic of formal dimension $208+80\abs V$ with fundamental cocycle $x^{26}\prod_vx_v^2$, and $[\mathcal M_G,\mathcal M_G]\cong\Aut(G)\sqcup\{2\text{ elements}\}$ \cite[Lemma~2.2, Theorem~2.6]{CV14}; in particular it is rationally inflexible by Lemma~\ref{l:finitehom}. Applying Proposition~\ref{p:CVtrick}, Costoya and Viruel obtain simply connected inflexible manifolds of dimension $415+160\abs V$ whose rationalisations have group of self-homotopy equivalences $\Aut(G)$; by Frucht's theorem every finite group occurs \cite[Theorems~1.1 and~1.5]{CV14}.

\smallskip\noindent\textbf{(E5) Costoya--M\'endez--Viruel.} For $K>4$ even, the algebra $\mathcal M_K$ with generators $x,y$ of degrees $5K-2$, $6K-2$ and $a,b,c,z$ of degrees $21K-9$, $22K-9$, $23K-9$, $15K^2-11K+1$,
\[
 da=x^3y,\quad db=x^2y^2,\quad dc=xy^3,\qquad dz=x^{3K-12}w+x^{3K-1}+y^{(5K-2)/2},
\]
of formal dimension $15K^2+44K-20$ and fundamental cocycle $x^{3K+10}$, satisfies $[\mathcal M_K,\mathcal M_K]=\{0,\id\}$ \cite[Theorem~1.6]{CMV18}. The graph construction of (E4) applied to $\mathcal M_{6k+4}$, followed by Proposition~\ref{p:CVtrick}, gives $(30k+17)$-connected inflexible closed manifolds whose rationalisations realise any given finite group as group of self-homotopy equivalences \cite[Theorem~3.1]{CMV18}. A variant indexed by directed graphs is used in \cite[Definition~4.1]{CMV20}.

\smallskip\noindent\textbf{(E6) Products and connected sums.} Crowley and L\"oh show that for a manifold $T$ of type $\cA_i$ the connected sums $T^{\#r}$ are inflexible, that the powers $T^k$ are inflexible for $i\in\{2,3,4\}$, and that $T^k\#N$ is inflexible for the nontrivial sphere bundle $N$ over $S^2$ \cite[Example~II.4, Theorem~II.5, Proposition~II.13]{CL}.

\smallskip\noindent\textbf{(E7) The family of Section~\ref{ss:family}.} The algebras of Theorem~\ref{t:family}(3), in particular $\mathcal R_{36+2j}$ of \eqref{e:R36}, of formal dimension $36+2j$. Those of formal dimension $n\not\equiv0\bmod4$, and $\mathcal R_{36+2j}$ for $j\le18$, are realised by manifolds (Theorems~\ref{t:barge} and~\ref{t:R36}).

\begin{theorem}\label{t:catalogue}
All the algebras in \textup{(E1)--(E5)} and \textup{(E7)} are rationally inflexible, and so are the algebras obtained from them by tensor products and by the construction of Proposition~\ref{p:CVtrick}. Consequently:
\begin{enumerate}
\item Every simply connected closed manifold whose minimal model is one of these algebras is strongly inflexible. This includes all the manifolds of \textup{(E1)--(E5)} and the manifolds realising algebras of \textup{(E7)}.
\item The manifolds in \textup{(E6)} are rationally inflexible and strongly inflexible; more generally so are $T_1\times\dots\times T_k$ and $(T_1\times\dots\times T_k)\#N$, for arbitrary manifolds $T_j$ as in \textup{(1)} and an arbitrary simply connected closed manifold $N$ of the same dimension.
\end{enumerate}
\end{theorem}

\begin{proof}
Rational inflexibility of (E1)--(E5) is proved in the sources quoted, and that of (E7) in Theorem~\ref{t:family}; tensor products are covered by Proposition~\ref{p:products} and the construction $\tilde R$ by Proposition~\ref{p:CVtrick}. Now (1) is Theorem~\ref{t:strong}, and (2) follows from Proposition~\ref{p:products} and Corollary~\ref{c:connsum}.
\end{proof}

Note that for (E6) the statement is new even as far as inflexibility is concerned: the product $T^k$ for $T$ of type $\cA_1$, products of manifolds of different types, and connected sums with arbitrary $N$ are not covered by \cite{CL} or \cite{Amann}.

\subsection{Dimensions}\label{ss:dimensions}

\begin{theorem}\label{t:dimensions}
Let $\mathcal S$ be the smallest set of positive integers which contains $36,38,\dots,72$, every $n\equiv2\bmod4$ with $n\ge38$, the numbers $64$, $66$, $108$, $208$, $228$, and $231+4i$ for all $i\ge0$, and which is closed under addition and under $e\mapsto2e-1$ for even $e$. Then for every $n\in\mathcal S$ there is a simply connected closed rationally inflexible, hence strongly inflexible, $n$-manifold. Explicitly,
\[
 \mathcal S=\{n\ \text{even},\ n\ge36\}\ \cup\ \{n\equiv3\bmod4,\ n\ge71\}\ \cup\ \{n\equiv1\bmod4,\ n\ge109\}.
\]
In particular $\mathcal S$ contains every integer $n\ge106$.
\end{theorem}

\begin{proof}
The generators are the dimensions of (E7), (E1), (E2) and (E3); addition corresponds to products (Proposition~\ref{p:products}) and $e\mapsto2e-1$ to Proposition~\ref{p:CVtrick} followed by Theorem~\ref{t:barge}. The hypothesis of Proposition~\ref{p:CVtrick} on the degrees of generators holds for all even-dimensional algebras obtained from (E1), (E2), (E7) by tensor products, since in each of them every generator has degree less than the formal dimension minus one, and this property is preserved by tensor products and shared by the algebras $\tilde R$ and (E3).

Every even $n\ge36$ lies in $\mathcal S$: the numbers $36,\dots,72$ and all $n\equiv2\bmod4$ are generators, and every multiple of $4$ that is at least $36$ is a sum of multiples of $4$ in $[36,72]$. Applying $e\mapsto2e-1$ to even $e\ge36$ gives every $n\equiv3\bmod4$ with $n\ge71$, and adding $38$ to these gives every $n\equiv1\bmod4$ with $n\ge109$. Conversely, an odd element of $\mathcal S$ is either of the form $2e-1$ with $e\ge36$, or $231+4i$, or a sum of elements at least one of which is odd; induction shows that every odd element $\equiv3\bmod4$ is at least $71$ and every odd element $\equiv1\bmod4$ is at least $71+38=109$. The description was confirmed by machine (Appendix~\ref{app:comp}).
\end{proof}

\begin{corollary}\label{c:gromovall}
Question~\ref{q:gromov}(2) has a negative answer in every degree $m\in\mathcal S$, in particular in every even degree $m\ge36$ and in every degree $m\ge106$: in each of these degrees there is a finite functorial semi-norm which does not vanish on a class of a simply connected space.
\end{corollary}

\begin{proof}
Theorems~\ref{t:dimensions} and~\ref{t:CL76}; see Section~\ref{s:seminorm}.
\end{proof}

By \cite[Theorem~1.3]{CL} the answer is positive in the degrees $1,\dots,6$. By Theorem~\ref{t:deg7} below, the method of this paper cannot produce a negative answer in degree $7$. The degrees $8,\dots,35$, the odd degrees $37,\dots,69$, and the degrees $n\equiv1\bmod4$ between $73$ and $105$ are open.

\subsection{Further consequences}\label{ss:exfurther}

\begin{corollary}\label{c:connectivity}
For every $k\ge1$ there are $k$-connected closed strongly inflexible manifolds; and every finite group is the group of self-homotopy equivalences of the rationalisation of a simply connected closed strongly inflexible manifold.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{t:catalogue}(1) to the manifolds of \cite[Theorem~3.1]{CMV18} and \cite[Theorem~1.5]{CV14}.
\end{proof}

\begin{corollary}\label{c:chiral}
Let $T$ be a simply connected closed rationally inflexible manifold of dimension $2m$ and $\tilde T$ a closed manifold with minimal model $\tilde R$ as in Proposition~\ref{p:CVtrick}. Suppose that the minimal model of $T$ is generated in degrees $<2m-1$. Then $\Dset(\tilde T,\tilde T)=\{0,1\}$, and $\Dset(M,\tilde T)$ is finite for every $M$.
\end{corollary}

\begin{proof}
A self-map of $\tilde T$ has degree $(\deg f)^2\in\{0,1\}$ by Proposition~\ref{p:CVtrick}, and $\tilde T$ is strongly inflexible because $\tilde R$ is rationally inflexible (Proposition~\ref{p:CVtrick}) and by Theorem~\ref{t:strong}.
\end{proof}

Thus there are simply connected strongly inflexible manifolds which are, in addition, \emph{strongly chiral} (they admit no self-map of degree $-1$).

Finally we note a consequence for mapping degree sets. It was asked in \cite[Problem~1.4]{NWW} which finite sets of integers containing $0$ are of the form $\Dset(M,N)$; this was answered in \cite{CMV24}, where it is shown that every finite set containing $0$ is the mapping degree set of a pair of closed manifolds, which can moreover be taken to be simply connected, and where it is observed \cite[Remark~1.2]{CMV24} that finiteness of $\Dset(M,N)\ne\{0\}$ forces $M$ and $N$ to be inflexible. Theorem~\ref{t:strong} shows that on the side of the target this is the only restriction for the known examples: if $N$ is a simply connected closed rationally inflexible manifold, then $\Dset(M,N)$ is finite for \emph{all} $M$.
\section{The paper of Costoya, Mu\~noz and Viruel}\label{s:cmv}

Theorem~\ref{t:strong} contradicts the main results of the paper \cite{CMV}. Since that paper is the only previous work on the existence of simply connected strongly inflexible manifolds, and since its conclusion is the opposite of ours, we examine it in detail. We show (i) that the method of \cite{CMV} cannot succeed for any rationally inflexible algebra, for a structural reason; (ii) that the key cohomology class, which is asserted to be nonzero in \cite[Theorem~5.2]{CMV}, is zero, by exhibiting an explicit primitive; and (iii) where the verification in \cite{CMV} goes wrong. Statements of \cite{CMV} are numbered as in the arXiv version \texttt{arXiv:2101.01961}.

\subsection{The statements in question}\label{ss:cmvclaims}

The main results of \cite{CMV} are the following.

\begin{itemize}
\item \textbf{Theorem A} \cite[Theorem~3.6]{CMV}. Let $M$ be an $n$-manifold, $n\ge4$, with minimal model $R$ and fundamental class $[\nu]$. If there is a dga map $\psi\colon R\to\cA$ into a simply connected dga of finite type \emph{with a positive weight} such that $H(\psi)[\nu]\ne0$, then $M$ is not strongly inflexible.
\item \textbf{Theorem B} \cite[Theorems~5.4 and~6.4, Remark~6.5]{CMV}. Let $\mathcal M$ be one of the inflexible algebras of \cite[Example~3.8]{Amann}, \cite[Section~5]{AL}, \cite[Definition~1.1]{CMV18}, \cite[Definition~4.1]{CMV20}, \cite[Definition~2.1]{CV14}, \cite[Examples~I.1--I.4]{CL}. Then $\mathcal M$ is not strongly inflexible, and no manifold with minimal model $\mathcal M$ is strongly inflexible.
\item \textbf{Conjecture 1.1} of \cite{CMV}. Simply connected strongly inflexible manifolds do not exist.
\end{itemize}
Here a weight is \emph{positive} if all weights are $\ge0$ and the weight-zero part is the degree-zero part \cite[Definition~2.2]{CMV}; and a Sullivan algebra $R$ with Poincar\'e duality cohomology of formal dimension $n$ is called strongly inflexible in \cite{CMV} if for every Sullivan algebra $R'$ with Poincar\'e duality cohomology of formal dimension $n$ the set of degrees of dga maps $R\to R'$ is bounded. The examples \cite[Examples~I.1--I.4]{CL} are the algebras $\cA_1,\dots,\cA_4$ of Table~\ref{tab:four}.

We have no objection to Theorem A, nor to the general results of \cite[Sections~2 and~3]{CMV} on which it rests; we shall use Theorem~A in Section~\ref{s:open}. By contrast:

\begin{theorem}\label{t:cmvfalse}
Theorem~B of \cite{CMV} is false for every algebra in its list, in both of its assertions, and Conjecture~1.1 of \cite{CMV} is false. More precisely, let $\mathcal M$ be a simply connected minimal Sullivan algebra of finite type with Poincar\'e duality cohomology which is rationally inflexible. Then:
\begin{enumerate}
\item $\mathcal M$ is strongly inflexible in the sense of \cite{CMV}: for every Sullivan algebra $R'$ with finite-dimensional cohomology, the set of classes $H(f)[\nu]$, $f\colon\mathcal M\to R'$ a dga map, is finite.
\item Every closed manifold with minimal model $\mathcal M$ is strongly inflexible.
\item The hypothesis of Theorem~A is never satisfied by $\mathcal M$: every dga map from $\mathcal M$ to a cdga with a positive weight kills $[\nu]$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Theorem~\ref{t:main}, (a)$\Rightarrow$(e), applied to $B=R'$; (2) is Theorem~\ref{t:strong}; (3) is Corollary~\ref{c:nopositive}. Each algebra in the list of Theorem~B is rationally inflexible, by the cited sources (this is also how they are described in \cite[Example~5.3, Theorem~6.3]{CMV}); see Section~\ref{s:examples} for details. For the algebras $\cA_1,\dots,\cA_4$, statements (1)--(3) also follow from the explicit certificates of Section~\ref{s:cert} without appeal to Theorem~\ref{t:main}.
\end{proof}

Part (3) explains why the strategy of \cite{CMV} fails: Theorem~A can only be applied to a manifold whose minimal model is \emph{not} rationally inflexible, whereas all the examples of Theorem~B are rationally inflexible by construction. Conversely, Theorem~A applies to every manifold whose minimal model has a positive weight (take $\psi=\id$); these are flexible manifolds. The remaining territory is described in Section~\ref{s:open}.

\subsection{The universal algebra of \texorpdfstring{\cite{CMV}}{CMV} is a square-zero extension}\label{ss:cmvuniversal}

We recall the construction of \cite[Section~4]{CMV} in our notation. Let
\[
 \mathcal M=(\mathcal M_{[2]}\otimes\La(z),d),\qquad \mathcal M_{[2]}=(\La(V_1\oplus V_2),d),\quad dV_1=0,\ dV_2\subseteq\La V_1,\quad dz\in\mathcal M_{[2]},
\]
be a ``$3$-step'' Sullivan algebra. The algebra $\mathcal M_{[2]}$ has the positive weight $\omega(v)=\abs v$ for $v\in V_1$ and $\omega(v)=\abs v+1$ for $v\in V_2$ \cite[Proposition~2.11]{CMV}. Suppose that $dz=P_0+P_1$ with $P_0,P_1$ homogeneous for $\omega$ (necessarily cocycles). The \emph{dot algebra} $\dot{\mathcal M}_{[2]}$ of \cite[Definition~4.5]{CMV} is the free algebra on $V_1\oplus V_2$ and a second copy $\dot V_1\oplus\dot V_2$, divided by all products of two dotted generators, with $d\dot v=\pa(dv)$. In the language of Section~\ref{s:omega},
\begin{equation}\label{e:dotalg}
 \dot{\mathcal M}_{[2]}=\mathcal M_{[2]}\ltimes\Om_{\mathcal M_{[2]}},
\end{equation}
the square-zero extension of Proposition~\ref{p:tangent}, and the map $m\mapsto m+\dot m$ of \cite{CMV} is the tangent map $\tau_1=(\id,\pa)$. The \emph{universal algebra} is
\[
 \mathcal B_{\mathcal M}=\dot{\mathcal M}_{[2]}\otimes\La(u_1,u_2,u_3),\qquad du_1=P_0+\pa P_1,\quad du_2=P_1,\quad du_3=\pa P_0,
\]
with $\abs{u_i}=\abs z$, and $\psi\colon\mathcal M\to\mathcal B_{\mathcal M}$ is the dga map
\begin{equation}\label{e:psi}
 \psi(m)=m+\pa m\quad(m\in\mathcal M_{[2]}),\qquad\psi(z)=u_1+u_2+u_3 .
\end{equation}
It is a dga map because $d\psi(z)=P_0+P_1+\pa P_0+\pa P_1=\psi(dz)$. The weight $\omega$ is extended to $\mathcal B_{\mathcal M}$ by
\begin{equation}\label{e:cmvweight}
\begin{gathered}
 \omega(\dot v)=\omega(v)-\delta,\qquad\delta:=\omega(P_1)-\omega(P_0),\\
 \omega(u_1)=\omega(P_0),\quad\omega(u_2)=\omega(P_1),\quad\omega(u_3)=\omega(P_0)-\delta ,
\end{gathered}
\end{equation}
so that $d$ preserves weights; this weight is positive when $\mathcal M$ is $\delta$-connected \cite[Remark~4.6]{CMV}. The criterion of \cite{CMV} is:

\begin{theorem}[{\cite[Theorem~4.7]{CMV}}]\label{t:cmv47}
Let $\mathcal M$ be as above, with Poincar\'e duality cohomology of formal dimension $n\ge4$ and a fundamental cocycle $\nu\in\mathcal M_{[2]}$. Suppose that
\begin{enumerate}
\item $\mathcal M$ is $\delta$-connected;
\item there is no nonzero $\xi\in H^{n+1-2\abs{dz}}(\mathcal M_{[2]})$ with $\xi[P_0]=0=\xi[P_1]$;
\item for all cocycles $A,B\in\mathcal M_{[2]}^{\,n-\abs{dz}}$ with $[\nu]=[AP_0+BP_1]$, the element $(A-B)\,\pa P_1$ does not lie in $(P_0,\pa P_0,P_1)+\im d$, where $(P_0,\pa P_0,P_1)$ is the ideal of $\dot{\mathcal M}_{[2]}$ generated by these three elements.
\end{enumerate}
Then $H(\psi)[\nu]\ne0$; consequently $\mathcal M$, and every manifold with minimal model $\mathcal M$, is not strongly inflexible.
\end{theorem}

The proof in \cite{CMV} shows that if $\psi(\nu)$ is a coboundary and (2) holds, then (3) fails; the last sentence then follows from (1) and Theorem~A. We see no error in this deduction. What our results show is that its hypotheses cannot be met:

\begin{proposition}\label{p:cmvnogo}
Let $\mathcal M$ be a $3$-step algebra as above, with Poincar\'e duality cohomology and a fundamental cocycle $\nu\in\mathcal M_{[2]}$ which is homogeneous for $\omega$. Suppose that $\mathcal M$ is rationally inflexible, and that $\omega(\nu)\ne0$ and $\omega(\nu)\ne\delta$. Then $\psi(\nu)$ is a coboundary in $\mathcal B_{\mathcal M}$. Explicitly, if $P\in\Om_{\mathcal M}^{n-1}$ is a certificate, $dP=\pa\nu$, then
\begin{equation}\label{e:chi}
 \psi(\nu)=d\chi,\qquad\chi=\frac1{\omega(\nu)}\,L(P)_{\omega(\nu)}+\frac1{\omega(\nu)-\delta}\,L(P)_{\omega(\nu)-\delta},
\end{equation}
where $L\colon\Om_{\mathcal M}\to\mathcal B_{\mathcal M}$ is the $\psi$-linear map with $L(\dot v)=E(\psi(v))$ for the generators $v$ of $\mathcal M$, $E$ is the Euler derivation of the weight $\omega$ on $\mathcal B_{\mathcal M}$ (multiplication by $k$ in weight $k$), and the subscript denotes the component of the given weight. In particular the three hypotheses of Theorem~\ref{t:cmv47} never hold together for a rationally inflexible algebra.
\end{proposition}

\begin{proof}
A certificate exists by Theorem~\ref{t:main}. By Theorem~\ref{t:annihilation}, applied to $f=\psi$ and $\theta=E$, we have $E(\psi(\nu))=d\,L(P)$. Now $\psi(\nu)=\nu+\pa\nu$, where $\nu$ has weight $\omega(\nu)$ and $\pa\nu$ has weight $\omega(\nu)-\delta$ by \eqref{e:cmvweight}. Since $d$ preserves weights, comparing components gives $\omega(\nu)\,\nu=d\,L(P)_{\omega(\nu)}$ and $(\omega(\nu)-\delta)\,\pa\nu=d\,L(P)_{\omega(\nu)-\delta}$, and \eqref{e:chi} follows. If (1) holds, then the weight on $\mathcal B_{\mathcal M}$ is positive, so $\omega(\nu)>0$ and $\omega(\nu)-\delta>0$ because $\nu$ and $\pa\nu$ are nonzero elements of positive degree; thus $H(\psi)[\nu]=0$, and by Theorem~\ref{t:cmv47} hypotheses (2) and (3) cannot both hold.
\end{proof}

\subsection{The Arkowitz--Lupton algebra}\label{ss:cmvAL}

We now specialise to $\mathcal M=\cA_3$, the case treated in detail in \cite[Section~5]{CMV}. The dictionary between the notation of \cite{CMV} and ours is
\[
 x_1,x_2,y_1,y_2,y_3,\gamma\ \longleftrightarrow\ x,y,a,b,c,w,
\]
and we write $X,Y,A,B,C$ for $\dot x,\dot y,\dot a,\dot b,\dot c$ as in Section~\ref{s:cert}. Here
\[
 P_0=x^{15}+y^{12},\qquad P_1=x^4w,\qquad\nu=x^{26},
\]
the weights are $\omega(x)=8$, $\omega(y)=10$, $\omega(a)=34$, $\omega(b)=36$, $\omega(c)=38$, so that $\omega(P_0)=120$, $\omega(P_1)=122$ and $\delta=2$; the dotted generators have weights $6,8,32,34,36$ and $\omega(u_1)=120$, $\omega(u_2)=122$, $\omega(u_3)=118$. The algebra is $7$-connected, so the weight on $\mathcal B_{\mathcal M}$ is positive, and hypotheses (1) and (2) of Theorem~\ref{t:cmv47} hold, the latter because $n+1-2\abs{dz}=-31<0$. In \cite[Theorem~5.2]{CMV} it is asserted that hypothesis (3) holds as well, and hence that $H^{208}(\psi)[\nu]\ne0$.

\begin{theorem}\label{t:cmv52}
For the Arkowitz--Lupton algebra $\cA_3$:
\begin{enumerate}
\item $\psi(\nu)=x^{26}+26\,x^{25}X$ is a coboundary in $\mathcal B_{\mathcal M}$. A primitive is
\[
 \chi=\tfrac1{208}\,L(26P)_{208}+\tfrac1{206}\,L(26P)_{206},
\]
where $P$ is the certificate of Proposition~\ref{p:cert208}; it is written out in Appendix~\ref{app:chi}.
\item Hypothesis (3) of Theorem~\ref{t:cmv47} fails. Indeed, in $\dot{\mathcal M}_{[2]}$,
\begin{equation}\label{e:hyp3}
 x^{15}\,\pa w=\Phi\cdot P_0+\Psi\cdot P_1+\Gamma\cdot\pa P_0+d\eta,
\end{equation}
where
\begin{align*}
 \Phi&=(15x^{10}+y\,ac-3x\,bc)X+(5y\,ab-2x\,ac)Y\\
 &\quad+(xy\,b-x^2c)B+(x^2b-xy\,a)C,\\
 \Psi&=\Phi-\tfrac{15}4\,x^{10}X,\qquad\Gamma=-x^{11}-\tfrac5{12}\,w,\\
 \eta&=-15x^7y^{11}a\,X+12x^8y^{10}a\,Y+(x^{13}ac-x^{12}y\,ab)A\\
 &\quad+(y^{10}bc-x^{13}ab)B+(xy^9bc-y^{10}ac)C .
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) is Proposition~\ref{p:cmvnogo} with $\omega(\nu)=208$ and $\delta=2$, and with the certificate $26P$ of $\pa\nu=26x^{25}X$.

(2) Let $P=P_XX+\dots+P_ZZ$ be the certificate of Proposition~\ref{p:cert208}, so that $dP=x^{25}X$ in $\Om_{\cA_3}$. Every coefficient is of the form $P_V=P_V^0+P_V^1z$ with $P_V^0,P_V^1\in\mathcal M_{[2]}$, and $P_Z\in\mathcal M_{[2]}$. The module $\Om_{\cA_3}$ is free over $\mathcal M_{[2]}$ on the elements $z^\epsilon\dot v$ with $\epsilon\in\{0,1\}$; we compare the components of $dP=x^{25}X$ which contain neither $z$ nor $Z$. For $Q\in\mathcal M_{[2]}$ the part of $d(Qz\dot v)$ free of $z$ is $(-1)^{\abs Q}Q(P_0+P_1)\dot v$, and the part of $d(P_ZZ)$ free of $z$ and $Z$ is $P_Z\,\pa(P_0+P_1)$. Hence, in $\Om_{\mathcal M_{[2]}}$,
\begin{equation}\label{e:zfree}
 d\Pi+\Theta\cdot(P_0+P_1)+P_Z\cdot(\pa P_0+\pa P_1)=x^{25}X,
\end{equation}
where $\Pi=\sum_VP_V^0\dot v$ and $\Theta=\sum_V(-1)^{\abs{P_V^1}}P_V^1\dot v$, the sums being over $v\in\{x,y,a,b,c\}$. From the formulas of Proposition~\ref{p:cert208},
\begin{align*}
 \Theta&=(61x^{10}+4y\,ac-12x\,bc)X+(20y\,ab-8x\,ac)Y\\
 &\quad+(4xy\,b-4x^2c)B+(4x^2b-4xy\,a)C,\\
 \Pi&=-61x^7y^{11}a\,X+48x^8y^{10}a\,Y+(4x^{13}ac-4x^{12}y\,ab)A\\
 &\quad+(4y^{10}bc-4x^{13}ab)B+(4xy^9bc-4y^{10}ac)C .
\end{align*}
Since $w^2=0$ and $w\,\pa w=0$ (because $w=\alpha\beta$ with $\alpha^2=\beta^2=0$), we have, with $P_Z=-4x^{11}-\frac53w$ and $\pa P_1=4x^3w\,X+x^4\pa w$,
\[
 P_Z\,\pa P_1=-16x^{14}w\,X-4x^{15}\pa w=-16x^{10}X\cdot P_1-4x^{15}\pa w .
\]
Moreover $x^{25}X=x^{10}X\cdot P_0-x^{10}y^{12}X$ and $x^{10}y^{12}X=d(x^7y^{11}a\,X)$. Substituting into \eqref{e:zfree} and solving for $x^{15}\pa w$,
\[
 4x^{15}\pa w=(\Theta-x^{10}X)\,P_0+(\Theta-16x^{10}X)\,P_1+P_Z\,\pa P_0+d(\Pi+x^7y^{11}a\,X),
\]
which is \eqref{e:hyp3} after division by $4$.

Finally, let $A,B\in\mathcal M_{[2]}^{88}$ be cocycles with $[\nu]=[AP_0+BP_1]$. As computed in \cite{CMV}, $H^{88}(\mathcal M_{[2]})$ is spanned by $[x^{11}]$ and $[w]$, and necessarily $A=x^{11}+d\eta_A$, $B=e\,w+d\eta_B$ with $e\in\QQ$; then $(A-B)\,\pa P_1=4x^{14}w\,X+x^{15}\pa w+d\bigl((\eta_A-\eta_B)\pa P_1\bigr)$, and $4x^{14}wX=4x^{10}X\cdot P_1$. By \eqref{e:hyp3} this lies in $(P_0,\pa P_0,P_1)+\im d$.
\end{proof}

The identity \eqref{e:hyp3} is elementary to verify by hand given Proposition~\ref{p:cert208}, and it has also been confirmed by exact rational computation (Appendix~\ref{app:comp}).

\subsection{Where the verification in \texorpdfstring{\cite{CMV}}{CMV} fails}\label{ss:cmverror}

The proof of \cite[Theorem~5.2]{CMV} tries to show that $x^{15}\pa w$ is not in $(P_0,\pa P_0,P_1)+\im d$, by assuming an identity of the shape \eqref{e:hyp3} and deriving a contradiction. The computation mishandles the signs of products of odd elements. Recall $w=\alpha\beta$ with $\alpha=xb-ya$ and $\beta=xc-yb$, all three of $\alpha$, $\beta$, $\pa\alpha$ being of odd degree. Hence
\begin{equation}\label{e:leibniz}
 \pa w=(\pa\alpha)\,\beta+\alpha\,(\pa\beta)=-\beta\,(\pa\alpha)+\alpha\,(\pa\beta).
\end{equation}
The expansion of $\pa w$ given in \cite[Section~5]{CMV} immediately after the definition of the dot algebra (their formula for $\dot\gamma$) agrees with \eqref{e:leibniz}: the coefficient of $X$ is $2x\,bc-y\,ac$ and the coefficient of $Y$ is $2y\,ab-x\,ac$. But in the proof of \cite[Theorem~5.2]{CMV}, in the display which follows the words ``the equality $X=Y+d\eta$ becomes'', the element $x^{15}\pa w$ is replaced by
\[
 x^{15}\bigl(-\beta y\,A+(\beta x-\alpha y)B+\alpha x\,C\bigr)+x^{15}\bigl((\beta b+\alpha c)X-(\beta a+\alpha b)Y\bigr)=x^{15}\bigl(\beta\,(\pa\alpha)+\alpha\,(\pa\beta)\bigr),
\]
which differs from \eqref{e:leibniz} in the sign of the first term. For instance $\beta b+\alpha c=-y\,ac$, whereas the coefficient of $X$ in $\pa w$ is $b\beta+\alpha c=2x\,bc-y\,ac$. The remainder of the argument is carried out with the incorrect expression: the left-hand side of the equation which is reduced modulo $(w,y^{12})$ is computed there from $\beta b+\alpha c=-y\,ac$. A second inconsistency of the same kind, in the opposite direction, occurs on the right-hand side of that equation, where the term written $3x^{14}y\,a\beta$ is evaluated as $-3x^{15}y\,ac+3x^{14}y^2ab$, which is the value of $3x^{14}y\,\beta a$. The final contradiction (\cite[Lemma~5.9]{CMV}) is obtained from the resulting coefficients. Thus the argument does not concern the element $x^{15}\pa w$ of hypothesis (3); for that element, \eqref{e:hyp3} holds.

\begin{remark}\label{r:cmvother}
We have not tried to decide whether the element $x^{15}(\beta\,\pa\alpha+\alpha\,\pa\beta)$ which is actually treated in \cite{CMV} lies in $(P_0,\pa P_0,P_1)+\im d$; this is irrelevant for Theorem~\ref{t:cmv47}.
\end{remark}

\subsection{The other cases of Theorem B}\label{ss:cmvrest}

\emph{The remaining algebras of \cite[Example~5.3]{CMV}.} In \cite[Theorem~5.4]{CMV} it is stated that the other algebras of the table \cite[Example~5.3]{CMV}, namely $\cA_1$, $\cA_2$, $\cA_4$, the family of \cite{CMV18} and \cite[Example~3.8]{Amann}, ``can be analogously treated''. By Proposition~\ref{p:cmvnogo} the conclusion $H(\psi)[\nu]\ne0$ is false in each case. For $\cA_1$ there is an additional problem: the weights are $\omega(x)=2$, $\omega(y)=4$, $\omega(P_0)=36$, $\omega(P_1)=38$, so again $\delta=2$, and $\omega(\dot x)=0$. The weight on $\mathcal B_{\mathcal M}$ is therefore not positive, in accordance with the fact that $\cA_1$ is only $1$-connected, and hypothesis (1) of Theorem~\ref{t:cmv47} fails; Theorem~\ref{t:cmv47} cannot be applied to $\cA_1$ at all. Nevertheless $\psi(\nu)=y^{16}+16y^{15}Y$ has weight components $64$ and $62$, and Proposition~\ref{p:cmvnogo} gives the primitive $\chi=\frac1{64}L(16P)_{64}+\frac1{62}L(16P)_{62}$ with $P$ the certificate of Proposition~\ref{p:cert64} (Appendix~\ref{app:chi}). The analogue of \eqref{e:hyp3} for $\cA_1$, obtained in the same way from Proposition~\ref{p:cert64}, is
\begin{equation}\label{e:hyp3A1}
 2y^{9}\,\pa w=(\Theta-y^6Y)\,P_0+(\Theta-4y^6Y)\,P_1+P_Z\,\pa P_0+d(\Pi+x^{15}y^5a\,Y),
\end{equation}
with $P_0=x^{18}+y^9$, $P_1=y^2w$, $P_Z=-2y^7-\frac59w$ and
\begin{align*}
 \Theta&=(10x\,bc-4y\,ac)X+(19y^6-6y\,ab+2x\,ac)Y\\
 &\quad+(2xy\,c-2y^2b)A+(2y^2a-2xy\,b)B,\\
 \Pi&=36x^{14}y^6a\,X-19x^{15}y^5a\,Y+(2x^{15}y\,ab-2x^{16}ac)A\\
 &\quad+(2x^{16}ab-2y^7bc)B+(2y^7ac-2xy^6bc)C .
\end{align*}

\emph{The algebras of \cite{CV14,CMV18,CMV20}.} The argument of \cite[Theorem~6.4, Remark~6.5]{CMV} for these algebras deduces the non-vanishing of $H(\psi)[\nu]$, for a map $\psi$ into a positively weighted algebra, from \cite[Theorem~5.2]{CMV} by a spectral sequence comparison \cite[Lemma~6.1]{CMV}. Since the input is false, so is the output; and by Corollary~\ref{c:nopositive} the conclusion cannot hold for any map into a positively weighted algebra.

\emph{Section 7 of \cite{CMV}.} The statements \cite[Propositions~7.1, 7.3, 7.5, 7.6]{CMV} assert that certain constructions preserve the property of \emph{not} being strongly inflexible; we have no objection to them, but they do not apply to any of the known examples. The corollaries \cite[Corollaries~7.2, 7.4, 7.7]{CMV}, which assert that the products $M^k$, the connected sums $M^{\#k}$ and the non-spin examples of \cite[Appendix~II]{CL} are not strongly inflexible, are false. The first two families are strongly inflexible by Proposition~\ref{p:products} and Corollary~\ref{c:connsum}. The third family consists of the connected sums $T^k\#N$, where $N$ is the nontrivial sphere bundle over $S^2$ \cite[Proposition~II.13]{CL}; these are rationally inflexible, hence strongly inflexible, by Corollary~\ref{c:connsum}. (In \cite[Corollary~7.7]{CMV} these manifolds are described as products $T^k\times N$. Such a product is not even inflexible, since $N$ is flexible; compare the following proposition.)

\begin{proposition}\label{p:prodany}
Let $T$ be a simply connected closed rationally inflexible manifold and $W$ a closed oriented connected manifold of positive dimension. Then $T\times W$ is strongly inflexible if and only if $W$ is.
\end{proposition}

\begin{proof}
Let $m=\dim T$, $k=\dim W$. Suppose $W$ is strongly inflexible and let $M$ be an $(m+k)$-manifold. For $f=(f_1,f_2)\colon M\to T\times W$ we have $\deg f=\seq{f_1^*\omega_T\cup f_2^*\omega_W,[M]}=\pm\seq{f_2^*\omega_W,f_1^*\omega_T\cap[M]}$. The class $f_1^*\omega_T$ ranges over a finite subset $S\subseteq H^m(M;\QQ)$ by Theorem~\ref{t:strong}(1). For each $s\in S$ with $s\cap[M]\ne0$ there are, by Thom's theorem \cite[Theorem~3.1(1)]{CL}, a $k$-manifold $N_s$, a map $g_s\colon N_s\to M$ and a nonzero rational $a_s$ with $s\cap[M]=a_s\,(g_s)_*[N_s]$. Then $\seq{f_2^*\omega_W,s\cap[M]}=a_s\deg(f_2\circ g_s)\in a_s\cdot\Dset(N_s,W)$, a finite set. Hence $\Dset(M,T\times W)$ is finite. Conversely, if $\Dset(N,W)$ is infinite for some $N$, then so is $\Dset(T\times N,T\times W)\supseteq\Dset(N,W)$.
\end{proof}
\section{Finite functorial semi-norms and Gromov's question}\label{s:seminorm}

\subsection{Functorial semi-norms}\label{ss:fsn}

We follow Gromov \cite[Section~5.34]{Gro99} and Crowley--L\"oh \cite[Section~2]{CL}. A \emph{semi-norm} on a real vector space $E$ is a function $\norm{\cdot}\colon E\to[0,\infty]$ with $\norm0=0$, $\norm{a\xi}=\abs a\norm\xi$ for $a\ne0$, and $\norm{\xi+\xi'}\le\norm\xi+\norm{\xi'}$. It is \emph{finite} if it does not take the value $\infty$.

\begin{definition}[{\cite[Definition~2.1]{CL}}]\label{d:fsn}
A \emph{functorial semi-norm in degree $m$} is a choice of a semi-norm $\norm\cdot$ on $H_m(X;\RR)$ for every topological space $X$ such that $\norm{f_*\xi}\le\norm\xi$ for every continuous map $f\colon X\to Y$ and every $\xi\in H_m(X;\RR)$. It is \emph{finite} if all these semi-norms are finite.
\end{definition}

The basic example is the $\ell^1$-semi-norm, whose value on the fundamental class of a manifold is Gromov's simplicial volume \cite{Gro82}. A functorial semi-norm gives a \emph{degree theorem}: for a map $f\colon M\to T$ of $n$-manifolds, $\abs{\deg f}\cdot\norm{[T]}\le\norm{[M]}$ \cite[Remark~2.6]{CL}. The $\ell^1$-semi-norm vanishes on all classes of simply connected spaces \cite{Gro82}, and Gromov asked whether this is so for every functorial semi-norm \cite[Remark~5.35(b)]{Gro99}. Crowley and L\"oh made the question precise in two parts.

\begin{question}[{\cite[Question~1.1]{CL}}]\label{q:gromov}
Let $m\ge1$.
\begin{enumerate}
\item Does every (possibly infinite) functorial semi-norm in degree $m$ take only the values $0$ and $\infty$ on homology classes of simply connected spaces?
\item Does every finite functorial semi-norm in degree $m$ vanish on homology classes of simply connected spaces?
\end{enumerate}
\end{question}

They answered (1) negatively in the degrees $64$ and $108k$, $208k$, $228k$ ($k\ge1$) \cite[Theorem~1.2, Corollary~II.7]{CL}, answered (2) positively in the degrees $1,\dots,6$ \cite[Theorem~1.3]{CL}, and reduced (2) to the existence of strongly inflexible manifolds:

\begin{theorem}[{\cite[Proposition~7.6]{CL}}]\label{t:CL76}
For $m\ge4$ the following are equivalent:
\begin{enumerate}
\item there is a finite functorial semi-norm in degree $m$ which is nonzero on some homology class of some simply connected space;
\item there is a simply connected closed strongly inflexible $m$-manifold.
\end{enumerate}
\end{theorem}

In \cite[Remark~7.5]{CL} it is stated that no simply connected strongly inflexible manifold was known, and that part (2) of Question~\ref{q:gromov} therefore remained open in all degrees $m\ge7$; Costoya, Mu\~noz and Viruel conjectured that such manifolds do not exist \cite[Conjecture~1.1]{CMV}, which is equivalent to a positive answer to Question~\ref{q:gromov}(2) in all degrees.

\subsection{The answer}\label{ss:answer}

\begin{theorem}\label{t:gromov}
Let $m$ be the dimension of a simply connected closed rationally inflexible manifold; for instance let $m$ be any element of the set $\mathcal S$ of Theorem~\ref{t:dimensions}, which contains every even $m\ge36$ and every $m\ge106$. Then there is a finite functorial semi-norm in degree $m$ which is nonzero on a homology class of a simply connected space. Thus Question~\ref{q:gromov}(2) has a negative answer in degree $m$, and \cite[Conjecture~1.1]{CMV} is false.
\end{theorem}

\begin{proof}
By Theorem~\ref{t:strong} there is a simply connected closed strongly inflexible $m$-manifold, and Theorem~\ref{t:CL76} applies.
\end{proof}

Using only the four algebras of Table~\ref{tab:four}, products give the additive semigroup generated by $64,108,208,228$, which contains every multiple of $4$ from $572$ on, because the Frobenius number of $\seq{16,27,52,57}$ is $142$. The new algebras of Section~\ref{ss:R36} and the other examples of Section~\ref{s:examples} give the much larger set of Theorem~\ref{t:dimensions}.

\subsection{An explicit semi-norm}\label{ss:explicit}

The semi-norm in the proof of Theorem~\ref{t:CL76} is the \emph{domination semi-norm} of \cite[Definition~7.3]{CL}, obtained from the function $M\mapsto\sup\{\abs d\mid d\in\Dset(M,T)\}$ on manifolds by the extension procedure of \cite[Section~4]{CL}. Rigid classes give a more direct construction, which also works in degrees below the dimension.

\begin{theorem}\label{t:pullbacknorm}
Let $T$ be a simply connected space with rational cohomology of finite type and let $u\in H^m(T;\QQ)$ be a class which corresponds to an infinitesimally rigid class of the minimal model of $T$. For a topological space $X$ and $\xi\in H_m(X;\RR)$ put
\[
 p_u(\xi):=\sup\bigl\{\abs{\seq{f^*u,\xi}}\ \bigm|\ f\colon X\to T\text{ continuous}\bigr\}.
\]
Then $p_u$ is a finite functorial semi-norm in degree $m$, and $p_u(\xi)\ge\abs{\seq{u,\xi}}$ for $\xi\in H_m(T;\RR)$. In particular, if $u\ne0$ then $p_u$ is nonzero on a homology class of the simply connected space $T$.
\end{theorem}

\begin{proof}
As a supremum of absolute values of linear functionals, $p_u$ satisfies $p_u(0)=0$, homogeneity and the triangle inequality. If $g\colon X\to Y$ is continuous and $f\colon Y\to T$, then $\seq{f^*u,g_*\xi}=\seq{(fg)^*u,\xi}$, so $p_u(g_*\xi)\le p_u(\xi)$. Taking $f=\id_T$ gives $p_u(\xi)\ge\abs{\seq{u,\xi}}$ on $H_m(T;\RR)$.

It remains to prove finiteness. Let $X$ be any space and $\xi\in H_m(X;\RR)$. A singular cycle representing $\xi$ involves finitely many singular simplices, so there are a finite CW complex $K$, a map $\kappa\colon K\to X$ and a class $\xi'\in H_m(K;\RR)$ with $\kappa_*\xi'=\xi$ (compare the proof of \cite[Corollary~3.2]{CL}). For $f\colon X\to T$ we get $\seq{f^*u,\xi}=\seq{(f\kappa)^*u,\xi'}$. By Theorem~\ref{t:spaces}, applied to $K$, the classes $(f\kappa)^*u$ range over a finite subset $S\subseteq H^m(K;\QQ)$. Hence $p_u(\xi)\le\max_{s\in S}\abs{\seq{s,\xi'}}<\infty$.
\end{proof}

\begin{corollary}\label{c:pT}
Let $T$ be a simply connected closed rationally inflexible $n$-manifold and $p_T:=p_{\omega_T}$. Then $p_T$ is a finite functorial semi-norm in degree $n$ with the following properties.
\begin{enumerate}
\item $p_T([M])=\max\{\abs d\mid d\in\Dset(M,T)\}$ for every $n$-manifold $M$; in particular $p_T([T])=1$.
\item $\abs{\deg f}\le p_T([M])$ for every map $f\colon M\to T$, and more generally $\abs{\deg g}\cdot p_T([M'])\le p_T([M])$ for every map $g\colon M\to M'$ of $n$-manifolds.
\item $p_T$ takes integer values on the image of $H_n(X;\ZZ)\to H_n(X;\RR)$, for every space $X$.
\item $p_T\le\norm\cdot_T$, where $\norm\cdot_T$ is the domination semi-norm of \cite[Definition~7.3]{CL}; both are finite and equal to $1$ on $[T]$.
\item $p_T([\#_kT])\ge k$ for every $k\ge1$; in particular $p_T$ is unbounded on fundamental classes of simply connected $n$-manifolds.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By \eqref{e:deg}, $\seq{f^*\omega_T,[M]}=\deg f$, and the supremum over the finite set $\Dset(M,T)$ is a maximum. Since $T$ is inflexible, $\Dset(T,T)\subseteq\{-1,0,1\}$ and $1$ occurs.
(2) The first inequality is (1), the second is functoriality.
(3) $\omega_T$ is the image of an integral class, so $\seq{f^*\omega_T,\xi}\in\ZZ$ for integral $\xi$, and the supremum of a bounded set of integers is an integer.
(4) By \cite[Theorem~4.2]{CL} the domination semi-norm is the largest functorial semi-norm in degree $n$ whose value on $[M]$ equals $\sup\{\abs d\mid d\in\Dset(M,T)\}$ for every $n$-manifold $M$; by (1), $p_T$ is such a semi-norm. Finiteness of $\norm\cdot_T$ is \cite[Remark~7.5]{CL} together with Theorem~\ref{t:strong}.
(5) Proposition~\ref{p:connsumdegrees}.
\end{proof}

\begin{remark}\label{r:notl1}
The semi-norms $p_T$ and $\norm\cdot_T$ are not dominated by any multiple of the $\ell^1$-semi-norm, since the latter vanishes on $[T]$. Nor does $p_T$ come from a functorial semi-norm on the singular chain complex in the sense of \cite[Section~5]{CL}: by \cite[Corollary~5.3]{CL} every functorial semi-norm on singular homology which is induced from a finite functorial semi-norm on singular chains vanishes on simply connected spaces. Thus $p_T$ is a finite functorial semi-norm of a genuinely different nature from the $\ell^1$-semi-norm: it is defined by a supremum over maps \emph{out of} the space, into a fixed target, rather than by an infimum over cycles.
\end{remark}

\subsection{Degrees below the dimension}\label{ss:lowdeg}

Theorem~\ref{t:pullbacknorm} applies to rigid classes of any degree, so it is natural to ask in which degrees infinitesimally rigid classes exist. For products the answer is immediate from Proposition~\ref{p:rigidalg}(4): if $T_1$ is rationally inflexible of dimension $n_1$ and $T_2$ is any simply connected space of finite type, then $\omega_{T_1}\otimes1\in H^{n_1}(T_1\times T_2;\QQ)$ is infinitesimally rigid. In the other direction, an infinitesimally rigid class of positive degree $m$ on a simply connected space gives, by Theorems~\ref{t:pullbacknorm} and~\ref{t:CL76}, a simply connected strongly inflexible $m$-manifold when $m\ge4$. Hence:

\begin{corollary}\label{c:rigiddegrees}
Let $m\ge4$. If some simply connected Sullivan algebra of finite type has a nonzero infinitesimally rigid class of degree $m$, then there is a simply connected closed strongly inflexible $m$-manifold, and Question~\ref{q:gromov}(2) has a negative answer in degree $m$.
\end{corollary}

\begin{proof}
Let $R$ be the algebra and $u$ the class. By \cite[Section~17]{FHT} there is a simply connected CW complex $T$ of finite type with minimal model $R$. By Theorem~\ref{t:pullbacknorm} the finite functorial semi-norm $p_u$ is nonzero on a class of $T$, and Theorem~\ref{t:CL76} gives the manifold.
\end{proof}

This removes Poincar\'e duality from the problem of finding new degrees: \emph{any} Sullivan algebra with a nonzero infinitesimally rigid class of degree $m$ will do, and the condition $[\pa z]=0$ is a finite linear computation. No such class exists in degrees $1,\dots,7$ (Theorem~\ref{t:deg7}). Moreover, for the four algebras of Table~\ref{tab:four} the subalgebra $\mathcal R$ of infinitesimally rigid classes is $\QQ\oplus\QQ[\nu]$, by a computation modulo a large prime (Section~\ref{ss:compder}). The smallest degree in which a simply connected space has a nonzero rigid class is not known; it lies between $8$ and $36$.
\section{Quantitative results}\label{s:quant}

In this section $T$ denotes a simply connected closed $n$-manifold with rationally inflexible minimal model $R=(\La V,d)$, so that $T$ is strongly inflexible. We study how large and how numerous the degrees of maps $M\to T$ can be, determine the self-degree sets of the basic examples, and show that there are no infinitesimally rigid classes in degrees at most $7$.

\subsection{A bound in terms of Betti numbers}\label{ss:cohbound}

The bound \eqref{e:milnorbound} depends on the dimensions of the auxiliary spaces $W_i$, which in turn depend on the cdga $B$. When $B=\APL(M)$ one can do better and use only the Betti numbers of $M$.

Let $A$ be a cdga over $\QQ$ with $\dim H^k(A)<\infty$ for the relevant $k$. For each $k$ choose a complement $H_k$ of $B^k(A)$ in $Z^k(A)$, a linear projection $\pi_k\colon A^k\to H_k$ which on $Z^k(A)$ is the projection along $B^k(A)$, and a linear map $s_k\colon A^{k+1}\to A^k$ which vanishes on $H_{k+1}$ and on a chosen complement of $Z^{k+1}(A)$ in $A^{k+1}$, and satisfies $d\circ s_k=\id$ on $B^{k+1}(A)$. Thus $s_k$ and $\pi_k$ are defined on all of $A^{k+1}$, resp.\ $A^k$. Let $R=\La(v_1,\dots,v_r)$ be finitely generated with $dv_i\in\La(v_1,\dots,v_{i-1})$.

\begin{lemma}\label{l:cohnormal}
Every dga map $\varphi\colon R\to A$ is homotopic to a dga map $\psi$ of the form
\[
 \psi(v_i)=s\bigl(\psi(dv_i)\bigr)+h_i,\qquad h_i\in H_{\abs{v_i}}\qquad(i=1,\dots,r).
\]
Such a map is determined by $h=(h_1,\dots,h_r)\in\mathcal H:=\bigoplus_iH_{\abs{v_i}}$; for every $h\in\mathcal H$ the formulas above, read with $s$ defined on all of $A$, define an algebra map $\psi_h\colon R\to A$, and the elements $F_i(h):=\psi_h(dv_i)$ and $\psi_h(v_i)$ depend polynomially on $h$. The map $\psi_h$ commutes with $d$ exactly when, for every $i$, $F_i(h)$ is a cocycle with $\pi(F_i(h))=0$; by induction on $i$ (if $\psi_h$ commutes with $d$ on $v_1,\dots,v_{i-1}$, then $F_i(h)$ is automatically a cocycle) this is equivalent to the polynomial equations $\pi(F_i(h))=0$ and $F_i(h)-d\,s(F_i(h))=0$, $i=1,\dots,r$.
\end{lemma}

\begin{proof}
This is the argument of Proposition~\ref{p:normal}, with the subspaces $W_i$ replaced by the images of the maps $h\mapsto s(F_i(h))+h_i$. If $\varphi$ is already of this form on $v_1,\dots,v_{i-1}$, then $\varphi(v_i)-s(F_i)$ is a cocycle, equal to $h_i+db$ with $h_i\in H_{\abs{v_i}}$, and the homotopy $F(v_i)=\varphi(v_i)-d(tb)$ of the proof of Proposition~\ref{p:normal} moves $\varphi(v_i)$ to $s(F_i)+h_i$ without changing the earlier values. The remaining assertions follow by induction on $i$.
\end{proof}

Define integers $\delta(v_i)$ recursively by $\delta(v_i)=1$ if $dv_i=0$, and otherwise $\delta(v_i)=\max\bigl(1,\max_\mu\sum_s\delta(v_{j_s})\bigr)$, the inner maximum over the monomials $\mu=v_{j_1}\cdots v_{j_k}$ of $dv_i$. Then $F_i$ is a polynomial of degree at most $\delta(v_i)$.

\begin{theorem}\label{t:cohbound}
Let $T$ be a simply connected closed $n$-manifold whose fundamental class is infinitesimally rigid in $\trunc Rn=\La(v_1,\dots,v_r)$, and let $D=\max\bigl(1,\max_i\delta(v_i)\bigr)$; this does not depend on $M$. For every closed oriented $n$-manifold $M$, simply connected or not,
\[
 \#\Dset(M,T)\ \le\ D\,(2D-1)^{\,m-1},\qquad m=\sum_{i=1}^r b_{\abs{v_i}}(M),
\]
provided $m\ge1$; if $m=0$ then $\Dset(M,T)=\{0\}$.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{l:cohnormal} with $A=\APL(M)$. The normal-form maps form the real points of an algebraic set $\mathcal V\subseteq\mathcal H\otimes\RR\cong\RR^m$ cut out by equations of degree at most $D$, and $h\mapsto[\psi_h(\nu)]$ is polynomial. The argument of Proposition~\ref{p:derivative} applies verbatim along $C^1$ curves in $\mathcal V$, and shows that this function is locally constant on $\mathcal V$; by Theorem~\ref{t:rag} the number of components is at most $D(2D-1)^{m-1}$. If $m=0$, then $\mathcal H=0$ and $\psi_0$ vanishes on all generators by induction, so $f^*\omega_T=0$ for all $f$.
\end{proof}

\begin{corollary}\label{c:T64bound}
For every closed oriented $64$-manifold $M$,
\[
 \#\Dset(M,T_{64})\ \le\ 18\cdot35^{\,b_2+b_4+b_9+b_{11}+b_{13}+b_{35}-1},\qquad b_k=b_k(M),
\]
where $T_{64}$ is any manifold with minimal model $\cA_1$, provided $b_2+b_4+b_9+b_{11}+b_{13}+b_{35}\ge1$; otherwise $\Dset(M,T_{64})=\{0\}$. In particular the bound does not involve the middle Betti number $b_{32}(M)$.
\end{corollary}

\begin{proof}
For $\cA_1$ one has $\delta(x)=\delta(y)=1$, $\delta(a)=\delta(b)=\delta(c)=4$, and $F_z$ has degree at most $\max(2+\delta(w),18,9)=18$ with $\delta(w)=10$.
\end{proof}

\subsection{The size of the degrees is not controlled by the Betti numbers}\label{ss:kreck}

The number of degrees is bounded by Betti numbers; their size is not.

\begin{proposition}\label{p:kreck}
Let $T$ be a simply connected closed $n$-manifold with $n=2q\ge6$. For every integer $b\ge1$ there is a simply connected, stably parallelisable closed $n$-manifold $M_b$ with $b_i(M_b)=b_i(T)$ for all $i\ne q$, and a map $M_b\to T$ whose degree is a nonzero multiple of $b$.
\end{proposition}

\begin{proof}
Write $T=T_0\cup_\alpha e^n$ with a single top cell, and let $N_b=T_0\cup_{\alpha\circ\rho_b}e^n$, where $\rho_b\colon S^{n-1}\to S^{n-1}$ has degree $b$. The identity of $T_0$ and a cone on $\rho_b$ give a map $g_b\colon N_b\to T$ of degree $b$ on the top cell. Since $\alpha_*=0$ on $H_{n-1}$, the boundary map of the top cell of $N_b$ is zero as well, so $H_n(N_b;\ZZ)\cong\ZZ$ and $g_b$ induces isomorphisms on rational homology. Since the stable homotopy groups of spheres are finite in positive degrees, framed bordism of $N_b$ is rationally isomorphic to its rational homology, and some nonzero multiple $a_b[N_b]$ is represented by a stably framed manifold $f\colon M\to N_b$. Replace the constant map $N_b\to BO$ by a fibration $B\to BO$ with $B\simeq N_b$; $B$ has the homotopy type of a CW complex of finite type, and the stable framing of $M$ together with $f$ gives a normal $B$-structure on $M$ lifting $f$. By surgery below the middle dimension \cite[Proposition~4]{Kreck}, $f$ is normally $B$-bordant to a $q$-equivalence $f_b\colon M_b\to N_b$. Then $M_b$ is simply connected and stably parallelisable, $(f_b)_*[M_b]=a_b[N_b]$, and $H_i(M_b;\QQ)\cong H_i(N_b;\QQ)\cong H_i(T;\QQ)$ for $i<q$; by Poincar\'e duality also for $i>q$. The composite $g_b\circ f_b$ has degree $a_bb$.
\end{proof}

For $T=T_{64}$ the manifolds $M_b$ have the same Betti numbers as $T$ outside degree $32$, so by Corollary~\ref{c:T64bound} the number of elements of $\Dset(M_b,T_{64})$ is bounded independently of $b$, while $\max\abs{\Dset(M_b,T_{64})}\ge b$. Whether $\max\abs{\Dset(M,T_{64})}$ can be bounded by a function of \emph{all} Betti numbers of $M$, including $b_{32}$, is open.

\subsection{Self-degree sets}\label{ss:selfdeg}

\begin{proposition}\label{p:selfdeg}
The sets of degrees of dga endomorphisms of the algebras of Table~\ref{tab:four} are
\[
 \{0,1\}\ \text{for }\cA_1,\cA_2,\cA_3,\qquad\{-1,0,1\}\ \text{for }\cA_4 .
\]
Consequently a manifold $T$ of type $\cA_1$, $\cA_2$ or $\cA_3$ satisfies $\Dset(T,T)=\{0,1\}$: it is strongly inflexible and strongly chiral. For $\cA_4$, the automorphism $(x,y,a,b,c,z)\mapsto(x,-y,-a,b,-c,z)$ has degree $-1$.
\end{proposition}

\begin{proof}
Let $\varphi$ be an endomorphism and write $\varphi(z)=\ell z+Q$ with $Q$ decomposable. Every monomial in the differential of an element which is linear in $a,b,c$ is divisible by $xy$; hence in $\varphi(dz)=\ell\,dz+dQ$ the coefficients of the pure powers $x^p$, $y^q$ receive no contribution from $dQ$. A monomial containing exactly the two odd letters $ab$ can only arise in $dQ$ from a term $g\,abc$ of $Q$; for $\cA_2,\cA_3,\cA_4$ no such term exists for degree reasons, and for $\cA_1$ the only one is $x\,abc$, whose differential $x^4y\,bc-x^3y^2ac+x^2y^3ab$ contains no $y^4ab$.

$\cA_1$: $\varphi(x)=\lambda x$, $\varphi(y)=\mu y+\kappa x^2$, $\varphi(a)=\lambda^3\mu\,a$ with $\lambda^3\kappa=0$. If $\lambda=0$, then $\varphi(a)=\varphi(w)=0$; the coefficient of $y^4ab$ gives $\ell=0$, then the coefficients of $y^9$ and $x^{18}$ give $\mu^9=\kappa^9=0$, and $\varphi$ has degree $0$. Otherwise $\kappa=0$, $\varphi(b)=\lambda^2\mu^2b$, and the coefficients of $y^9$, $x^{18}$, $y^4ab$ give $\mu^9=\lambda^{18}=\lambda^5\mu^7$. Hence $\mu^2=\lambda^5$, and $\lambda^{45}=\mu^{18}=\lambda^{36}$, so $\lambda=1$ and $\mu=1$; the degree is $\mu^{16}=1$.

$\cA_2$: $\varphi(x)=\lambda x$, $\varphi(y)=\mu y$ and $\lambda^{15}=\mu^{10}=\lambda^5\mu^7=\ell$. If $\ell\ne0$, then $\lambda^3=\mu^2$, so $\lambda=t^2$, $\mu=t^3$ with $t\in\QQ$, and $\mu^{10}=\lambda^5\mu^7$ reads $t^{30}=t^{31}$, so $t=1$.

$\cA_3$: $\lambda^{15}=\mu^{12}=\lambda^9\mu^5$; if nonzero, $\lambda^5=\mu^4$, so $\lambda=t^4$, $\mu=t^5$, and $\mu^{12}=\lambda^9\mu^5$ reads $t^{60}=t^{61}$.

$\cA_4$: $\lambda^{12}=\mu^{10}=\lambda^5\mu^6$; if nonzero, $\lambda^7=\mu^6$, so $\lambda=t^6$, $\mu=t^7$, and $t^{72}=t^{70}$ gives $t=\pm1$. For $t=-1$ the displayed automorphism sends $w\mapsto-w$, $y\,w\mapsto y\,w$ and $\nu=y^{19}\mapsto-\nu$.

The degree of $\varphi$ is $\mu^{16}$, $\mu^{18}$, $\lambda^{26}$, $\mu^{19}$ respectively. The integral statements follow from $\Dset(T,T)\subseteq\{\deg\varphi\}$ and $\{0,1\}\subseteq\Dset(T,T)$.
\end{proof}

Whether the automorphism of degree $-1$ of $\cA_4$ is induced by a self-map of a manifold of type $\cA_4$ is not known to us.

\begin{proposition}\label{p:powers}
Let $T$ be of type $\cA_1$, $\cA_2$ or $\cA_3$ and $k\ge1$. Then $\Dset(T^k,T^k)=\{0,1\}$; thus $T^k$ is strongly inflexible and strongly chiral.
\end{proposition}

\begin{proof}
Strong inflexibility is Proposition~\ref{p:products}; it remains to exclude degree $-1$. We treat $\cA_1$; the other two cases are simpler because the generators of lowest degree are all of the form $x_i$. (For $\cA_3$, for instance: if $\varphi(y_i)=0$ then $\varphi(a_i)=\varphi(b_i)=\varphi(c_i)=0$ and $d\varphi(z_i)=L_i^{15}$; the monomials $x_j^4y_j^2a_jb_j$ force the linear part of $\varphi(z_i)$ to vanish, and since every polynomial monomial of $dQ$ is divisible by some $y_l$, $L_i=0$.) Let $\varphi$ be an endomorphism of $\cA_1^{\otimes k}$, $\varphi(x_i)=L_i=\sum_j\lambda_{ij}x_j$, $\varphi(y_i)=\sum_j\mu_{ij}y_j+\kappa_i$ with $\kappa_i$ quadratic in the $x_j$, and $\varphi(a_i)=\sum_j\alpha_{ij}a_j$, the $a_j$ spanning degree $9$. Applying $d$ gives $L_i^3(\sum_j\mu_{ij}y_j+\kappa_i)=\sum_j\alpha_{ij}x_j^3y_j$, so $L_i^3\kappa_i=0$ and $L_i^3\mu_{ij}=\alpha_{ij}x_j^3$. If some $L_i=0$, then $\varphi(a_i)=\varphi(w_i)=0$ and $d\varphi(z_i)=\varphi(y_i)^9+\varphi(x_i)^{18}=\varphi(y_i)^9$; write $\varphi(z_i)=\sum_j\ell_{ij}z_j+Q$ with $Q$ decomposable. The left side $\varphi(y_i)^9$ has no monomial containing $a_jb_j$, and $dQ$ has no monomial $y_j^4a_jb_j$, so $\ell_{ij}=0$ for all $j$; then the monomials $y_j^9$, which do not occur in $dQ$, give $\mu_{ij}=0$, and $\kappa_i^9=dQ$ forces $\kappa_i=0$, because every polynomial monomial of $dQ$ is divisible by some $y_l$, whereas $\kappa_i^9$ is a polynomial in the $x_l$ alone. So $\varphi(y_i)=0$ and $\varphi(\nu)=0$. If all $L_i\ne0$, then $\kappa_i=0$ for all $i$. If moreover $\mu_{ij}=0$ for all $j$, for some $i$, then $\varphi(y_i)=0$ and $\varphi(\nu)=0$. Otherwise, by unique factorisation, $L_i=\lambda_ix_{\sigma(i)}$, $\varphi(y_i)=\mu_iy_{\sigma(i)}$ for a map $\sigma$. If $\sigma$ is not injective, $\varphi(\prod_iy_i^{16})$ contains a factor $y_j^{32}$, which is exact, and the degree is $0$. If $\sigma$ is a bijection, $\varphi(\nu)=\prod_i\mu_i^{16}\,\nu$, so the degree is $\ge0$.
\end{proof}

The analogous statement for the algebra $\cA_4^{\otimes k}$ fails, as it must, since the exponent $19$ is odd.

\begin{proposition}\label{p:sumsets}
Let $T$ be of type $\cA_1$, $\cA_2$ or $\cA_3$, $k,l\ge0$, $k+l\ge1$. Then $\Dset(\#_kT\,\#_l\overline T,\,T)=\{-l,\dots,k\}$.
\end{proposition}

\begin{proof}
Collapsing all but $k'\le k$ copies of $T$ and $l'\le l$ copies of $\overline T$ gives a map of degree $k'-l'$, so the right side is contained in the left. Conversely, $\pi_{n-1}(T)\otimes\QQ\cong(V^{n-1})^\vee=0$, because all generators of the minimal model have degree less than $n-1$, and then the rational sum inclusion \cite[Lemma~II.2]{CL} shows that the degree of a map from a connected sum to $T$ is a sum of degrees of rational maps from the summands to the minimal model of $T$; by Proposition~\ref{p:selfdeg} these lie in $\{0,1\}$ for $T$ and in $\{0,-1\}$ for $\overline T$.
\end{proof}

Hence the semi-norm $p_T$ of Corollary~\ref{c:pT} satisfies $p_T([\#_kT])=k$, and a map $\#_kT\to\#_jT$ has degree $d$ with $\abs d\,j\le k$. In particular, every integer interval containing $0$ is a mapping degree set $\Dset(M,T)$ with fixed target $T$. Which other finite sets containing $0$ arise with a fixed strongly inflexible target is open.

\subsection{Mapping degree sets with strongly inflexible source and target}\label{ss:cmv24}

Costoya, Mu\~noz and Viruel proved that every finite set $A\subseteq\ZZ$ containing $0$ is of the form $\Dset(M,N)$ for simply connected closed manifolds $M,N$ \cite[Theorem~C, Corollary~D]{CMV24}, answering \cite[Problem~1.4]{NWW}. Their manifolds are connected sums of manifolds whose minimal models are of the form $K_q(A)=A\otimes\La(y)$, $dy=q\mu$, where $A$ is a rationally inflexible algebra with fundamental cocycle $\mu$. Since $y\mapsto qy$ identifies $K_q(A)$ with the algebra $\tilde A$ of Proposition~\ref{p:CVtrick}, the algebras $K_q(A)$ are rationally inflexible; hence the building blocks are strongly inflexible, and so are their connected sums by Corollary~\ref{c:connsum}. Thus:

\begin{corollary}\label{c:cmv24strong}
Every finite set $A\subseteq\ZZ$ with $0\in A$ is the mapping degree set $\Dset(M,N)$ of a pair of simply connected closed manifolds which are both strongly inflexible; namely, the manifolds constructed in the proof of \cite[Corollary~D]{CMV24}.
\end{corollary}

\subsection{No rigid classes in degrees at most seven}\label{ss:lowdegree}

We now show that the condition $[\pa u]=0$ cannot be satisfied by a nonzero class of positive degree at most $7$, in any simply connected Sullivan algebra. Let $R=(\La V,d)$ be minimal with $V^1=0$, and let $\mu\colon\Om_R\to R$ be the $R$-linear map with $\mu(\dot v)=v$. For a monomial $m$ of word length $\ell$ one has $\mu(\pa m)=\ell\,m$. We filter $\Om_R=R\otimes\dot V$ by the word length of the coefficient.

\begin{lemma}\label{l:linquad}
Let $u\in R^k$ be a cocycle with $[\pa u]=0$. Then the linear part of $u$ vanishes, and after replacing $u$ by $u-dv$ for some $v\in V^{k-1}$, also the quadratic part of $u$ vanishes.
\end{lemma}

\begin{proof}
For $r\in R$ and $v\in V$ we have $d(r\dot v)=(dr)\dot v\pm r\,\pa(dv)$; as $R$ is minimal, $dr$ and $dv$ are decomposable, so every coboundary of $\Om_R$ has coefficients of word length $\ge1$. The linear part $u_1$ of $u$ contributes $\dot u_1$, of coefficient length $0$, to $\pa u$; hence $u_1=0$. Next, the part of coefficient length $1$ of a coboundary $d\omega$ equals $\pa(d_2\omega_0)$, where $\omega_0=\sum c_i\dot v_i$ is the part of $\omega$ of coefficient length $0$ and $d_2$ is the quadratic part of the differential, applied to $\sum c_iv_i$. Comparing parts of coefficient length $1$ in $\pa u=d\omega$ gives $\pa u_2=\pa(d_2v)$ with $v=\sum c_iv_i$, and $\pa$ is injective on $\La^2V$ because $\mu\circ\pa=2$ there. So $u_2=d_2v$, and $u-dv$ has no linear and no quadratic part.
\end{proof}

\begin{theorem}\label{t:deg7}
Let $R$ be a simply connected minimal Sullivan algebra and $u\in R^k$ a cocycle with $1\le k\le7$ and $[\pa u]=0$. Then $[u]=0$. In particular, the minimal model of a simply connected closed manifold of dimension at most $7$ is never rationally inflexible.
\end{theorem}

\begin{proof}
By Lemma~\ref{l:linquad} we may assume $u\in\La^{\ge3}V$; since $V^1=0$, this disposes of $k\le5$. Write $x_i$ for a basis of $V^2$, $y_j$ for $V^3$, $w_m$ for $V^4$. By minimality $dy_j=q_j\in\La^2V^2$ and $dw_m=\sum_jL_{mj}y_j$ with $L_{mj}\in V^2$.

\emph{Degree $6$.} Here $u\in\La^3V^2$. Since $R^1=0$ and $R^3=V^3$, a primitive $P$ of $\pa u$ has the form $\sum\alpha_{ij}\,y_j\dot x_i+\sum\beta_{aj}\,x_a\dot y_j+\sum\gamma_r\dot z_r$ with $z_r\in V^5$, and
\[
 dP=\sum\alpha_{ij}\,q_j\dot x_i+\sum\beta_{aj}\,x_a\,\pa q_j+\sum\gamma_r\,\pa(dz_r).
\]
Split $dz_r=C_r^{(2)}+C_r^{(3)}$ by word length. The part of coefficient length $1$ gives $\sum\gamma_r\pa C_r^{(2)}=0$, so $\sum\gamma_rC_r^{(2)}=0$. Applying $\mu$ to the remaining identity gives
\[
 3u=\sum\alpha_{ij}x_iq_j+2\sum\beta_{aj}x_aq_j+3\sum\gamma_rC_r^{(3)} ,
\]
and here $x_iq_j=d(x_iy_j)$ and $\sum\gamma_rC_r^{(3)}=\sum\gamma_r\,dz_r$. So $u$ is a coboundary.

\emph{Degree $7$.} The only monomials of word length $\ge3$ in degree $7$ are $x_ax_by_j$, so $u=\sum_jF_jy_j$ with $F_j\in\La^2V^2$. Since $R^4=V^4\oplus\La^2V^2$, a primitive has the form
\[
 P=\sum_i(c_{im}w_m+Q_i)\,\dot x_i+\sum_{j,l}B_{jl}\,y_l\dot y_j+\sum_{a,m}e_{am}\,x_a\dot w_m+\sum_r\gamma_r\dot z_r,
\]
with $z_r\in V^6$ and $Q_i\in\La^2V^2$,
with summation over $m$ understood. As in degree $6$, $\sum\gamma_r(dz_r)^{(2)}=0$, and $G:=\sum\gamma_r\,dz_r=\sum_jG_jy_j$ is a coboundary of word length $3$. Using $d(y_l\dot y_j)=q_l\dot y_j-y_l\,\pa q_j$ and $\pa(dw_m)=\sum_j(\pa L_{mj})y_j+\sum_jL_{mj}\dot y_j$, the coefficient of $\dot y_j$ in $\pa u=dP$ gives
\[
 F_j=\sum_lB_{jl}q_l+\sum_{a,m}e_{am}x_aL_{mj}+G_j ,
\]
whence, modulo coboundaries, $u\equiv\sum_{j,l}B_{jl}\,y_jq_l+d\bigl(\sum e_{am}x_aw_m\bigr)+G\equiv\sum_{j,l}B_{jl}\,y_jq_l$. On the other hand, applying $\mu$ to $\pa u=dP$, with $\mu(q_l\dot y_j)=q_ly_j$ and $\mu(y_l\,\pa q_j)=2y_lq_j$,
\[
 3u=\sum c_{im}x_i\,dw_m+\sum_{j,l}(B_{jl}-2B_{lj})\,y_jq_l+2\sum e_{am}x_a\,dw_m+3G\ \equiv\ \sum_{j,l}(B_{jl}-2B_{lj})\,y_jq_l .
\]
Since $d(y_jy_l)=q_jy_l-y_jq_l$, every sum $\sum A_{jl}y_jq_l$ with $A$ antisymmetric is a coboundary. Writing $B=S+A$ with $S$ symmetric and $A$ antisymmetric we get $u\equiv\sum S_{jl}y_jq_l$ and $3u\equiv-\sum S_{jl}y_jq_l$, hence $4u\equiv0$ and $[u]=0$.

For the last assertion: if the minimal model were rationally inflexible, its fundamental class would be infinitesimally rigid by Theorem~\ref{t:main}.
\end{proof}

Simply connected closed manifolds of dimension at most $6$ are formal, hence flexible \cite[Proposition~6.17]{CL}; formality fails in dimension $7$, and Theorem~\ref{t:deg7} shows that nevertheless no simply connected $7$-manifold has a rationally inflexible model. Combined with Corollary~\ref{c:rigiddegrees} and Theorem~\ref{t:R36}: the smallest positive degree $k_0$ of a nonzero infinitesimally rigid class in a simply connected Sullivan algebra satisfies $8\le k_0\le36$, and the same bounds hold for the smallest formal dimension of a simply connected rationally inflexible Poincar\'e duality algebra.

\subsection{Pullbacks versus homotopy classes}\label{ss:homclasses}

Strong inflexibility is a finiteness statement about the pullback of one cohomology class, not about homotopy classes of maps. For example, let $T$ be of type $\cA_1$ and $M=T\#(S^{35}\times S^{29})$. Then $\Dset(M,T)=\{0,1\}$ by the argument of Proposition~\ref{p:sumsets}, since every map $S^{35}\times S^{29}\to T$ is rationally of degree $0$. But $\pi_{35}(T)\otimes\QQ\cong(V^{35})^\vee\ne0$; if $g\colon S^{35}\to T$ has infinite order, the composites of the pinch map $M\to T\vee(S^{35}\times S^{29})$ with $\id\vee(kg\circ\mathrm{pr}_1)$, $k\in\ZZ$, are pairwise non-homotopic maps of degree $1$, distinguished by their restrictions to $S^{35}\subset M$.

Similarly, if $M$ and $T$ carry Riemannian metrics and $T$ is strongly inflexible, then every Lipschitz map $M\to T$ has degree at most $p_T([M])$ in absolute value, whatever its Lipschitz constant; for flexible targets such as spheres the general bound $\abs{\deg f}\le\mathrm{Lip}(f)^n\operatorname{vol}M/\operatorname{vol}T$ is sharp up to constants. Compare \cite{BGM}, where the growth of degrees of Lipschitz self-maps of simply connected manifolds is studied.
\section{Integrality, inflexibility without rational inflexibility, and open problems}\label{s:open}

Theorem~\ref{t:main} is a statement about Sullivan algebras, and Theorem~\ref{t:strong} transfers one direction of it to manifolds. In this section we ask how much of the converse survives at the level of manifolds. The new input is an integrality property of self-maps of finite complexes, which turns the weights of Section~\ref{ss:derweights} into weights with non-negative values on generators.

\subsection{Integrality}\label{ss:integrality}

\begin{theorem}\label{t:integral}
Let $T$ be a simply connected closed $n$-manifold with minimal model $R$, and suppose that $T$ admits a self-map of degree $d\notin\{-1,0,1\}$. Then $R$ admits a weight in which all generators, in a suitable choice of generating space, have non-negative weight and in which $[\nu]$ has positive weight.
\end{theorem}

\begin{proof}
Let $f$ be the self-map and $\varphi$ an endomorphism of $R$ modelling it, as in \eqref{e:mapmodel}; then $\deg\varphi=d$, so $\varphi$ is an automorphism by Lemma~\ref{l:degiso}, and it restricts to an automorphism of $\trunc Rn$. The linear part of $\varphi$ on $V^k=R^{+,k}/(R^+\cdot R^+)^k$ is, under the isomorphism $V^k\cong\Hom(\pi_k(T),\QQ)$ of \cite[Section~15]{FHT}, the dual of $f_*\otimes\QQ$ on $\pi_k(T)\otimes\QQ$. Since $T$ is a simply connected finite complex, $\pi_k(T)$ is finitely generated, and $f_*$ preserves the lattice $\pi_k(T)/\text{torsion}$. Hence the characteristic polynomial of the linear part of $\varphi$ on each $V^k$ has integer coefficients and leading coefficient $1$, and its eigenvalues are algebraic integers; they are nonzero since $\varphi$ is an automorphism.

Now run the proof of Proposition~\ref{p:autweight} for $\varphi$ on $R'=\trunc Rn$ and $c=[\nu]$, $\delta=d$. Choose a prime $p$ dividing $d$ and put $\ell(\mu)=v_p(N_{K/\QQ}(\mu))$. The resulting weight $E$ acts on the generalised $\mu$-eigenspace $R'_\mu$ of $\varphi$ by $\ell(\mu)$. It preserves $R'^+$ and $R'^+\cdot R'^+$ and is diagonalisable over $\QQ$, so there is an $E$-stable complement $W$ of $R'^+\cdot R'^+$ in $R'^+$; then $R'=\La W$, and $E$ acts on $W\otimes\Qbar\cong V\otimes\Qbar$ with the values $\ell(\mu)$, $\mu$ running over the eigenvalues of the linear part of $\varphi$. These are algebraic integers, so $N_{K/\QQ}(\mu)\in\ZZ\setminus\{0\}$ and $\ell(\mu)\ge0$. The fundamental class has weight $\ell(d)=[K:\QQ]\,v_p(d)>0$.

Finally the weight extends from $\trunc Rn$ to $R$ by Lemma~\ref{l:extend}(3). In that extension a new generator receives the weight of a homogeneous class in $H(\trunc RN)$; since all generators of $\trunc RN$ have non-negative weight, so has every element, and so the new generators have non-negative weight as well.
\end{proof}

\begin{corollary}\label{c:nonneg}
Let $R$ be a simply connected minimal Sullivan algebra with Poincar\'e duality cohomology. Suppose that every weight on $R$ for which some homogeneous generating space consists of elements of non-negative weight assigns weight $0$ to $[\nu]$. Then every simply connected closed manifold with minimal model $R$ is inflexible.
\end{corollary}

Together with the results already proved, this gives the following picture for a simply connected closed manifold $T$ with minimal model $R$.
\begin{enumerate}
\item[(i)] If no weight on $R$ detects $[\nu]$, then $T$ is strongly inflexible (Theorems~\ref{t:main} and~\ref{t:strong}).
\item[(ii)] If some \emph{positive} weight on $R$ detects $[\nu]$, then $T$ is flexible, and not strongly inflexible \cite[Corollary~4.1]{Manin}, \cite[Theorem~A]{CMV}.
\item[(iii)] If some weight with non-negative values on generators detects $[\nu]$, but no positive weight does, we do not know whether $T$ is flexible.
\item[(iv)] If some weight detects $[\nu]$, but no weight with non-negative values on generators does, then $T$ is inflexible (Corollary~\ref{c:nonneg}), but $R$ is not rationally inflexible, and we do not know whether $T$ is strongly inflexible.
\end{enumerate}
The next subsection shows that case (iv) occurs.

\subsection{An inflexible manifold whose model is flexible}\label{ss:gap}

Let $\cA=\cA_3$ be the Arkowitz--Lupton algebra of Table~\ref{tab:four}, with generators $x,y,a,b,c,z$ of degrees $8,10,33,35,37,119$ and fundamental cocycle $x^{26}$. Define
\[
 \mathcal N=\cA\otimes\La(s,t,\sigma,\tau,\zeta),\qquad
 \abs s=102,\ \abs t=106,\ \abs\sigma=203,\ \abs\tau=317,\ \abs\zeta=207,
\]
\[
 ds=dt=0,\qquad d\sigma=s^2,\qquad d\tau=t^3,\qquad d\zeta=st-x^{26}.
\]
Let $E$ be the derivation of $\mathcal N$ which is zero on $\cA$ and on $\zeta$ and multiplies $s,t,\sigma,\tau$ by $1,-1,2,-3$.

\begin{theorem}\label{t:gap}
\begin{enumerate}
\item $\mathcal N$ is a simply connected elliptic minimal Sullivan algebra with Poincar\'e duality cohomology of formal dimension $729$. Choosing $\alpha'\in\cA^{415}$ with $d\alpha'=x^{52}$, the element
\[
 \nu=\zeta\,x^{26}st^2-x^{26}\sigma t^3+\alpha' st^2
\]
is a fundamental cocycle.
\item $E$ is a weight on $\mathcal N$, and $E[\nu]=-[\nu]$; in particular $\mathcal N$ is not rationally inflexible: the automorphisms $u^E$, $u\in\QQ^\times$, have degree $u^{-1}$.
\item Every degree-zero derivation $\theta$ of $\mathcal N$ commuting with $d$ has linear part equal to $\lambda\cdot E$ for some $\lambda\in\QQ$, and $\theta[\nu]=-\lambda[\nu]$.
\item Every simply connected closed $729$-manifold with minimal model $\mathcal N$ is inflexible. Such manifolds exist.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The generators have degree at least $8$ and the differential is decomposable, so $\mathcal N$ is a simply connected minimal Sullivan algebra. The polynomial part of the differential, $x^3y,x^2y^2,xy^3,x^{15}+y^{12},s^2,t^3,st-x^{26}$, has only the trivial common zero, so $\mathcal N$ is elliptic and has Poincar\'e duality cohomology \cite[Section~32]{FHT}; its formal dimension is $208+(203+317+207)-(101+105)=729$. The element $x^{52}$ has degree $416>208$, so it is a coboundary in $\cA$, and $\alpha'$ exists. A direct computation gives
\[
 d\nu=(st-x^{26})x^{26}st^2-x^{26}s^2t^3+x^{52}st^2=0 .
\]
To see that $[\nu]\ne0$, write $\mathcal N=\mathcal C\otimes\La(\zeta)$ with $\mathcal C=\cA\otimes\La(s,\sigma)\otimes\La(t,\tau)$. The cohomology of $\La(s,\sigma)$ is spanned by $1,s$ and that of $\La(t,\tau)$ by $1,t,t^2$; so $H(\mathcal C)=H(\cA)\otimes\QQ[s]/(s^2)\otimes\QQ[t]/(t^3)$ is a Poincar\'e duality algebra of formal dimension $208+102+212=522$ with top class $[x^{26}st^2]$. Since $d\zeta\in\mathcal C$ is a cocycle, there is the Gysin sequence
\[
 H^{729}(\mathcal C)\longrightarrow H^{729}(\mathcal N)\stackrel{\pi}{\longrightarrow}H^{522}(\mathcal C)\xrightarrow{\ \cdot[d\zeta]\ }H^{730}(\mathcal C),
\]
where $\pi$ sends the class of a cocycle $\gamma_0+\zeta\gamma_1$, $\gamma_i\in\mathcal C$, to $[\gamma_1]$. The outer groups vanish, so $\pi$ is an isomorphism, and $\pi[\nu]=[x^{26}st^2]\ne0$. Hence $[\nu]\ne0$.

(2) $E$ commutes with $d$: $d\sigma=s^2$ has weight $2$, $d\tau=t^3$ has weight $-3$, $d\zeta=st-x^{26}$ has weight $0$. The three terms of $\nu$ have weights $0+1-2$, $2-3$ and $1-2$, so $E\nu=-\nu$.

(3) We have $\mathcal N^k=\cA^k$ for $k\in\{8,10,33,35,37\}$, since these degrees are below $102$, and $\mathcal N^{119}=\cA^{119}$, since $\cA^{17}=\cA^{13}=0$; hence $\theta(\cA)\subseteq\cA$, and $\theta|_{\cA}$ is a derivation of $\cA$ commuting with $d$. By Remark~\ref{r:plustwo}, $\theta x=\theta y=0$; then $\theta a,\theta b,\theta c\in\QQ a,\QQ b,\QQ c$ vanish as well, and $\theta z=\ell z+Q$ with $\ell\,dz=-dQ$ exact in $\La(x,y,a,b,c)$, so $\ell=0$. Thus $\theta$ has zero linear part on $\cA$ and $\theta(x)=0$.

The ideal generated by $\cA^+$, $t$, $\tau$, $\zeta$ is a differential ideal, with quotient $\La(s,\sigma)$, $d\sigma=s^2$; and $\theta$ preserves it, because $\theta$ maps $\cA^+$ into $\cA^+$, and $\La(s,\sigma)$ has no nonzero element in the degrees $106$, $317$, $207$ of $t,\tau,\zeta$, so that $\theta t$, $\theta\tau$, $\theta\zeta$ lie in the ideal. So $\theta$ induces a derivation of $\La(s,\sigma)$, necessarily $s\mapsto\lambda_ss$, $\sigma\mapsto\lambda_\sigma\sigma$, and $d\theta\sigma=\theta(s^2)$ gives $\lambda_\sigma=2\lambda_s$. In the same way, using the differential ideal generated by $\cA^+$, $s$, $\sigma$, $\zeta$, with quotient $\La(t,\tau)$, which has no nonzero element in the degrees $102$, $203$, $207$, we get $\lambda_\tau=3\lambda_t$. Finally write $\theta s=\lambda_ss+a_s$, $\theta t=\lambda_tt+a_t$ with $a_s,a_t\in\cA$, and $\theta\zeta=\lambda_\zeta\zeta+D_0+sD_1+tD_2$ with $D_i\in\cA$ (these are the only decomposable elements of degree $207$). Then
\[
 d\theta\zeta=\lambda_\zeta(st-x^{26})+dD_0+s\,dD_1+t\,dD_2,\qquad \theta(d\zeta)=(\lambda_s+\lambda_t)st+a_st+sa_t ,
\]
and since $\mathcal N\supseteq\cA\otimes\QQ[s,t]$ freely, comparing the components of $st$ and of $1$ gives $\lambda_\zeta=\lambda_s+\lambda_t$ and $\lambda_\zeta x^{26}=dD_0$. As $x^{26}$ is not a coboundary in $\cA$, $\lambda_\zeta=0$. Hence the linear part of $\theta$ is $\lambda_sE$. The derivation $\theta-\lambda_sE$ has zero linear part, so it raises word length and acts nilpotently on $\mathcal N^{729}$, hence trivially on the one-dimensional space $H^{729}$. Thus $\theta[\nu]=\lambda_sE[\nu]=-\lambda_s[\nu]$.

(4) By (3), any weight on $\mathcal N$ has Euler derivation with linear part $\lambda E$, so in any generating space the generators corresponding to $s$ and $t$ have weights $\lambda$ and $-\lambda$. If all generators have non-negative weight, then $\lambda=0$ and $[\nu]$ has weight $0$. Corollary~\ref{c:nonneg} applies. Since $729$ is odd, Theorem~\ref{t:barge} gives a simply connected closed smooth manifold with minimal model $\mathcal N$.
\end{proof}

The proof of (4) can also be phrased directly, without Theorem~\ref{t:integral}. The automorphisms of $\mathcal N$ form a linear algebraic group $G$ over $\QQ$ whose Lie algebra is the Lie algebra of degree-zero derivations commuting with $d$. By (3), the image of the identity component $G^\circ$ under the ``linear part'' homomorphism $G\to\GL(V)$ is the one-dimensional torus $\{u^{E}\}$, and an automorphism with trivial linear part is unipotent, hence of degree $1$. So every $\varphi\in G^\circ(\QQ)$ has the linear part of some $u^E$, $u\in\QQ^\times$, and degree $u^{-1}$. If $\varphi$ models a self-map $f$, then $u$ is the eigenvalue of $f_*$ on $\pi_{102}\otimes\QQ\cong\QQ$ and $u^{-1}$ the eigenvalue on $\pi_{106}\otimes\QQ\cong\QQ$; both are integers, so $u=\pm1$. Since $G/G^\circ$ is finite, a power of every automorphism lies in $G^\circ$, and every self-map of nonzero degree $d$ satisfies $d^k=\pm1$ for some $k\ge1$, hence $d=\pm1$.

\begin{remark}\label{r:gapcmv}
For the algebra $\mathcal N$ the criterion of \cite[Theorem~A]{CMV} cannot be used either: if $f\colon\mathcal N\to B$ is any dga map such that $f(x^{26})=d\xi$ is a coboundary, then $H(f)[\nu]=0$. Indeed, writing $X=f(x)^{26}$, $S=f(s)$, $T=f(t)$, $\Sigma=f(\sigma)$, $Z'=f(\zeta)+\xi$ (so that $dZ'=ST$), and $\beta=f(\alpha')-\xi X$ (a cocycle), one checks
\[
 f(\nu)=d\bigl(\xi T^2(Z'S-\Sigma T)-\beta Z'T\bigr).
\]
In a target with a positive weight, $f(x^{26})$ is a coboundary by Corollary~\ref{c:weightzero}, since $x^{26}$ is infinitesimally rigid in $\cA$; hence $H(f)[\nu]=0$ for every map into a positively weighted cdga, although $\mathcal N$ is not rationally inflexible.
\end{remark}

\begin{remark}
Variants of this construction with $\abs s=4$, $\abs t=12$, $d\zeta=st-x^2$ fail: there $x^2\equiv st$ and $s^2=d\sigma$ make $x^{14}$, and hence $x^{15}$, a coboundary, so that the rigid top class of $\cA$ no longer enters, and Corollary~\ref{c:nonneg} gives no conclusion. The choice $d\zeta=st-x^{26}$, which uses the infinitesimally rigid top class of $\cA$, is what prevents this.
\end{remark}

\subsection{Open problems}\label{ss:openproblems}

\begin{question}\label{q:converse}
Is every simply connected closed strongly inflexible manifold rationally inflexible? Equivalently, by Theorem~\ref{t:main}: if the minimal model of $T$ has a weight detecting $[\nu]$, is $\Dset(M,T)$ infinite for some $M$?
\end{question}

By Theorem~\ref{t:gap}, the manifolds $T_{729}$ with model $\mathcal N$ are inflexible but not rationally inflexible, so at least one of the implications \eqref{e:chain} is not reversible. If $T_{729}$ is strongly inflexible, the answer to Question~\ref{q:converse} is negative; if not, then strong inflexibility is strictly stronger than inflexibility for simply connected manifolds. Precomposing a model of a map $M\to T_{729}$ with $u^E$ multiplies the degree by $u^{-1}$, so the question is whether, for a suitable $M$, infinitely many of these rational maps are realised by maps of spaces; the integrality argument above uses that the source is $T_{729}$ itself and does not apply.

\begin{question}\label{q:nonneg}
Let $T$ be a simply connected closed manifold whose minimal model has a weight with non-negative values on generators detecting $[\nu]$. Is $T$ flexible? This is the case of positive weights by \cite{Amann,Manin}.
\end{question}

\begin{question}\label{q:dim}
What is the smallest dimension of a simply connected closed strongly inflexible manifold? It lies between $7$ and $36$: the upper bound is Theorem~\ref{t:R36}, and the lower bound holds because simply connected closed manifolds of dimension at most $6$ are formal, hence flexible \cite[Proposition~6.17]{CL}. The smallest dimension of a simply connected closed manifold with rationally inflexible model lies between $8$ and $36$, by Theorems~\ref{t:deg7} and~\ref{t:R36}. In which of the dimensions $37,\dots,105$ not covered by Theorem~\ref{t:dimensions} do strongly inflexible simply connected manifolds exist?
\end{question}

\begin{question}\label{q:size}
For a fixed strongly inflexible $T$, is $\max\abs{\Dset(M,T)}$ bounded by a function of the Betti numbers of $M$ (Section~\ref{ss:kreck})? Which finite sets containing $0$ are of the form $\Dset(M,T)$ for one fixed $T$?
\end{question}

\begin{question}\label{q:seminorm}
Is the semi-norm $p_T$ of Corollary~\ref{c:pT} equal to the domination semi-norm $\norm\cdot_T$ of \cite{CL}? Is $p_T\le C\norm\cdot_S$ for the surface semi-norm, which would answer \cite[Question~2.5]{CL}?
\end{question}

\begin{question}\label{q:nilpotent}
Theorem~\ref{t:main} assumes simple connectivity. For nilpotent spaces with Poincar\'e duality, the implication (c)$\Rightarrow$(e), and hence the strong inflexibility of nilpotent manifolds whose models satisfy (c), holds with the same proof; does (a)$\Rightarrow$(b) hold for nilpotent Sullivan algebras?
\end{question}

Finally we recall the questions from the literature which are settled here. The question of Crowley and L\"oh whether simply connected strongly inflexible manifolds exist \cite[Remark~7.5]{CL}, \cite[Example~3.2]{Loh} has a positive answer; Gromov's question on finite functorial semi-norms \cite[Question~1.1(2)]{CL} has a negative answer in every degree of Theorem~\ref{t:dimensions}; and Conjecture~1.1 of \cite{CMV} is false. Neofytidis asked whether inflexible manifolds can be dominated by flexible ones \cite[Section~5.3]{Neo14}. For strongly inflexible targets the answer is negative: if $g\colon M\to T$ has degree $e\ne0$, then $\Dset(M,T)\supseteq e\cdot\Dset(M,M)$, so a flexible $M$ cannot dominate a strongly inflexible $T$. In particular no simply connected manifold with rationally inflexible minimal model is dominated by a flexible manifold. For inflexible targets which are not known to be strongly inflexible, such as the manifolds of Theorem~\ref{t:gap}, the question remains open.
\appendix

\section{Explicit primitives in the universal algebra}\label{app:chi}

In this appendix we write out the primitives $\chi$ of Theorem~\ref{t:cmv52}(1) and of Section~\ref{ss:cmvrest}, with $d\chi=\psi(\nu)$ in the algebra $\mathcal B_{\mathcal M}$ of \cite{CMV}. We use the notation of Section~\ref{s:cmv}: $x,y,a,b,c$ are the generators of $\mathcal M_{[2]}$, the dotted generators are written $X,Y,A,B,C$, and $u_1,u_2,u_3$ are the generators of $\mathcal B_{\mathcal M}$ with
\[
 du_1=P_0+\pa P_1,\qquad du_2=P_1,\qquad du_3=\pa P_0 .
\]
Every monomial is written as an ordered product of letters in the order $x,y,a,b,c,X,Y,A,B,C,u_1,u_2,u_3$; this fixes the signs. Both primitives were obtained from the certificates of Propositions~\ref{p:cert208} and~\ref{p:cert64} by the formula \eqref{e:chi}, expanded by machine, and the identity $d\chi=\psi(\nu)$ was then verified by exact rational arithmetic (Appendix~\ref{app:comp}). The reader who wishes to check them by hand will find it easier to verify Proposition~\ref{p:cmvnogo} and the certificate, from which the formula for $\chi$ follows.

\subsection{The Arkowitz--Lupton algebra $\cA_3$}

Here $P_0=x^{15}+y^{12}$, $P_1=x^4w$ and $\psi(\nu)=x^{26}+26x^{25}X$; the primitive has $51$ terms:
{\small
\begin{align*}
\chi={}& -\tfrac{442}{309}\,yacXu_3 -\tfrac{26}{45}\,yacXu_2 -\,yacXu_1\\
& -\tfrac{1300}{309}\,yabYu_3 -\tfrac{52}{9}\,yabYu_2 -5\,yabYu_1\\
& -\tfrac{130}{309}\,y^{2}bAu_3 +\tfrac{26}{63}\,y^{2}bAu_2 +\tfrac{130}{309}\,y^{2}aBu_3\\
& -\tfrac{26}{63}\,y^{2}aBu_2 +\tfrac{5}{12}\,y^{2}abu_3 -\tfrac{65}{159}\,y^{2}abu_2\\
& -\,y^{10}bcB +\,y^{10}acC +\tfrac{1196}{309}\,xbcXu_3\\
& +\tfrac{676}{315}\,xbcXu_2 +3\,xbcXu_1 +\tfrac{494}{309}\,xacYu_3\\
& +\tfrac{754}{315}\,xacYu_2 +2\,xacYu_1 +\tfrac{130}{309}\,xycAu_3\\
& -\tfrac{26}{63}\,xycAu_2 -\tfrac{104}{103}\,xybBu_3 -\tfrac{104}{105}\,xybBu_2\\
& -\,xybBu_1 +\tfrac{182}{309}\,xyaCu_3 +\tfrac{442}{315}\,xyaCu_2\\
& +\,xyaCu_1 -\tfrac{5}{12}\,xyacu_3 +\tfrac{65}{159}\,xyacu_2\\
& -\,xy^{9}bcC +\tfrac{182}{309}\,x^{2}cBu_3 +\tfrac{442}{315}\,x^{2}cBu_2\\
& +\,x^{2}cBu_1 -\tfrac{182}{309}\,x^{2}bCu_3 -\tfrac{442}{315}\,x^{2}bCu_2\\
& -\,x^{2}bCu_1 +\tfrac{5}{12}\,x^{2}bcu_3 -\tfrac{65}{159}\,x^{2}bcu_2\\
& +\tfrac{754}{103}\,x^{7}y^{11}aX -\tfrac{2392}{103}\,x^{8}y^{10}aY -\tfrac{104}{103}\,x^{8}y^{11}A\\
& -\,x^{8}y^{11}a +\tfrac{117}{17}\,x^{10}Xu_3 -\tfrac{61}{4}\,x^{10}Xu_2\\
& -\tfrac{442}{103}\,x^{10}Xu_1 +\tfrac{208}{103}\,x^{11}u_3 +\,x^{11}u_1\\
& +\,x^{12}yabA -\,x^{13}acA +\,x^{13}abB.
\end{align*}
}

\subsection{The algebra $\cA_1$}

Here $P_0=x^{18}+y^{9}$, $P_1=y^2w$ and $\psi(\nu)=y^{16}+16y^{15}Y$; the primitive has $51$ terms:
{\small
\begin{align*}
\chi={}& \tfrac{16}{9}\,yacXu_3 +\tfrac{656}{297}\,yacXu_2 +2\,yacXu_1\\
& +\tfrac{1024}{279}\,yabYu_3 +\tfrac{64}{27}\,yabYu_2 +3\,yabYu_1\\
& +\tfrac{208}{279}\,y^{2}bAu_3 +\tfrac{368}{297}\,y^{2}bAu_2 +\,y^{2}bAu_1\\
& -\tfrac{208}{279}\,y^{2}aBu_3 -\tfrac{368}{297}\,y^{2}aBu_2 -\,y^{2}aBu_1\\
& +\tfrac{5}{18}\,y^{2}abu_3 -\tfrac{40}{153}\,y^{2}abu_2 +\tfrac{24}{5}\,y^{6}Yu_3\\
& -\tfrac{19}{2}\,y^{6}Yu_2 -\tfrac{80}{31}\,y^{6}Yu_1 +\tfrac{64}{31}\,y^{7}u_3\\
& +\,y^{7}u_1 +\,y^{7}bcB -\,y^{7}acC\\
& -\tfrac{1280}{279}\,xbcXu_3 -\tfrac{1600}{297}\,xbcXu_2 -5\,xbcXu_1\\
& -\tfrac{368}{279}\,xacYu_3 -\tfrac{208}{297}\,xacYu_2 -\,xacYu_1\\
& -\tfrac{208}{279}\,xycAu_3 -\tfrac{368}{297}\,xycAu_2 -\,xycAu_1\\
& +\tfrac{32}{31}\,xybBu_3 +\tfrac{32}{33}\,xybBu_2 +\,xybBu_1\\
& -\tfrac{80}{279}\,xyaCu_3 +\tfrac{80}{297}\,xyaCu_2 -\tfrac{5}{18}\,xyacu_3\\
& +\tfrac{40}{153}\,xyacu_2 +\,xy^{6}bcC -\tfrac{80}{279}\,x^{2}cBu_3\\
& +\tfrac{80}{297}\,x^{2}cBu_2 +\tfrac{80}{279}\,x^{2}bCu_3 -\tfrac{80}{297}\,x^{2}bCu_2\\
& +\tfrac{5}{18}\,x^{2}bcu_3 -\tfrac{40}{153}\,x^{2}bcu_2 -\tfrac{1056}{31}\,x^{14}y^{6}aX\\
& -\,x^{15}yabA +\tfrac{112}{31}\,x^{15}y^{5}aY -\tfrac{32}{31}\,x^{15}y^{6}A\\
& -\,x^{15}y^{6}a +\,x^{16}acA -\,x^{16}abB.
\end{align*}
}

\section{Computations}\label{app:comp}

None of the proofs in this paper depends on a computer. The following computations were carried out as independent checks; all were done in exact rational arithmetic (with arbitrary-precision integers where needed) by programs written for this purpose, except where reduction modulo a prime is mentioned.

\begin{enumerate}
\item \emph{Certificates.} For the nine algebras $\mathcal R_{36}$, $\mathcal R_{38}$, $\mathcal R_{40}$, $\mathcal R_{42}$, $\cA_1,\dots,\cA_4$ and the algebra $\mathcal M_{6}$ of the family of \cite{CMV18} (formal dimension $784$), the identities $dP=y^{q+r-1}Y$ resp.\ $dP=x^{2p-i-1}X$ of Theorem~\ref{t:uniform} and Corollary~\ref{c:uniformII} were verified term by term, together with $d^2=0$. A sweep over all $603$ parameter sets $(e,f,i,j,p,q)$ with $e,f\le24$, $i,j\le10$, $ij=0$, $p,q>5$ and $n\le240$ satisfying \eqref{e:D} found no failure.
\item \emph{Fundamental classes.} For $\mathcal R_{36}$, $\mathcal R_{38}$, $\mathcal R_{40}$ and $\cA_1$ the non-exactness of $\nu$ was verified by computing the rank of $d\colon R^{n-1}\to R^n$ with and without $\nu$ adjoined (for instance, for $\mathcal R_{36}$, $\dim R^{35}=72$, $\dim R^{36}=76$, rank $36$, and rank $37$ after adjoining $\nu$).
\item \emph{Intersection forms.} The Gram matrices in the proof of Theorem~\ref{t:R36} were computed for $j=0,2,\dots,18$, using a functional on $R^n$ vanishing on coboundaries and equal to $1$ on $\nu$; in each case the four (for $j=0$: two) displayed classes were checked to be cocycles, linearly independent modulo coboundaries, and to span $H^{n/2}$.
\item \emph{Derivations.} The dimensions in Section~\ref{ss:compder}, and the vanishing $H^0(\Der\mathcal R_{36})=0$ (with $\dim Z^0=\dim B^0=10$), were obtained by computing the space $Z^0$ of degree-zero derivations commuting with $d$ and the subspace $B^0=\{[d,\eta]\}$, $\eta$ of degree $-1$, over $\QQ$; $\dim H^n(\Om_R)$ was computed independently and found equal, as Theorem~\ref{t:duality} predicts. The same computation for four flexible controls ($\CP^2$, $S^2\times S^3$, an $11$-dimensional non-formal model and $(S^2)^3$) shows in each case a derivation acting nontrivially on $[\nu]$, and $[\pa\nu]\ne0$.
\item \emph{The identities \eqref{e:hyp3} and \eqref{e:hyp3A1}}, and the fact that $\dot w=\dot\alpha\beta+\alpha\dot\beta$ while $\dot w\ne\beta\dot\alpha+\alpha\dot\beta$, were verified over $\QQ$ in the square-zero extension $\mathcal M_{[2]}\ltimes\Om_{\mathcal M_{[2]}}$.
\item \emph{The primitives of Appendix~\ref{app:chi}} were verified over $\QQ$; for $\cA_1,\dots,\cA_4$, $\mathcal R_{36}$ and $\mathcal M_6$, primitives of $\psi(\nu)$ in $\mathcal B_{\mathcal M}$ obtained from \eqref{e:chi} were verified, and in each case the element $(A-B)\pa P_1$ of hypothesis~(3) of Theorem~\ref{t:cmv47} was found to lie in $(P_0,\pa P_0,P_1)+\im d$.
\item \emph{Other algebras from the literature.} Certificates were found by solving $dP=\pa\nu$ over $\QQ$ on a sparse support: for Amann's $66$-dimensional example ($21$ terms; $\dim H^0(\Der)=5$, all acting by $0$ on $[\nu]$), for Amann's algebras $A_i$, $i=0,1,2$ ($45$, $47$, $45$ terms; $\dim H^0(\Der A_0)=6$), and for the algebra $\mathcal M_G$ of \cite{CV14} with $G$ the complete graph on two vertices (formal dimension $368$; $H^0(\Der)=0$).
\item \emph{The algebra $\mathcal N$ of Section~\ref{ss:gap}.} The relations $d^2=0$, $d\nu=0$ (with an explicit $\alpha'$ of $11$ terms), $[\nu]\ne0$ (via a functional on $\mathcal N^{729}$ vanishing on the images of all $2529$ monomials of $\mathcal N^{728}$), and the statement of Theorem~\ref{t:gap}(3) were checked; for the latter, the space of degree-zero derivations commuting with $d$ (dimension $106$) was computed modulo a large prime, and the conclusion that its linear parts span $\QQ\cdot E$ was certified over $\QQ$.
\item \emph{Rigid classes.} The statement that $\mathcal R(\cA_i)=H^0\oplus H^n$ in Section~\ref{ss:compder} was checked degree by degree modulo the prime $2^{61}-1$ only.
\item \emph{Dimensions.} The description of the set $\mathcal S$ in Theorem~\ref{t:dimensions} was confirmed by an exhaustive integer computation up to $3000$; the Frobenius number $142$ of $\seq{16,27,52,57}$ in Section~\ref{s:seminorm} was confirmed in the same way.
\end{enumerate}

\end{document}